\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\setlist{leftmargin=2.2em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem*{thmA}{Theorem A}
\newtheorem*{thmB}{Theorem B}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\Oc}{\mathcal{O}}
\newcommand{\NOE}{\mathrm{OE}}
\newcommand{\Bt}{\mathfrak{B}}

\title[Odd-even partitions, II]{The number of odd-even partitions, II: the two series cut at $\sqrt n/2$ terms, and the fourth roots of unity}
\author{Mario Klingemann}
\address{Munich, Germany}
\date{29 December 2026}
\subjclass[2020]{Primary 11P82; Secondary 05A17, 33D15, 41A60, 40G10}

\begin{document}

\begin{abstract}
Let $\NOE(n)$ be the number of partitions of $n$ whose parts alternate in parity, the smallest part being odd. In the first paper its main term and a term with the sign $(-1)^n$, governed by the volume $V=\mathrm{Cl}_2(\pi/3)$ of the regular ideal tetrahedron, were given asymptotic series $M(n)$, $W(n)$ in Bessel functions, valid to every fixed order. Here the series are cut after $J=\lfloor\sqrt n/2\rfloor$ terms, and we prove $\NOE(n)=M_J(n)+(-1)^nW_J(n)+F_4(n)+O(n^{-5/4}e^{(\sqrt V/2)\sqrt n})$, where $F_4(n)$, of the exact order $n^{-3/4}e^{(\sqrt V/2)\sqrt n}$, is the explicit contribution of the fourth roots of unity; the series $M(n)$ converges. The proof writes the remainder of the infinite product as a Laplace integral, bounds the coefficients by $K\,j!\,\rho^{-j}$ through a saddle at the Galois conjugate point and a parity property of the coefficients, and at $q=-1$ turns the Laplace integral into the direction of $\tau$, which brings in the dual product of Faddeev's quantum dilogarithm. Four lemmas are computer-assisted, with certified arithmetic; the results are formalised in Lean.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $\NOE(n)$ be the number of partitions of $n$ in which the parities of the parts alternate, the smallest part being odd (Andrews \cite{A}); its generating function is
\[
\Oc(q)=\sum_{m\ge0}\frac{q^{m(m+1)/2}}{(q^2;q^2)_m}=\sum_{n\ge0}\NOE(n)\,q^n .
\]
Jang \cite{J} proved $\NOE(n)\sim e^{\pi\sqrt{n/5}}/(2\sqrt5\,n^{3/4})$. In the first paper \cite{I} it was shown that behind this main term there is a term with the sign $(-1)^n$, of the size $e^{\sqrt{Vn}}$ with $V=\mathrm{Cl}_2(\pi/3)=1.01494$, the volume of the regular ideal tetrahedron; that both terms have asymptotic series
\[
M(n)\ \text{``$=$''}\ (2/\sqrt5)^{1/2}\sum_{j\ge0}a_j\,\Bt_j(A_0,n),\qquad W(n)\ \text{``$=$''}\ \re\Bigl[(1+i)\,(2/\sqrt3)^{1/2}\sum_{j\ge0}b_j\,\Bt_j(A_1,n)\Bigr]
\]
in Bessel functions, $\Bt_j(A,n)=(A/n)^{(j+1)/2}I_{j+1}(2\sqrt{An})$, $A_0=\frac{\pi^2}{20}$, $A_1=\frac{iV}2$, with coefficients $a_j\in\Q(\sqrt5)$ and $b_j\in\Q(\sqrt{-3})$ given by a recipe; and that these series describe $\NOE(n)$ to every fixed order, in a sense that needed an integral over a short arc at $q=1$ for the main term. What happens when the number of terms grows with $n$ was left open, and stated without proof \cite[Section 11]{I}. This paper proves that statement.

\begin{thmA}[Theorem \ref{thm:main}]
Let $M_J$ and $W_J$ be the two series cut after $J$ terms. With $J=J(n)=\lfloor\sqrt n/2\rfloor$, as $n\to\infty$,
\[
\NOE(n)=M_J(n)+(-1)^nW_J(n)+F_4(n)+O\bigl(n^{-5/4}e^{(\sqrt V/2)\sqrt n}\bigr),
\]
where
\[
F_4(n)=2\,\re\Bigl\{i^{-n}\bigl[i\,a_+\Bt_0(\tfrac{iV}8,n)+a_-\Bt_0(-\tfrac{iV}8,n)\bigr]\Bigr\},\qquad a_\pm=\bigl(3(2\pm\sqrt3)\bigr)^{-1/4},
\]
is the contribution of the fourth roots of unity.
\end{thmA}

\begin{thmB}[Corollary \ref{cor:consequences}]
\textup{(a)} With $w=\sqrt{Vn}/2$ and $K_4=(2V)^{1/4}/(2\sqrt\pi)$,
\[
F_4(n)=K_4\,n^{-3/4}e^{w}\bigl[a_+\cos(w+\tfrac{5\pi}8-\tfrac{\pi n}2)+a_-\cos(w+\tfrac\pi8+\tfrac{\pi n}2)\bigr]+O(n^{-5/4}e^{w}).
\]
\textup{(b)} $\ \displaystyle\limsup_{n\to\infty}\bigl|\NOE(n)-M_{J(n)}(n)-(-1)^nW_{J(n)}(n)\bigr|\,n^{3/4}e^{-(\sqrt V/2)\sqrt n}=\frac{V^{1/4}}{\sqrt{2\pi}}=0.40042$.

\textup{(c)} The series $M(n)$ converges, and Theorem A holds with $M(n)$ in the place of $M_{J(n)}(n)$.
\end{thmB}

So the two series account for $\NOE(n)$ up to a term of the exact order $n^{-3/4}e^{(\sqrt V/2)\sqrt n}$, the square root of the size of the parity term, and this term is known: it comes from $q=\pm i$, where $\Oc$ is bounded on the radius and oscillates, $\Oc(i\,e^{-t})=i\,a_+e^{iV/(8t)}+a_-e^{-iV/(8t)}+O(t)$ (Theorem \ref{thm:fourth}). Table \ref{tab:main} shows the three levels at numbers with $10$ and $22$ digits.

\begin{table}[h]
\begin{tabular}{rrrrr}
$n$&$J$&$(\NOE-M_J-(-1)^nW_J)/s_n$&$F_4/s_n$&difference $\cdot\sqrt n$\\\hline
$400$&$10$&$-0.03220$&$-0.01227$&$-0.399$\\
$401$&$10$&$0.08826$&$0.22091$&$-2.66$\\
$402$&$10$&$0.16496$&$0.00240$&$3.26$\\
$403$&$10$&$-0.24180$&$-0.22900$&$-0.257$\\
$1600$&$20$&$-0.23913$&$-0.22675$&$-0.495$\\
$1601$&$20$&$-0.44182$&$-0.37393$&$-2.72$\\
$1602$&$20$&$0.31181$&$0.23083$&$3.24$\\
$1603$&$20$&$0.36370$&$0.37557$&$-0.475$
\end{tabular}
\smallskip
\caption{Theorem A, with $s_n=n^{-3/4}e^{(\sqrt V/2)\sqrt n}$. The last column is the remainder of Theorem A divided by $n^{-5/4}e^{(\sqrt V/2)\sqrt n}$. At $n=1600$, $\NOE(n)$ has $22$ digits and $s_n=2.2\cdot10^{6}$.}\label{tab:main}
\end{table}

\subsection*{How the proof goes}
The frame is the circle method of \cite{I}, on the circle $|q|=e^{-t}$ with $t=\sqrt V/(4\sqrt n)$; this is half the value used there, so that $nt=V/(16t)$ fits the saddles at $q=\pm i$. What is new is needed in three places.

\emph{The remainder of a cut series.} In \cite{I} the expansions of $\Oc$ near $q=\pm1$ had remainders $O(|\tau|^J)$ with constants that were not followed in $J$. Here the remainder of the infinite product, a divergent series in Bernoulli numbers, is written as a Laplace integral (Section \ref{sec:borel}; this Borel--Laplace form is known in several variants, see Remark \ref{rem:borellit}). Then the function near $q=1$ is itself a Laplace integral $\int_0^{\gamma}e^{-\varsigma/\tau}\varsigma^{-1/2}\mathfrak b(\varsigma)\,d\varsigma$ of an explicit analytic function $\mathfrak b$, up to exponentially small terms, in every direction of $\tau$ (Sections \ref{sec:graph}, \ref{sec:laplace1}), and the remainder after $J$ terms is controlled by the radius of convergence of $\mathfrak b$ (Lemma \ref{lem:cut}): the series is of Gevrey order $1$ \cite[Definition 7.3]{S}, and a cut at a number of terms proportional to $1/t$ leaves an exponentially small error. This is the regime of what Boyd calls optimal truncation and superasymptotic approximation \cite[Definitions 2, 3]{Boyd}; there the cut is at the smallest term, while ours is at a fixed multiple of $1/t$, the same for all directions of $\tau$, and not at the smallest term. The inequality that this needs, that factorial bounds for the coefficients give an exponentially small error at such a cut, is proved in Lemma \ref{lem:cut}.

\emph{The radius.} At the saddle of $q=1$ a direct estimate gives a radius too small to be of use, because a branch point is near. The coefficients of $\mathfrak b$ are, however, values at $y=\varphi$ of rational functions over $\Q$ that do not depend on the saddle (Section \ref{sec:universal}); at the Galois conjugate $y=-1/\varphi$ they belong to a second saddle, in another sheet, around which there is room (Section \ref{sec:conjugate}); and the $a_j$ are rational for even $j$ and rational multiples of $\sqrt5$ for odd $j$ (Section \ref{sec:parity}), so that the bound for the conjugates is a bound for the $a_j$: $|a_j|\le K\,j!\,1.95^{-j}$. The parity comes from a symmetry of the expansion on the side of the sum, the formal shadow of $q\mapsto1/q$.

\emph{The direction of $\tau$.} Near $q=-1$ the function is large in the directions $0<\sigma<\infty$ of $\tau=t(1+i\sigma)$, with the maximum at $\sigma=1$, and has to be controlled up to $\sigma=8$. A Laplace integral over real $\varsigma$ gains $e^{-\gamma\re(1/\tau)}$ at its end, which is not enough there; the integral has to run in the direction of $\tau$. Turning the ray crosses poles of the Borel transform, whose contribution is a product in the dual variable $e^{-\pi\hat u/\tau}$, the other half of Faddeev's quantum dilogarithm (Section \ref{sec:dual}; known, \cite{GK}); and the path of integration in the $u$-plane has to be led around the region where that factor matters (Section \ref{sec:tilted}).

The rest is as one expects: the expansion at $q=\pm i$ (Section \ref{sec:roots}), bounds at the roots of unity of the orders $3$ and $6$, where the majorant of \cite{I} is not small enough, and a majorant for the rest of the circle (Section \ref{sec:rest}). The number $\sqrt n/2$ of terms is explained in Remark \ref{rem:whyJ}.

\subsection*{Computer-assisted steps}
Four lemmas are proved with the help of a computer: Lemma \ref{lem:conjugate} (a) (a function has no zero on the boundary of a rectangle, and winding number $2$), Lemmas \ref{lem:Gi} (a) and \ref{lem:realaxis} (b) (the same at $q=-1$, and two real roots), and Lemma \ref{lem:geometry} (a finite list of inequalities for one explicit function on explicit sets). The values of the functions are computed in ball arithmetic (Arb \cite{Joh}, through \texttt{python-flint}), and the statements for all points follow by Lipschitz bounds that are proved in the text; so these lemmas are proved modulo errors in that software and in the hardware. The two programs and their output are in the ancillary files. Independently of these programs, the same lemmas are proved in the Lean formalisation of the project, with certificates that are checked by the kernel, and with the winding number replaced by the statement it is used for, that the zero is the only one (Section \ref{sec:comp}).

\subsection*{Related work}
Besides \cite{A,J}: the fixed-order expansions at $q=1$ are an instance of the theorem of Garoufalidis and Zagier on Nahm sums \cite[Theorem 6.1]{GZ}. Folsom, Males, Rolen and Storzer \cite{FMRS} proved oscillating asymptotics with the constant $V$ for the coefficients of $v_1(q)=\sum q^{m(m+1)/2}/(-q^2;q^2)_m$, where the fourth roots of unity lead, and Kalita, Kundu, Storzer and Wang \cite[Theorem B]{KKSW} proved the leading term for three more of Andrews's series.

Cutting a series at a number of terms of the order $\sqrt n$ is as old as the circle method: Hardy and Ramanujan \cite[(1.74)]{HR} proved that their series for $p(n)$, cut after $\alpha\sqrt n$ terms, has the error $O(n^{-1/4})$. For the partitions without sequences, whose generating function is a mock theta function times a modular product, Bringmann and Mahlburg \cite[Theorem 1.1]{BM} proved a formula of the same type, with sums over the fractions $h/k$ with $k\le\sqrt n$ and the error $O(\log n)$, and Bridges and Bringmann made it exact \cite[Theorem 1.1]{BB}. In all of these the terms belong to the rational points, and the proofs use a modular or mock modular transformation at every point. For generating functions without such transformations the expansions in print are to a fixed order (Wright; see \cite[Theorem 1.1]{OS}); Almkvist \cite{Alm} formed Bessel series from $q=1$ and from $q=-1$, the second with the sign $(-1)^n$, for the partitions into parts $\ge r$, formally and with numerical checks. The situation here is different from that of Hardy and Ramanujan: each of the points $q=\pm1$ carries a divergent series, and the cut is in the order of the expansion at one point. We did not find a proved statement of this kind, with the next contribution identified, for a generating function for which no modular or mock modular transformation law is known.

Borel summability of the perturbative series of state integrals of this shape was proved by Fantini and Wheeler \cite[Theorem 1.4]{FW}, for a family whose stated hypotheses our series does not meet, and without a radius or a rate of growth of the coefficients. For the figure-eight knot Garoufalidis and Zagier observed numerically, and stated as a conjecture, that the growth of the coefficients at one connection is governed by the distance to the Galois conjugate one \cite[(3.16)--(3.18), Remark 6]{GZ2}; Theorem \ref{thm:radius} proves a bound of this origin for the series at hand. We did not find a proved radius, or a proved factorial bound with a rate, for a series of this kind in the literature.

\subsection*{Organisation}
Sections \ref{sec:borel} to \ref{sec:cut1} treat $q=1$, Sections \ref{sec:minus1} to \ref{sec:tilted} treat $q=-1$, Sections \ref{sec:roots} and \ref{sec:rest} the other roots of unity and the rest of the circle, and Section \ref{sec:theorem} proves the theorem. Section \ref{sec:comp} describes the programs, the formalisation, and the relation to the notes in which the results were first written down.

\section{Notation, and what is used from the first paper}\label{sec:setting}

We cite the first paper as \cite{I}. As there, $q=e^{-\tau}$, $Q=e^{-2\tau}$, $\tau=t(1+i\sigma)$ with $t>0$, and
\[
\Oc(q)=\sum_{m\ge0}\frac{q^{m(m+1)/2}}{(q^2;q^2)_m}=\sum_{n\ge0}\NOE(n)q^n,\qquad g_c(\tau)=\sum_{m\ge0}\frac{c^m\,e^{-\tau m(m+1)/2}}{(Q;Q)_m}\quad(|c|=1),
\]
$V=\mathrm{Cl}_2(\pi/3)$, $A_0=\pi^2/20$, $A_1=iV/2$, $\varphi=\frac12(1+\sqrt5)$. We write
\[
\varkappa=\re\frac1\tau=\frac1{t(1+\sigma^2)},\qquad y(z)=\frac z{1-z},
\]
and for $\im u\ge0$, $u\notin2\pi\Z$,
\[
\Phi(u)=-\frac{u^2}2+\frac12\,\mathrm{Li}_2(e^{iu}),\qquad\Phi'(u)=-u-\frac i2\log(1-e^{iu}),\qquad A(u)=\frac{e^{iu/2}}{(1-e^{iu})^{1/2}},
\]
with principal values; on the real axis, $u\notin2\pi\Z$, they are the limits from $\im u>0$. The point $u_0=i\log\varphi$ is the saddle of $\Phi$ on the imaginary axis: $\Phi(u_0)=A_0$, $\Phi'(u_0)=0$, $\Phi''(u_0)=-(1+\frac\varphi2)$ \cite[Lemma 5.1 (c)]{I}. Further $\Phi(-\bar u)=\overline{\Phi(u)}$ and $A(-\bar u)=\overline{A(u)}$.

The numbers $a_j\in\Q(\sqrt5)$ and $b_j\in\Q(\sqrt{-3})$ are those of \cite[(7.2)]{I}: $a_j=c_j(1/\varphi)$, $b_j=c_j(e^{i\pi/3})$, where $c_j(w_0)$ is the coefficient of $\tau^j$ in the formal Gaussian integral $\langle e^{S(X,\tau)}\rangle$ of \cite[(7.1)]{I}; $c_j$ is a rational function with rational coefficients of $y_0=y(w_0)$, with poles at most at $y_0=-2$. The Bessel terms are $\Bt_j(A,n)=(A/n)^{(j+1)/2}I_{j+1}(2\sqrt{An})=\frac1{2\pi i}\int_He^{A/\tau+n\tau}\tau^j\,d\tau$ \cite[Lemma 8.1]{I}, and
\[
M_J(n)=(2/\sqrt5)^{1/2}\sum_{j<J}a_j\,\Bt_j(A_0,n),\qquad W_J(n)=\re\Bigl[(1+i)\,(2/\sqrt3)^{1/2}\sum_{j<J}b_j\,\Bt_j(A_1,n)\Bigr].
\]
The function $\Phi$ is the $\Phi_1$ of \cite{I}. From \cite{I} we use the integral formula \cite[(2.1)]{I}, which with the height $t/2$ of the line written out is
\begin{equation}\label{eq:int}
g_c(\tau)=\frac{e^{\tau/8}}{\sqrt{2\pi\tau}}\int_{\im u=t/2}\frac{e^{iu/2}\,e^{-u^2/(2\tau)}}{(c\,e^{iu};Q)_\infty}\,du ,
\end{equation}
the expansions of $g_1$ and $g_i$ for fixed order \cite[Proposition 7.1]{I}, and the lemmas on the product, on the majorant and on the exponents where they are quoted. The letter $C$ denotes positive constants that do not depend on $\tau$, $n$, $j$, $J$ and the variables of integration.

\section{The remainder of the product as a Laplace integral}\label{sec:borel}

In \cite[Lemma 3.1]{I} the logarithm of $1/(z;Q)_\infty$ is $\mathrm{Li}_2(z)/(2\tau)-\frac12\log(1-z)$ plus a series in odd powers of $\tau$ with Bernoulli numbers, which diverges. Here this series is summed.

\begin{lemma}\label{lem:borel}
For $u\in\C\smallsetminus2\pi\Z$ and $z=e^{iu}$ let
\[
\hat\rho(u,s)=\sum_{n\ge1}\frac1{2\pi^2n^2}\Bigl[y\bigl(z\,e^{is/(\pi n)}\bigr)+y\bigl(z\,e^{-is/(\pi n)}\bigr)\Bigr].
\]
\begin{itemize}
\item[(a)] The series defines an analytic function on $\Omega=\{(u,s)\in\C^2:\ u\notin2\pi\Z,\ |s|<\pi\,\mathrm{dist}(u,2\pi\Z)\}$ and on $\Omega'=\{(u,s):\ \im u>0,\ |\im s|<\pi\,\im u\}$, even in $s$ and bounded on compact subsets. For $\im u>0$ and real $s$: $|\hat\rho(u,s)|\le|z|/(6(1-|z|))$.
\item[(b)] For $\im u>0$ and $\re\tau>0$:
\[
\log\frac1{(z;Q)_\infty}=\frac{\mathrm{Li}_2(z)}{2\tau}-\frac12\log(1-z)+\int_0^\infty e^{-s/\tau}\,\hat\rho(u,s)\,ds .
\]
\item[(c)] Near $s=0$: $\hat\rho(u,s)=\sum_{k\ge1}\dfrac{B_{2k}\,2^{2k-1}\,\mathrm{Li}_{2-2k}(z)}{(2k)!}\cdot\dfrac{s^{2k-2}}{(2k-2)!}$, the Borel transform ($\tau^{m+1}\mapsto s^m/m!$) of the series $\sum_{k\ge1}B_{2k}(2\tau)^{2k-1}\mathrm{Li}_{2-2k}(z)/(2k)!$ of \cite[Lemma 3.1 (b)]{I}.
\end{itemize}
\end{lemma}

\begin{proof}
(a) The $n$-th term is analytic where $e^{i(u\pm s/(\pi n))}\ne1$, that is $u\pm s/(\pi n)\notin2\pi\Z$, which holds on $\Omega$; on $\Omega'$ even $|ze^{\pm is/(\pi n)}|<1$. On a compact subset of $\Omega$ or of $\Omega'$ the numbers $|1-ze^{\pm is/(\pi n)}|$ are bounded below and $|z|e^{|\im s|/\pi}$ is bounded, so the terms are $O(n^{-2})$ uniformly. For real $s$ and $|z|<1$: $|y(ze^{\pm is/(\pi n)})|\le|z|/(1-|z|)$, and $\sum_n1/(\pi^2n^2)=\frac16$.

(b) $\log(1/(z;Q)_\infty)=\sum_{m\ge1}z^m/(m(1-e^{-2m\tau}))$ \cite[Lemma 3.1 (a)]{I}. The partial fractions of the cotangent give $\frac1{1-e^{-x}}=\frac1x+\frac12+\sum_{n\ge1}\frac{2x}{x^2+4\pi^2n^2}$. With $x=2m\tau$ the first two terms give $\mathrm{Li}_2(z)/(2\tau)$ and $-\frac12\log(1-z)$, and the third gives $\sum_m\sum_nz^m\,\tau/(m^2\tau^2+\pi^2n^2)$. With $\xi=1/\tau$ and $\alpha=m/(\pi n)$: $\tau/(m^2\tau^2+\pi^2n^2)=(\pi n)^{-2}\,\xi/(\xi^2+\alpha^2)=(\pi n)^{-2}\int_0^\infty e^{-\xi s}\cos(\alpha s)\,ds$. Since $\sum_{m,n}|z|^m(\pi n)^{-2}\int_0^\infty e^{-s\re\xi}ds<\infty$, sums and integral may be exchanged, and $\sum_mz^m\cos(ms/(\pi n))=\frac12[y(ze^{is/(\pi n)})+y(ze^{-is/(\pi n)})]$.

(c) $y(ze^{x})=\sum_k\mathrm{Li}_{-k}(z)x^k/k!$, so the bracket is $2\sum_{k\ge0}\mathrm{Li}_{-2k}(z)(-1)^k(s/(\pi n))^{2k}/(2k)!$, and $\sum_n(\pi n)^{-2k-2}=(-1)^k2^{2k+1}B_{2k+2}/(2k+2)!$.
\end{proof}

\begin{remark}\label{rem:borellit}
Lemma \ref{lem:borel} is known in several variants; we did not find it in the form used here (complex $z$ in the open disc, the base point $z$). For the product shifted by $Q^{1/2}$ and complex $z$ it is in Garoufalidis and Kashaev \cite[Theorems 1.1, 1.2 and (24)]{GK}, who refer to Marmi and Sauzin. For the base point $z$ on the unit circle it is in Aljanabi and Mondal \cite[Proposition 3.1]{AM}, and at the roots of unity in Fantini and Rella \cite[Proposition 3.1]{FR}, where the series of (c) appears as here; \cite[Lemma 2.1]{AM} quotes that series from Katsurada and from Wheeler. A bound for the remainder of the series for complex $z$ is in Zhang \cite[Theorem 2.11]{Z}. We give the short proof because the domains $\Omega$, $\Omega'$ and the bound in (a) are used below.
\end{remark}

\begin{lemma}\label{lem:E}
Let $E(u,s)=\sum_{k\ge1}\hat\rho^{*k}(u,s)/k!$, where $\hat\rho^{*k}$ is the $k$-fold convolution of $\hat\rho(u,\cdot)$ in $s$ along the segment from $0$ to $s$.
\begin{itemize}
\item[(a)] $E$ is analytic on $\Omega$ and on $\Omega'$. If $|\hat\rho(u,s')|\le c$ on the segment from $0$ to $s$, then $|E(u,s)|\le c\,e^{2(c|s|)^{1/2}}$.
\item[(b)] For $\im u>0$ and $\re\tau>0$:
\begin{gather*}
\frac1{(z;Q)_\infty}=(1-z)^{-1/2}\,e^{\mathrm{Li}_2(z)/(2\tau)}\Bigl[1+\int_0^\infty e^{-s/\tau}E(u,s)\,ds\Bigr],\\
\Bigl|1+\int_0^\infty e^{-s/\tau}E(u,s)\,ds\Bigr|\le\exp\Bigl(\frac{|z|}{6(1-|z|)\varkappa}\Bigr).
\end{gather*}
\item[(c)] Near $s=0$: $E(u,s)=\sum_{i\ge1}\varepsilon_i(u)\,s^{i-1}/(i-1)!$, where $\sum_{i\ge0}\varepsilon_i(u)\tau^i=\exp\bigl(\sum_{k\ge1}B_{2k}(2\tau)^{2k-1}\mathrm{Li}_{2-2k}(z)/(2k)!\bigr)$.
\end{itemize}
\end{lemma}

\begin{proof}
(a) $\hat\rho^{*k}(u,s)=s^{k-1}\int_\Delta\prod_i\hat\rho(u,s\lambda_i)\,d\lambda$ over the simplex $\lambda_i\ge0$, $\sum\lambda_i=1$, of volume $1/(k-1)!$. The sets $\Omega$, $\Omega'$ are star-shaped in $s$ for fixed $u$, so this is analytic there, and $|\hat\rho^{*k}|\le c^k|s|^{k-1}/(k-1)!$; $\sum_{k\ge1}c^k|s|^{k-1}/(k!(k-1)!)\le c\sum_{k\ge0}(c|s|)^k/(k!)^2\le c\,e^{2(c|s|)^{1/2}}$. (b) For a bounded function on $[0,\infty)$ the $k$-th power of the Laplace transform is the Laplace transform of the $k$-fold convolution, and the sum over $k$ may be taken inside by (a) with $c=|z|/(6(1-|z|))$. So $\exp(\int_0^\infty e^{-s/\tau}\hat\rho\,ds)=1+\int_0^\infty e^{-s/\tau}E\,ds$, and Lemma \ref{lem:borel} (b) gives the formula; the bound is $|\exp(\cdot)|\le\exp(\int_0^\infty e^{-s\varkappa}c\,ds)$. (c) The convolution of $s^a/a!$ and $s^b/b!$ is $s^{a+b+1}/(a+b+1)!$; so the Borel transform turns products of series without constant term into convolutions, and $E$ is the Borel transform of $e^L-1$, $L$ the series of Lemma \ref{lem:borel} (c).
\end{proof}

\section{The path of steepest descent at $q=1$}\label{sec:graph}

\begin{lemma}\label{lem:graph}
\textup{(a)} For $u=x+iy$ with $0<x<\pi$ and $y\ge0$: $\dfrac{\partial\,\im\Phi}{\partial y}=\re\Phi'(u)=-x+\frac12\arg(1-e^{iu})\le-x$. For every $0<x<\pi$ there is exactly one $y=y(x)>0$ with $\im\Phi(x+iy)=0$, and
\[
0<y(x)\le\frac{\mathrm{Cl}_2(x)}{2x}\le\frac{(\pi-x)\log2}{2x}.
\]
\textup{(b)} $y$ is real-analytic on $(0,\pi)$, $y(x)\to\log\varphi$ as $x\to0$, $y(x)\to0$ as $x\to\pi$, and $y$ extends to an even real-analytic function near $0$.

\textup{(c)} $\Phi_c(x):=\Phi(x+iy(x))$ is real and strictly decreasing on $(0,\pi)$, with $\Phi_c(0+)=A_0$ and $\Phi_c(\pi-)=-\frac{13\pi^2}{24}$.

\textup{(d)} So $r=A_0-\Phi_c(x)$ maps $(0,\pi)$ analytically and one-to-one onto $(0,\frac{71\pi^2}{120})$, with an analytic inverse $x(r)$. Put $u_+(r)=x(r)+iy(x(r))$ and $u_-(r)=-\overline{u_+(r)}$; then $\Phi(u_\pm(r))=A_0-r$.

\textup{(e)} Let $x_3=\frac{14}5$ and $y_3=y(x_3)$; then $y_3<0.0424$. For $u=x+iy_3$ with $x\ge x_3$: $\re\Phi(u)<0$ and
\[
H(u):=\tfrac12\bigl(|\Phi(u)|+\re\Phi(u)\bigr)\le\frac{(xy_3+V/2)^2}{4\,(x^2/2-y_3^2/2-\pi^2/12)}<0.032 .
\]
For every $\Lambda>0$ and $x\ge4\Lambda+4$, $|\sigma|\le\Lambda$: $\ t\,\re(\Phi(x+iy_3)/\tau)\le-x^2/(4(1+\Lambda^2))$.

\textup{(f)} For every $u$ with $\im u\ge0$ and every real $\sigma$: $\ t\,\re(\Phi(u)/\tau)=\dfrac{\re\Phi(u)+\sigma\,\im\Phi(u)}{1+\sigma^2}\le H(u)$.
\end{lemma}

\begin{proof}
(a) $\partial\Phi/\partial y=i\Phi'$, so $\partial\,\im\Phi/\partial y=\re\Phi'=-x+\frac12\im\log(1-z)$. With $\varrho=e^{-y}\le1$: $\re(1-\varrho e^{ix})=1-\varrho\cos x>0$ and $\im(1-\varrho e^{ix})=-\varrho\sin x\le0$, so $-\frac\pi2<\arg(1-z)\le0$. Hence $\im\Phi(x+iy)$ decreases strictly in $y$, and $\im\Phi(x+iy)\le\im\Phi(x)-xy$. $\im\Phi(x)=\frac12\mathrm{Cl}_2(x)>0$ for $0<x<\pi$. So there is exactly one zero, and $0\le\frac12\mathrm{Cl}_2(x)-x\,y(x)$; $\mathrm{Cl}_2(x)=\int_x^\pi\log(2\sin\frac\theta2)\,d\theta\le(\pi-x)\log2$.

(b) Analytic on $(0,\pi)$ by the implicit function theorem. Near $x=0$: $\im\Phi$ is odd in $x$, so $G(x,y)=\im\Phi(x+iy)/x$ is real-analytic and even in $x$, with $G(0,y)=\im\Phi'(iy)=-y-\frac12\log(1-e^{-y})=:k(y)$; $k'<0$, and $k(y)=0$ means $1-e^{-y}=e^{-2y}$, that is $e^{-y}=1/\varphi$. So the zero set of $G$ near $(0,\log\varphi)$ is an even analytic graph, which for small $x>0$ is the zero of (a).

(c) On the graph $\Phi$ is real. $\Phi_c'(x)=\Phi'(u)(1+iy'(x))$ is real; its imaginary part gives $y'=-\im\Phi'/\re\Phi'$, and then $\Phi_c'=|\Phi'|^2/\re\Phi'<0$ by (a). At $x\to0$: $u\to u_0$. At $x\to\pi$: $\Phi(\pi)=-\frac{\pi^2}2+\frac12\mathrm{Li}_2(-1)=-\frac{13\pi^2}{24}$. (d) follows; $A_0+\frac{13\pi^2}{24}=\frac{71\pi^2}{120}$, and $\Phi(u_-)=\overline{\Phi(u_+)}$.

(e) By (a), $y_3\le(\pi-2.8)\log2/5.6<0.0424$. For $|z|\le1$: $|\mathrm{Li}_2(z)|\le\frac{\pi^2}6$ and $|\im\mathrm{Li}_2(z)|\le V$ (it is harmonic in the disc with the boundary values $\mathrm{Cl}_2$). So $\re\Phi(x+iy_3)\le-\frac{x^2}2+\frac{y_3^2}2+\frac{\pi^2}{12}<0$ for $x\ge2.8$, and $|\im\Phi(x+iy_3)|\le xy_3+\frac V2$. For $\re\Phi<0$: $|\Phi|+\re\Phi=(\im\Phi)^2/(|\Phi|-\re\Phi)\le(\im\Phi)^2/(2|\re\Phi|)$, which gives the bound $h(x)$ of the display. $h$ decreases in $x$ (with $h=(ax+b)^2/(2x^2-c)$ the logarithmic derivative $\frac{2a}{ax+b}-\frac{4x}{2x^2-c}$ is negative, as $2a(2x^2-c)<4x(ax+b)$) and increases with $y_3$; with $y_3=0.0424$: $h(2.8)=0.39211/12.3867<0.0317$. Last, $\re\Phi+\sigma\im\Phi\le-\frac{x^2}2+0.83+\Lambda(0.0424x+0.51)\le-\frac{x^2}4$ for $x\ge4\Lambda+4$.

(f) With $1/\tau=e^{-i\vartheta}\cos\vartheta/t$, $\tan\vartheta=\sigma$: $\re(\Phi e^{-i\vartheta})\cos\vartheta=\frac12(\re\Phi+\re(\Phi e^{-2i\vartheta}))\le\frac12(\re\Phi+|\Phi|)$.
\end{proof}

So the zero set of $\im\Phi$ in the half-strip $|x|<\pi$, $y>0$ consists of the graph, its mirror image, and the imaginary axis; the saddle $u_0$ is the crossing point, and along the graph $\Phi$ falls from $A_0$ to negative values.

\subsection{The coordinate at the saddle, and the Borel function}
The function $f=A_0-\Phi$ has a double zero at $u_0$ with $f''(u_0)=1+\frac\varphi2>0$. So $\mathsf s(u)=(u-u_0)\,(2f(u)/(u-u_0)^2)^{1/2}$, with the root that is positive at $u_0$, is analytic near $u_0$ with $\mathsf s'(u_0)=(1+\frac\varphi2)^{1/2}$, and it has an analytic inverse $u(\mathsf s)$ on a disc $|\mathsf s|<\mathsf s_0$: $\Phi(u(\mathsf s))=A_0-\mathsf s^2/2$. By the symmetry of $\Phi$, $u(-\bar{\mathsf s})=-\overline{u(\mathsf s)}$. For small real $\mathsf s>0$ the point $u(\mathsf s)$ is a zero of $\im\Phi$ with a positive real part, so it lies on the graph, and $\Phi=A_0-\mathsf s^2/2$ there: $u(\pm\mathsf s)=u_\pm(\mathsf s^2/2)$. We use this formula to define $u(\mathsf s)$ for all real $\mathsf s$ with $\mathsf s^2/2<\frac{71\pi^2}{120}$; it is real-analytic there, and analytic for $|\mathsf s|<\mathsf s_0$.

Let $a(\mathsf s)=A(u(\mathsf s))\,u'(\mathsf s)$ and, with $\mathsf s=(2r)^{1/2}$,
\begin{equation}\label{eq:b}
\begin{gathered}
\tilde a(r)=\frac{a(\mathsf s)+a(-\mathsf s)}{\sqrt2},\qquad\tilde e(r,s)=\frac{a(\mathsf s)E(u(\mathsf s),s)+a(-\mathsf s)E(u(-\mathsf s),s)}{\sqrt2},\\
\mathfrak b(\varsigma)=\tilde a(\varsigma)+\varsigma\int_0^1\vartheta^{-1/2}\,\tilde e\bigl(\vartheta\varsigma,(1-\vartheta)\varsigma\bigr)\,d\vartheta .
\end{gathered}
\end{equation}
Both $\tilde a$ and $\tilde e$ are even in $\mathsf s$, hence functions of $r$.

\begin{lemma}\label{lem:bfun}
\textup{(a)} $\mathfrak b$ is analytic in a disc $|\varsigma|<\rho_0$ with some $\rho_0>0$, and in a complex neighbourhood of the interval $(0,\gamma_0]$, $\gamma_0:=A_0$; the two definitions agree. $\mathfrak b(0)=\sqrt2\,\varphi^{1/2}(1+\frac\varphi2)^{-1/2}$, so that $\mathfrak b(0)\Gamma(\frac12)(2\pi)^{-1/2}=(2/\sqrt5)^{1/2}$.

\textup{(b)} Let $\mathfrak b(\varsigma)=\sum_j\mathfrak b_j\varsigma^j$ near $0$. As formal series in $\tau$,
\[
(2/\sqrt5)^{1/2}\sum_{j\ge0}a_j\tau^j=(2\pi)^{-1/2}\,e^{\tau/8}\sum_{j\ge0}\mathfrak b_j\,\Gamma(j+\tfrac12)\,\tau^j .
\]
\end{lemma}

The proof of (b) is given after Proposition \ref{prop:laplace1}.

\begin{proof}[Proof of \textup{(a)}]
For $|\varsigma|$ small the pairs $(u(\pm(2\vartheta\varsigma)^{1/2}),(1-\vartheta)\varsigma)$, $0\le\vartheta\le1$, lie in a compact subset of $\Omega$ (near $u_0$ the distance from $2\pi\Z$ is about $\log\varphi$), where $E$ is analytic and bounded; $a$ is analytic near $0$; so the integrand in \eqref{eq:b} is analytic in $\varsigma$ and bounded, and $\vartheta^{-1/2}$ is integrable. For $r$ in a complex neighbourhood of $(0,\gamma_0]$ the functions $u_\pm(r)$ are analytic with values in a compact subset of $\im u>0$ (Lemma \ref{lem:graph}; $y>0$ on $[0,\pi)$ and $\gamma_0<\frac{71\pi^2}{120}$), so for $\varsigma$ near $(0,\gamma_0]$ the pairs $(u_\pm(\vartheta\varsigma),(1-\vartheta)\varsigma)$ lie in a compact subset of $\Omega'$ (for small $\vartheta\varsigma$ use the disc), and $\mathfrak b$ is analytic there. Finally $\mathfrak b(0)=\tilde a(0)=\sqrt2\,A(u_0)u'(0)$, $A(u_0)=\varphi^{-1/2}(1-1/\varphi)^{-1/2}=\varphi^{1/2}$, $u'(0)=(1+\frac\varphi2)^{-1/2}$, and $2\varphi/(2+\varphi)=2/\sqrt5$.
\end{proof}

\section{The Laplace form of $g_1$ in every direction}\label{sec:laplace1}

\begin{proposition}\label{prop:laplace1}
For every $\Lambda>0$ there are $t_0,C>0$ such that for $\tau=t(1+i\sigma)$ with $0<t\le t_0$, $|\sigma|\le\Lambda$, and every $0<\gamma\le\gamma_0$:
\begin{gather*}
g_1(\tau)=\frac{e^{\tau/8}\,e^{A_0/\tau}}{\sqrt{2\pi\tau}}\Bigl[\int_0^{\gamma}e^{-\varsigma/\tau}\,\varsigma^{-1/2}\,\mathfrak b(\varsigma)\,d\varsigma+\varepsilon_1\Bigr]+\varepsilon_2,\\
|\varepsilon_1|\le C\,e^{-\gamma\varkappa},\qquad|\varepsilon_2|\le C\,t^{-1/2}e^{0.032/t}.
\end{gather*}
In particular $|g_1(\tau)|\le C\,t^{-1/2}\bigl(e^{A_0\varkappa}+e^{0.032/t}\bigr)$ for $|\sigma|\le\Lambda$.
\end{proposition}

For $|\sigma|\le1$ the second term is smaller than the first, and the bound is that of \cite[Proposition 7.1 (c)]{I}. The gain is in the range $1\le|\sigma|\le\Lambda$, where \cite{I} had only the exponent $0.483/t$: the size of $g_1$ is $e^{A_0\varkappa}=\exp(A_0/(t(1+\sigma^2)))$ in every direction, as long as this is above $e^{0.032/t}$.

\begin{proof}
By \eqref{eq:int} with $c=1$ and Lemma \ref{lem:E} (b),
\[
g_1(\tau)=\frac{e^{\tau/8}}{\sqrt{2\pi\tau}}\int e^{\Phi(u)/\tau}A(u)\Bigl[1+\int_0^\infty e^{-s/\tau}E(u,s)\,ds\Bigr]du
\]
over the line $\im u=t/2$. The integrand is analytic in $\im u>0$, and for fixed $\tau$ it tends to $0$ as $|\re u|\to\infty$, uniformly in $t/2\le\im u\le Y$ for every $Y$ (there $t\,\re(\Phi/\tau)\le-(\re u)^2/(2(1+\Lambda^2))+C(1+|\re u|)$, and the bracket is bounded by Lemma \ref{lem:E} (b)). So for small $t$ the line may be replaced by $\Gamma=\Gamma_L\cup\Gamma_1^-\cup\Gamma_0\cup\Gamma_1^+\cup\Gamma_R$ with
\begin{gather*}
\Gamma_0=\{u_\pm(r):0\le r\le\gamma\},\qquad\Gamma_1^\pm=\{u_\pm(r):\gamma\le r\le r_3\},\\
\Gamma_R=\{x+iy_3:x\ge x_3\},\qquad\Gamma_L=-\overline{\Gamma_R},
\end{gather*}
$r_3=A_0-\Phi_c(x_3)$. On $\Gamma$, $\im u\ge y_{\min}>0$ ($y$ is continuous and positive on $[0,x_3]$), so $|z|\le e^{-y_{\min}}$, $|A|\le C$, and the bracket is at most $\exp(C/\varkappa)\le\exp(C(1+\Lambda^2)t)$.

On $\Gamma_1^\pm$, $\Phi$ is real and at most $A_0-\gamma$, so $|e^{\Phi/\tau}|=e^{\Phi\varkappa}\le e^{(A_0-\gamma)\varkappa}$ if $\Phi\ge0$ and $\le1$ otherwise; the length is finite. This part is at most $C(e^{(A_0-\gamma)\varkappa}+1)$; the first term goes into $\varepsilon_1$ (as $|e^{A_0/\tau}|=e^{A_0\varkappa}$) and the second into $\varepsilon_2$. On $\Gamma_R$, by Lemma \ref{lem:graph} (e), (f): $|e^{\Phi/\tau}|\le e^{0.032/t}$ for $x\le4\Lambda+4$ and $\le e^{-x^2/(4(1+\Lambda^2)t)}$ beyond; $\Gamma_L$ is the mirror image. With $|(2\pi\tau)^{-1/2}e^{\tau/8}|\le Ct^{-1/2}$ these parts are in $\varepsilon_2$.

On $\Gamma_0$, $\Phi(u_\pm(r))=A_0-r$; with $\mathsf s=\pm(2r)^{1/2}$, $du=u'(\mathsf s)\,d\mathsf s$ and $d\mathsf s=dr/(2r)^{1/2}$, the two halves combine to
\[
e^{A_0/\tau}\Bigl[\int_0^{\gamma}e^{-r/\tau}r^{-1/2}\tilde a(r)\,dr+\int_0^{\gamma}\!\!\int_0^\infty e^{-(r+s)/\tau}r^{-1/2}\tilde e(r,s)\,ds\,dr\Bigr].
\]
In the double integral the part $r+s\le\gamma$ is, with $\varsigma=r+s$ and $r=\vartheta\varsigma$, $\int_0^\gamma e^{-\varsigma/\tau}\varsigma^{1/2}\int_0^1\vartheta^{-1/2}\tilde e(\vartheta\varsigma,(1-\vartheta)\varsigma)\,d\vartheta\,d\varsigma$; with the first integral this is $\int_0^\gamma e^{-\varsigma/\tau}\varsigma^{-1/2}\mathfrak b(\varsigma)\,d\varsigma$. The part $r+s>\gamma$ is in $\varepsilon_1$: on $\Gamma_0$, $|E(u,s)|\le c\,e^{2(cs)^{1/2}}$ for real $s\ge0$ with a constant $c$ (Lemmas \ref{lem:borel} (a), \ref{lem:E} (a)), and $2(cs)^{1/2}\le ts\varkappa+c/(t\varkappa)$ with $c/(t\varkappa)\le c(1+\Lambda^2)$; then $\int_{\gamma-r}^\infty e^{-s(1-t)\varkappa}ds=e^{-(\gamma-r)(1-t)\varkappa}/((1-t)\varkappa)$ and $e^{-r\varkappa}e^{-(\gamma-r)(1-t)\varkappa}\le e\cdot e^{-\gamma\varkappa}$, so this part is at most $C\varkappa^{-1}e^{-\gamma\varkappa}\int_0^\gamma r^{-1/2}dr\le C\,t\,e^{-\gamma\varkappa}$.

For the last statement take $\gamma=\gamma_0$: $\mathfrak b$ is bounded on $[0,\gamma_0]$ by Lemma \ref{lem:bfun} (a).
\end{proof}

\begin{proof}[Proof of Lemma \ref{lem:bfun} \textup{(b)}]
Take $\tau=t$ real, and $0<\gamma<\rho_0$. For fixed $J$: $\int_0^\gamma e^{-\varsigma/t}\varsigma^{-1/2}\mathfrak b(\varsigma)\,d\varsigma=\sum_{j<J}\mathfrak b_j\Gamma(j+\frac12)t^{j+1/2}+O(t^{J+1/2})$ (Watson's lemma), and $\varepsilon_1$, $e^{-A_0/t}\varepsilon_2$ are exponentially small. So Proposition \ref{prop:laplace1} gives $g_1(t)=e^{A_0/t}(2\pi)^{-1/2}e^{t/8}(\sum_{j<J}\mathfrak b_j\Gamma(j+\frac12)t^j+O(t^J))$. By \cite[Proposition 7.1 (c)]{I}, $g_1(t)=e^{A_0/t}(2/\sqrt5)^{1/2}(\sum_{j<J}a_jt^j+O(t^J))$. An asymptotic expansion in powers of $t$ is unique.
\end{proof}

\section{The saddle series is the same at every saddle}\label{sec:universal}

The function $\mathfrak b$ of \eqref{eq:b} was built at the saddle $u_0$. The same construction can be made at every critical point of every branch of the exponent, and the coefficients that come out are values of the same rational functions. This is what lets a second saddle say something about the series at $u_0$.

\subsection*{The setting}
Let $D\subset\C\smallsetminus2\pi\Z$ be a simply connected domain, and write $z=e^{i\hat u}$, $y=z/(1-z)$ for $\hat u\in D$. Let $\boldsymbol\Phi$ be analytic on $D$ with $\boldsymbol\Phi''=-1-y/2$, and $\mathbf A$ analytic on $D$ without zeros with $\mathbf A'/\mathbf A=\frac i2(1+y)$. (So $\boldsymbol\Phi$ is $-\hat u^2/2+\frac12\mathrm{Li}_2(e^{i\hat u})$ for some branch of the dilogarithm, plus a polynomial of degree at most $1$, and $\mathbf A$ is a constant times a branch of $e^{i\hat u/2}(1-e^{i\hat u})^{-1/2}$. The pair $\Phi$, $A$ of Section \ref{sec:setting} on the upper half-plane is an example.) Let $\hat u^*\in D$ be a critical point of $\boldsymbol\Phi$, $y^*=y(e^{i\hat u^*})$, and assume $\beta:=-\boldsymbol\Phi''(\hat u^*)=1+y^*/2\ne0$. As in Section \ref{sec:graph} there is a coordinate $\mathsf s$ near $\hat u^*$ with $\mathsf s^2/2=\boldsymbol\Phi(\hat u^*)-\boldsymbol\Phi(\hat u)$ (one of two, $\pm\mathsf s$), with the inverse $u(\mathsf s)$; put $a(\mathsf s)=\mathbf A(u(\mathsf s))u'(\mathsf s)$ and define $\tilde a$, $\tilde e$ and
\[
\mathfrak b^*(\varsigma)=\tilde a(\varsigma)+\varsigma\int_0^1\vartheta^{-1/2}\,\tilde e\bigl(\vartheta\varsigma,(1-\vartheta)\varsigma\bigr)\,d\vartheta=\sum_{j\ge0}\mathfrak b^*_j\varsigma^j
\]
by the formulas \eqref{eq:b}. This is analytic near $\varsigma=0$, because $(\hat u^*,0)\in\Omega$ and $E$ is analytic on $\Omega$ (Lemma \ref{lem:E}). Put $T_j=\mathfrak b^*_j\,\Gamma(j+\frac12)/(\mathfrak b^*_0\,\Gamma(\frac12))$; $\mathfrak b^*_0=\sqrt2\,\mathbf A(\hat u^*)\beta^{-1/2}\ne0$.

Let $p_n$, $n\ge0$, be the polynomials with $\mathrm{Li}_{-n}(z)=p_n(y)$: $p_0=y$, $p_{n+1}=y(1+y)\,p_n'$; they have integer coefficients. Let $\mathbb K=\Q[y,(1+y/2)^{-1}]$.

\begin{lemma}\label{lem:universal}
There are $\varrho_j\in\mathbb K$, $j\ge0$, with $\varrho_0=1$, depending on nothing but $j$, such that $T_j=\varrho_j(y^*)$ in every setting as above: for every $D$, $\boldsymbol\Phi$, $\mathbf A$, every critical point $\hat u^*$ with $\beta\ne0$, and both choices of $\mathsf s$.
\end{lemma}

\begin{proof}
\emph{The coefficients of $\mathfrak b^*$.} By Lemma \ref{lem:E} (c), $E(\hat u,s)=\sum_{i\ge1}\varepsilon_i(\hat u)s^{i-1}/(i-1)!$ near $s=0$, where $\varepsilon_0=1$ and every $\varepsilon_i$ is a polynomial with rational coefficients in the $\mathrm{Li}_{2-2k}(z)=p_{2k-2}(y)$. Let $a(\mathsf s)\,\varepsilon_i(u(\mathsf s))=\sum_kh_{i,k}\mathsf s^k$. Then $\tilde a(r)=\sqrt2\sum_mh_{0,2m}(2r)^m$ and $\tilde e(r,s)=\sqrt2\sum_{m\ge0,\,i\ge1}h_{i,2m}(2r)^ms^{i-1}/(i-1)!$. With $\varsigma\int_0^1\vartheta^{-1/2}(\vartheta\varsigma)^m((1-\vartheta)\varsigma)^{i-1}d\vartheta=\varsigma^{m+i}\,\Gamma(m+\frac12)(i-1)!/\Gamma(m+i+\frac12)$:
\begin{equation}\label{eq:bj}
\mathfrak b^*_j\,\Gamma(j+\tfrac12)=\sqrt2\sum_{m+i=j}2^m\,\Gamma(m+\tfrac12)\,h_{i,2m}=\sqrt{2\pi}\sum_{m+i=j}(2m-1)!!\,h_{i,2m}\qquad((-1)!!=1).
\end{equation}

\emph{The field.} Put $x=\hat u-\hat u^*$ and $X=ix$. On functions of $z$, $d/d\hat u=i\,z\,d/dz$; so $\boldsymbol\Phi^{(k)}=-i^{k-2}p_{k-2}(y)/2$ for $k\ge3$. As $x^2=-X^2$ and $i^{k-2}x^k=-X^k$,
\begin{gather*}
\boldsymbol\Phi(\hat u^*)-\boldsymbol\Phi(\hat u)=\frac\beta2x^2+\sum_{k\ge3}\frac{i^{k-2}p_{k-2}(y^*)}{2\,k!}x^k=-\frac\beta2X^2\Bigl(1+\sum_{k\ge1}c_kX^k\Bigr),\\
c_k=\frac{p_k(y^*)}{\beta\,(k+2)!}\in\mathbb K(y^*),
\end{gather*}
where $\mathbb K(y^*)$ denotes the set of the values at $y^*$ of the elements of $\mathbb K$. Put $S=i\mathsf s/\beta^{1/2}$ with the root $\beta^{1/2}=\mathsf s'(\hat u^*)$. Then $S^2=-\mathsf s^2/\beta=X^2(1+\sum c_kX^k)$ and $S=X+\cdots$, so $S=X(1+\sum c_kX^k)^{1/2}$, and $X=S(1+\sum_{k\ge1}d_kS^k)$ with $d_k\in\mathbb K(y^*)$. Next $z=z^*e^X$, $(1-z)/(1-z^*)=1-y^*(e^X-1)$ and $y=y^*e^X/(1-y^*(e^X-1))$ are power series in $X$ with coefficients in $\Q[y^*]$. So $\mathbf A(\hat u)/\mathbf A(\hat u^*)=e^{X/2}(1-y^*(e^X-1))^{-1/2}$ and every $\varepsilon_i(\hat u)$ are power series in $X$ over $\Q[y^*]$. Finally $u'(\mathsf s)=dx/d\mathsf s=\beta^{-1/2}\,dX/dS$. Together
\[
a(\mathsf s)\,\varepsilon_i(u(\mathsf s))=\mathbf A(\hat u^*)\,\beta^{-1/2}\sum_kg_{i,k}S^k,\qquad g_{i,k}\in\mathbb K(y^*),\quad g_{0,0}=1,
\]
and the $g_{i,k}$ are obtained from $y^*$ by a procedure in which $D$, the branches, the linear part of $\boldsymbol\Phi$, the constant in $\mathbf A$ and the choice of $\mathsf s$ do not occur: $g_{i,k}=G_{i,k}(y^*)$ with $G_{i,k}\in\mathbb K$. With $S^{2m}=(-\beta)^{-m}\mathsf s^{2m}$: $h_{i,2m}=\mathbf A(\hat u^*)\beta^{-1/2}(-\beta)^{-m}g_{i,2m}$, and by \eqref{eq:bj}
\[
T_j=\sum_{m+i=j}(2m-1)!!\,(-\beta)^{-m}\,g_{i,2m}=:\varrho_j(y^*),\qquad\varrho_j=\sum_{m+i=j}(2m-1)!!\,\bigl(-1-\tfrac y2\bigr)^{-m}G_{i,2m}\in\mathbb K .
\]
(The other choice of $\mathsf s$ replaces $\mathsf s$ by $-\mathsf s$ and changes neither $\tilde a$ nor $\tilde e$.)
\end{proof}

\begin{corollary}\label{cor:atphi}
$\sum_{j\ge0}a_j\tau^j=e^{\tau/8}\sum_{j\ge0}\varrho_j(\varphi)\,\tau^j$ as formal series. In particular $\varrho_j(\varphi)\in\Q(\sqrt5)$.
\end{corollary}

\begin{proof}
The setting of Section \ref{sec:graph} has $y^*=y(1/\varphi)=\varphi$, so $T_j=\mathfrak b_j\Gamma(j+\frac12)/(\mathfrak b_0\Gamma(\frac12))=\varrho_j(\varphi)$; Lemma \ref{lem:bfun} (b), with $\mathfrak b_0\Gamma(\frac12)(2\pi)^{-1/2}=(2/\sqrt5)^{1/2}$.
\end{proof}

\section{The parity of the coefficients}\label{sec:parity}

\begin{proposition}\label{prop:parity}
For every $j\ge0$: $a_j\in\Q$ if $j$ is even, and $a_j\in\Q\cdot\sqrt5$ if $j$ is odd. That is, the conjugation $\sqrt5\mapsto-\sqrt5$ of $\Q(\sqrt5)$ maps $a_j$ to $(-1)^ja_j$.
\end{proposition}

The first values $1,\ -\sqrt5/40,\ 69/3200,\ -1669\sqrt5/384000,\dots$ show it. In the recipe of \cite{I} for the $a_j$, which comes from the integral, we see no reason for it. The reason is on the side of the sum: there the function has an expansion by a second recipe, and that recipe has a symmetry, which is the formal shadow of $q\mapsto1/q$.

\subsection{The recipe on the side of the sum}
For a number $y$ with $D:=\frac12+y\ne0$ let
\begin{multline}\label{eq:recipeS}
S^\circ(T,h)=-\frac1h\sum_{m\ge3}p_{m-2}(y)\frac{T^m}{m!}+\Bigl(\frac14+\frac y2\Bigr)T+\frac12\sum_{m\ge2}p_{m-1}(y)\frac{T^m}{m!}-\frac h{24}\\
-\sum_{k\ge1}\frac{B_{2k}\,h^{2k-1}}{(2k)!}\sum_{m\ge0}p_{2k+m-2}(y)\frac{T^m}{m!},
\end{multline}
and let $s_j(y)$ be the coefficient of $h^j$ in $\langle e^{S^\circ(T,h)}\rangle$, where $\langle T^{2m}\rangle=(2m-1)!!\,(h/D)^m$ and $\langle T^{2m+1}\rangle=0$. With $T$ of the weight $\frac12$ and $h$ of the weight $1$ every term of $S^\circ$ has a positive weight, so this is a finite computation for each $j$; $s_0=1$ and $s_j\in\Q[y,(\frac12+y)^{-1}]$.

\begin{lemma}[the expansion from the sum]\label{lem:sumside}
For every $J\ge1$, as $h\to0+$:
\[
g_1(h/2)=\sum_{m\ge0}\frac{e^{-hm(m+1)/4}}{(e^{-h};e^{-h})_m}=e^{\pi^2/(10h)}\,(2/\sqrt5)^{1/2}\Bigl(\sum_{j<J}s_j(1/\varphi)\,h^j+O(h^J)\Bigr).
\]
Hence $a_j=2^j\,s_j(1/\varphi)$ for every $j\ge0$.
\end{lemma}

\begin{proof}
Let $Q=e^{-h}$ and, for $\re\mu>0$,
\[
\Psi(\mu)=-\frac{\mu^2}4+\frac{\pi^2}6-\mathrm{Li}_2(e^{-\mu}),\qquad\Psi'(\mu)=-\frac\mu2-\log(1-e^{-\mu}),\qquad\Psi''(\mu)=-\frac12-\frac1{e^\mu-1}.
\]
For real $\mu>0$, $\Psi''<0$ and $\Psi'$ falls from $+\infty$ to $-\infty$; the zero is $\mu^*=2\log\varphi$ ($1-\varphi^{-2}=\varphi^{-1}$). With $x_0=e^{-\mu^*}=\varphi^{-2}$: $x_0/(1-x_0)=1/\varphi$, $-\Psi''(\mu^*)=\frac12+\frac1\varphi=D$ at $y=1/\varphi$, and $\Psi(\mu^*)=-\log^2\varphi+\frac{\pi^2}6-\mathrm{Li}_2(\varphi^{-2})=\frac{\pi^2}{10}$, as $\mathrm{Li}_2(\varphi^{-2})=\frac{\pi^2}{15}-\log^2\varphi$.

(i) \emph{The terms.} $-\log(Q;Q)_m=\sum_{k=1}^m\psi(hk)$ with $\psi(v)=-\log(1-e^{-v})$, positive and decreasing; so it is at most $\frac1h\int_0^{hm}\psi=(\frac{\pi^2}6-\mathrm{Li}_2(e^{-hm}))/h$, and the $m$-th term of the sum is at most $e^{\Psi(hm)/h}$. Let $\delta=\mu^*/4$ and $\eta=\Psi(\mu^*)-\max(\Psi(\mu^*-\delta),\Psi(\mu^*+\delta))>0$. The terms with $hm\le\mu^*-\delta$ are at most $e^{\Psi(\mu^*-\delta)/h}$ each, and there are at most $\mu^*/h+1$ of them. For $hm\ge\mu^*+\delta$, by concavity $\Psi(\mu)\le\Psi(\mu^*+\delta)-c_1(\mu-\mu^*-\delta)$ with $c_1=-\Psi'(\mu^*+\delta)>0$, so these terms are at most $e^{\Psi(\mu^*+\delta)/h}e^{-c_1(m-m_1)}$, $m_1$ the first such $m$. Together the terms with $|hm-\mu^*|\ge\delta$ are at most $Ch^{-1}e^{(\Psi(\mu^*)-\eta)/h}$.

(ii) \emph{Poisson.} $f(m)=Q^{m(m+1)/4}(Q^{m+1};Q)_\infty/(Q;Q)_\infty$ is an entire function of $m$ that is the $m$-th term at the integers $m\ge0$. Let $\chi$ be smooth with $0\le\chi\le1$, $\chi=1$ on $[\mu^*-\delta,\mu^*+\delta]$ and $\chi=0$ outside $[\mu^*/2,3\mu^*/2]$. The terms are positive, so by (i) $g_1(h/2)=\sum_{m\in\Z}f(m)\chi(hm)+O(h^{-1}e^{(\Psi(\mu^*)-\eta)/h})$, and by Poisson's summation formula $\sum_mf(m)\chi(hm)=\sum_{k\in\Z}\hat I_k$, $\hat I_k=\int f(m)\chi(hm)e^{-2\pi ikm}dm$.

(iii) \emph{The summand.} Let $\mathfrak N=\{\mu:\mu^*/4\le\re\mu\le7\mu^*/4,\ |\im\mu|\le\mu^*/4\}$ and $x=e^{-\mu}$; on $\mathfrak N$, $|x|\le e^{-\mu^*/4}$ and $|1-x|\ge1-e^{-\mu^*/4}$. By $(xQ;Q)_\infty=(x;Q)_\infty/(1-x)$, by \cite[Lemma 3.1 (b)]{I} (with $z=x$ and $\tau=h/2$) and by $(Q;Q)_\infty=(2\pi/h)^{1/2}e^{-\pi^2/(6h)+h/24}(\tilde Q;\tilde Q)_\infty$, $\tilde Q=e^{-4\pi^2/h}$:
\begin{gather*}
f(\mu/h)=\Bigl(\frac h{2\pi}\Bigr)^{1/2}e^{\Psi(\mu)/h}\,\mathcal G(\mu,h),\\
\mathcal G(\mu,h)=\frac{e^{-\mu/4}}{(1-x)^{1/2}}\exp\Bigl(-\frac h{24}-\sum_{k=1}^{K-1}\frac{B_{2k}h^{2k-1}}{(2k)!}\mathrm{Li}_{2-2k}(x)-R_K(x,\tfrac h2)\Bigr)\frac1{(\tilde Q;\tilde Q)_\infty}.
\end{gather*}
$\mathcal G$ is analytic in $\mu$ near $\mathfrak N$, bounded there for $h\le h_0$, and $\mathcal G=\sum_{k<J}\mathfrak g_k(\mu)h^k+O(h^J)$ uniformly on $\mathfrak N$ ($K$ with $2K-1\ge J$), with analytic $\mathfrak g_k$. By Cauchy's bounds, $|\partial_\mu^n\mathcal G|\le C_n$ for real $\mu\in[\mu^*/2,3\mu^*/2]$.

(iv) \emph{$k\ne0$.} $\hat I_k=(2\pi h)^{-1/2}\int\mathcal G\chi\,e^{p/h}d\mu$ with $p(\mu)=\Psi(\mu)-2\pi ik\mu$; $\Psi'$ is real, so $|p'|\ge2\pi|k|$. Two integrations by parts ($\int ge^{p/h}=-h\int(g/p')'e^{p/h}$, no boundary terms) and $|e^{p/h}|\le e^{\Psi(\mu^*)/h}$ give $\sum_{k\ne0}|\hat I_k|\le C\,h^{3/2}e^{\Psi(\mu^*)/h}\sum_{k\ne0}k^{-2}$ (the derivatives of $\mathcal G\chi$ and of $\Psi$ are bounded on the support of $\chi$, and each step gains a factor $h/|p'|$); with $N$ integrations by parts the power is $h^{N-1/2}$, with $\sum_{k\ne0}|k|^{-N}$.

(v) \emph{$k=0$.} In $\hat I_0=(2\pi h)^{-1/2}\int\mathcal G\chi e^{\Psi/h}d\mu$ the part $\delta\le|\mu-\mu^*|\le2\delta$ is at most $Ch^{-1/2}e^{(\Psi(\mu^*)-\eta)/h}$. On $|v|\le\delta$, $v=\mu-\mu^*$, \cite[Lemma 6.1]{I} applies with $\tau=h$, the exponent $\Psi(\mu^*+v)-\Psi(\mu^*)\le-\kappa v^2$, $\beta=D$, and the amplitude $\mathcal G(\mu^*+v,h)$: this part of $\hat I_0$ is $e^{\Psi(\mu^*)/h}D^{-1/2}(\sum_{j<J}\tilde c_jh^j+O(h^J))$, where $\sum\tilde c_jh^j$ is the formal Gaussian integral of that lemma.

(vi) \emph{The recipe.} Put $T=-v$, so $x=x_0e^T$. The derivatives of $\Psi$ with respect to $T$ of the order $m\ge3$ are $-\mathrm{Li}_{2-m}(x)=-p_{m-2}$; $e^{-\mu/4}(1-x)^{-1/2}=x_0^{1/4}(1-x_0)^{-1/2}\exp(\frac T4+\frac12\sum_{m\ge1}\mathrm{Li}_{1-m}(x_0)\frac{T^m}{m!})$; and $\mathrm{Li}_{2-2k}(x_0e^T)=\sum_m\mathrm{Li}_{2-2k-m}(x_0)T^m/m!$. So the formal integrand of \cite[Lemma 6.1]{I} is $x_0^{1/4}(1-x_0)^{-1/2}e^{S^\circ(T,h)}$ at $y=1/\varphi$, with the moments of the recipe (the odd moments vanish, so the sign of $T$ does not matter; $(\tilde Q;\tilde Q)_\infty^{-1}=1+O(e^{-4\pi^2/h})$): $\tilde c_j=x_0^{1/4}(1-x_0)^{-1/2}s_j(1/\varphi)$. The constant is $x_0^{1/4}((1-x_0)D)^{-1/2}=\varphi^{-1/2}(\frac1{2\varphi}+\frac1{\varphi^2})^{-1/2}=(2\varphi/(2+\varphi))^{1/2}=(2/\sqrt5)^{1/2}$.

For the last statement compare with \cite[Proposition 7.1 (c)]{I} at $\tau=h/2$: two asymptotic expansions of the same function.
\end{proof}

\begin{lemma}[the symmetry of the recipe]\label{lem:duality}
$s_j(-1-y)=(-1)^j\,s_j(y)$ for every $j\ge0$, as rational functions of $y$.
\end{lemma}

\begin{proof}
Let $\iota(y)=-1-y$. \emph{The polynomials.} $y(1+y)$ is invariant under $\iota$, and $(p\circ\iota)'=-p'\circ\iota$; so $p_{n+1}\circ\iota=-y(1+y)(p_n\circ\iota)'$. With $p_1=y(1+y)$ this gives $p_n\circ\iota=(-1)^{n+1}p_n$ for $n\ge1$; and $p_0\circ\iota=-1-p_0$. (This is $\mathrm{Li}_{-n}(1/x)=(-1)^{n+1}\mathrm{Li}_{-n}(x)$.)

\emph{The series.} Write $S^\circ(T,h;y)$. We claim $S^\circ(-T,-h;\iota(y))=S^\circ(T,h;y)$, term by term. The term $-\frac1hp_{m-2}T^m$, $m\ge3$, gets the signs $(-1)\cdot(-1)^{m-1}\cdot(-1)^m=1$. For $m\ge2$, $\frac12p_{m-1}T^m$ gets $(-1)^m(-1)^m=1$. The linear term becomes $(\frac14+\frac{-1-y}2)(-T)=(\frac14+\frac y2)T$. The terms $h^{2k-1}p_{2k+m-2}T^m$ with $2k+m-2\ge1$ get $(-1)\cdot(-1)^{2k+m-1}\cdot(-1)^m=1$. There remain $-\frac h{24}$ and the term with $k=1$, $m=0$, which is $-\frac h{12}y$; together they become $\frac h{24}+\frac h{12}(-1-y)=-\frac h{24}-\frac h{12}y$.

\emph{The moments.} $\frac12+\iota(y)=-D$. So $s_j(\iota(y))$ is the coefficient of $h^j$ in $\langle e^{S^\circ(-T,-h;y)}\rangle$ with $\langle T^{2m}\rangle=(2m-1)!!\,((-h)/D)^m$. The odd moments vanish, so $T\mapsto-T$ changes nothing, and this is the series $\sum_js_j(y)h^j$ with $-h$ in the place of $h$.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:parity}]
$a_j=2^js_j(1/\varphi)$ (Lemma \ref{lem:sumside}), $s_j$ has rational coefficients, and $\frac12+y\ne0$ at $y=1/\varphi$ and at its conjugate $-\varphi=-1-1/\varphi=\iota(1/\varphi)$. So the conjugate of $a_j$ is $2^js_j(\iota(1/\varphi))=(-1)^ja_j$ by Lemma \ref{lem:duality}.
\end{proof}

\begin{corollary}\label{cor:conj}
$\displaystyle\sum_{j\ge0}\varrho_j(-1/\varphi)\,\tau^j=e^{-\tau/4}\sum_{j\ge0}\varrho_j(\varphi)\,(-\tau)^j$ as formal series.
\end{corollary}

\begin{proof}
By Corollary \ref{cor:atphi}, $\sum\varrho_j(\varphi)\tau^j=e^{-\tau/8}\sum a_j\tau^j$. Apply the conjugation of $\Q(\sqrt5)$ to the coefficients: it maps $\varphi$ to $-1/\varphi$, $\varrho_j(\varphi)$ to $\varrho_j(-1/\varphi)$ ($\varrho_j\in\mathbb K$, and $1+y/2\ne0$ at both points), and $a_j$ to $(-1)^ja_j$. So $\sum\varrho_j(-1/\varphi)\tau^j=e^{-\tau/8}\sum a_j(-\tau)^j=e^{-\tau/8}\cdot e^{-\tau/8}\sum\varrho_j(\varphi)(-\tau)^j$.
\end{proof}

\section{The conjugate saddle, and the radius of the Borel function}\label{sec:conjugate}

The saddle $u_0=i\log\varphi$ lies at the distance $0.48$ from the branch point $\hat u=0$ of $\Phi$, and $A_0-\Phi(0)=-\pi^2/30$: no region around $u_0$ that avoids $0$ is mapped by $A_0-\Phi$ onto a disc of a radius above $\pi^2/30=0.329$, which is less than $\gamma_0=0.493$. The saddle with $y^*=-1/\varphi$, the conjugate of $\varphi$, lies in a better place.

Let $\mathbb S=\{0<\re\hat u<2\pi\}$. On $\mathbb S$ the functions $\mathrm{Li}_2(e^{i\hat u})$, $\log(1-e^{i\hat u})$ and $A(\hat u)$ are continued analytically from $\im\hat u>0$; for $\im\hat u<0$:
\[
\mathrm{Li}_2(e^{i\hat u})=-\mathrm{Li}_2(e^{-i\hat u})-\frac{\pi^2}6+\frac{(\hat u-\pi)^2}2,\qquad\log(1-e^{i\hat u})=i(\hat u-\pi)+\log(1-e^{-i\hat u})
\]
(the inversion formula of the dilogarithm). Put
\[
\Phi^\sigma(\hat u)=-\frac{(\hat u-\pi)^2}2+\frac12\mathrm{Li}_2(e^{i\hat u})\quad(\hat u\in\mathbb S),\qquad\hat u^\sigma=\pi-i\log\varphi,\qquad\tilde f=-A_0-\Phi^\sigma,
\]
\[
\tilde G=\{\hat u:\ \pi-2.45<\re\hat u<\pi+2.45,\ -3.2<\im\hat u<2.2\}\subset\mathbb S,\qquad\rho_1=1.95 .
\]
$\Phi^\sigma=\Phi+\pi\hat u-\frac{\pi^2}2$ on $\im\hat u>0$; the pair $\Phi^\sigma$, $A$ on $D=\mathbb S$ is a setting of Section \ref{sec:universal}. At $\hat u^\sigma$: $z=-\varphi$, $y=-1/\varphi$.

\begin{lemma}[computer-assisted]\label{lem:conjugate}
\textup{(a)} $\tilde f$ is analytic on a neighbourhood of the closure of $\tilde G$, $|\tilde f'|\le7.2$ there, $|\tilde f|>2.0$ on the boundary of $\tilde G$, and $\hat u^\sigma$ is the only zero of $\tilde f$ in $\tilde G$: a double zero, with $\tilde f''(\hat u^\sigma)=1-\frac1{2\varphi}$.

\textup{(b)} There is an analytic function $\mathsf s$ on $\tilde G$ with $\mathsf s^2/2=\tilde f$ and $\mathsf s(\hat u^\sigma)=0$; it maps a subdomain of $\tilde G$ one-to-one onto the disc $|\mathsf s|^2/2<2.0$, and its inverse $u(\mathsf s)$ is analytic there with values in $\tilde G$.

\textup{(c)} The function $\mathfrak b^\sigma$ of Section \ref{sec:universal} for $\boldsymbol\Phi=\Phi^\sigma$, $\mathbf A=A$, $\hat u^*=\hat u^\sigma$ is analytic and bounded on $|\varsigma|\le\rho_1$. Hence $|\mathfrak b^\sigma_j|\le K_\sigma\,\rho_1^{-j}$ for all $j\ge0$.
\end{lemma}

\begin{proof}
(a) The closure of $\tilde G$ lies in $\mathbb S$. For $\im\hat u<0$, $\Phi^\sigma=-\frac{(\hat u-\pi)^2}4-\frac12\mathrm{Li}_2(e^{-i\hat u})-\frac{\pi^2}{12}$; at $\hat u^\sigma$: $(\hat u-\pi)^2=-\log^2\varphi$, $e^{-i\hat u}=-1/\varphi$, and $\mathrm{Li}_2(-1/\varphi)=-\frac{\pi^2}{15}+\frac12\log^2\varphi$, so $\Phi^\sigma(\hat u^\sigma)=-\frac{\pi^2}{20}$. $\tilde f'=(\hat u-\pi)+\frac i2\log(1-e^{i\hat u})$ vanishes at $\hat u^\sigma$ ($\log(1-z)=i(\hat u-\pi)+\log(1+\frac1\varphi)=2\log\varphi$), and $\tilde f''=1+\frac y2=1-\frac1{2\varphi}=0.69098$.

\emph{The bound for $\tilde f'$.} $|\hat u-\pi|\le(2.45^2+3.2^2)^{1/2}<4.031$. For $\hat u=\xi+i\eta$ in the closed rectangle with $\eta\ge0$: $|1-e^{i\hat u}|\le2$ and $|1-e^{i\hat u}|^2=(1-e^{-\eta})^2+4e^{-\eta}\sin^2\frac\xi2\ge\min_{0<w\le1}[(1-w)^2+4\sin^2(0.3458)\,w]\ge0.406$ (as $\frac\xi2\in[0.3458,\pi-0.3458]$), and $\re(1-e^{i\hat u})>0$; so $|\log(1-e^{i\hat u})|\le\max(|\log0.637|,\log2)+\frac\pi2<2.264$. For $\eta<0$: $\log(1-e^{i\hat u})=i(\hat u-\pi)+\log(1-e^{-i\hat u})$, and the last term is bounded in the same way. So $|\tilde f'|\le4.031+\frac12(4.031+2.264)<7.2$.

\emph{The boundary.} The program \texttt{oe2\_conjugate.py} evaluates $\tilde f$ in ball arithmetic at $103\,004$ points of the boundary of $\tilde G$, consecutive points at most $\delta=2\cdot10^{-4}$ apart, the corners among them: the smallest $|\tilde f|$ is $2.01045$. Every boundary point is within $\delta/2$ of a grid point along the boundary, so $|\tilde f|\ge2.01045-7.2\cdot10^{-4}>2.0$ on the boundary.

\emph{The zeros.} Between consecutive grid points $\tilde f$ moves by at most $7.2\,\delta<2.0$, so the change of the argument of $\tilde f$ along each piece is the principal argument of the quotient of the two end values. The program adds these, in ball arithmetic: the sum is $2\cdot2\pi$ (winding number $2.000000000\pm2\cdot10^{-21}$). So $\tilde f$ has exactly two zeros in $\tilde G$, with multiplicity, and $\hat u^\sigma$ is a double zero.

(b) $\tilde f(\hat u)/(\hat u-\hat u^\sigma)^2$ has no zeros on the simply connected $\tilde G$; put $\mathsf s=(\hat u-\hat u^\sigma)(2\tilde f/(\hat u-\hat u^\sigma)^2)^{1/2}$. On the boundary $|\mathsf s|^2/2>2.0$, and $\mathsf s$ has one simple zero in $\tilde G$; by Rouch\'e's theorem every $w$ with $|w|^2/2<2.0$ is taken by $\mathsf s$ exactly once in $\tilde G$.

(c) The points of $2\pi\Z$ nearest to $\tilde G$ are $0$ and $2\pi$, at the distance $\pi-2.45=0.6916$ from the vertical sides, and $\pi\cdot0.6916=2.1727>\rho_1$. For $|\varsigma|\le\rho_1$ and $0\le\vartheta\le1$: $|(2\vartheta\varsigma)^{1/2}|^2/2\le\rho_1<2.0$, so $u(\pm(2\vartheta\varsigma)^{1/2})$ lies in a compact subset of $\tilde G$, and $|(1-\vartheta)\varsigma|\le\rho_1<\pi\,\mathrm{dist}(\tilde G,2\pi\Z)$. So the pairs $(u(\pm(2\vartheta\varsigma)^{1/2}),(1-\vartheta)\varsigma)$ lie in a compact subset of $\Omega$, where $E$ is analytic and bounded (Lemma \ref{lem:E} (a)); $a(\mathsf s)$ is analytic on $|\mathsf s|^2/2\le\rho_1$; $\tilde a$ and $\tilde e$ are even in $\mathsf s$, so analytic in $r$; and $\vartheta^{-1/2}$ is integrable. Cauchy's estimate on $|\varsigma|=\rho_1$ gives the bound for the coefficients.
\end{proof}

\begin{theorem}\label{thm:radius}
\textup{(a)} There is $K$ with $|\mathfrak b_j|\le K\,\rho_1^{-j}$ for all $j\ge0$. So the function $\mathfrak b$ of \eqref{eq:b} is analytic in the disc $|\varsigma|<\rho_1=1.95$, which contains $[0,\gamma_0]$, and for $0\le\varsigma\le\gamma_0$ and every $J\ge0$
\[
\Bigl|\mathfrak b(\varsigma)-\sum_{j<J}\mathfrak b_j\varsigma^j\Bigr|\le\frac{K\,(\varsigma/\rho_1)^J}{1-\gamma_0/\rho_1}\le1.34\,K\,(\varsigma/\rho_1)^J .
\]
\textup{(b)} There is $K'$ with $|a_j|\le K'\,j!\,\rho_1^{-j}$ for all $j\ge0$.
\end{theorem}

\begin{proof}
(a) By Lemma \ref{lem:universal} for the setting of Lemma \ref{lem:conjugate} (c), $\varrho_j(-1/\varphi)=\mathfrak b^\sigma_j\Gamma(j+\frac12)/(\mathfrak b^\sigma_0\Gamma(\frac12))$, and $\varrho_j(\varphi)=\mathfrak b_j\Gamma(j+\frac12)/(\mathfrak b_0\Gamma(\frac12))$. Compare the coefficients of $\tau^j$ in Corollary \ref{cor:conj} multiplied by $e^{\tau/4}$:
\[
(-1)^j\,\frac{\mathfrak b_j\,\Gamma(j+\frac12)}{\mathfrak b_0}=\sum_{k=0}^j\frac{(1/4)^k}{k!}\cdot\frac{\mathfrak b^\sigma_{j-k}\,\Gamma(j-k+\frac12)}{\mathfrak b^\sigma_0}.
\]
For $0\le i\le j$: $\Gamma(i+\frac12)\le2\,\Gamma(j+\frac12)$ (the smallest value at these points is $\Gamma(\frac32)=\frac12\Gamma(\frac12)$, and $\Gamma$ increases from there). With Lemma \ref{lem:conjugate} (c): $|\mathfrak b_j|\le2\,|\mathfrak b_0/\mathfrak b^\sigma_0|\,K_\sigma\,\rho_1^{-j}\sum_k(\rho_1/4)^k/k!$. So $\sum\mathfrak b_j\varsigma^j$ converges on $|\varsigma|<\rho_1$; it is $\mathfrak b$ near $0$, and on $(0,\gamma_0]$ it agrees with the function of Lemma \ref{lem:bfun} (a), which is analytic near that interval and agrees with it near $0$.

(b) By Lemma \ref{lem:bfun} (b), $(2/\sqrt5)^{1/2}a_j=\sum_{i+m=j}c_i/(8^mm!)$ with $c_i=(2\pi)^{-1/2}\mathfrak b_i\Gamma(i+\frac12)$, $|c_i|\le K\,i!\,\rho_1^{-i}$; so $|a_j|\le C\,K\,j!\,\rho_1^{-j}\sum_m(\rho_1/8)^m/m!$.
\end{proof}

\begin{remark}
Numerically $(|a_j|/j!)^{1/j}$ approaches $5/(2\pi^2)=0.2533$ from below ($0.2058$, $0.2244$, $0.2321$, $0.2364$ at $j=20,40,60,80$): the true radius of $\sum\mathfrak b_j\varsigma^j$ should be $2\pi^2/5=3.948$, and $\rho_1$ is about half of it. Any $\rho_1>\gamma_0$ makes the next section work; the value $1.95$ decides how many terms may be kept.
\end{remark}

\section{Cutting a Laplace integral, and the series at $q=1$}\label{sec:cut1}

The step from a Laplace integral of a function with a known radius to a bound for the cut series is the same at $q=1$ and at $q=-1$, on the real axis and on a tilted ray. We state it once.

\begin{lemma}\label{lem:cut}
Let $0<\gamma<\rho$, $K>0$, and $\mathfrak b(\varsigma)=\sum_{j\ge0}\mathfrak b_j\varsigma^j$ with $|\mathfrak b_j|\le K\rho^{-j}$. Let $\re\tau>0$ and $|\omega|<\frac\pi2$ with $\varkappa':=\re(e^{i\omega}/\tau)>0$, and for $J\ge1$
\[
\mathfrak M_J(\varkappa')=\max\bigl\{\Gamma(j+\tfrac12)\,(\rho\varkappa')^{-j}:\ j\ \text{real},\ \min(J,0.9\,\gamma\varkappa')\le j\le J\bigr\}.
\]
\textup{(a)} For every $J\ge1$:
\[
\Bigl|\int_0^{\gamma e^{i\omega}}e^{-\varsigma/\tau}\varsigma^{-1/2}\mathfrak b(\varsigma)\,d\varsigma-\sum_{j<J}\mathfrak b_j\Gamma(j+\tfrac12)\tau^{j+1/2}\Bigr|\le\frac K{1-\gamma/\rho}\Bigl[\frac{10\,e^{-\gamma\varkappa'}}{\gamma^{1/2}\varkappa'}+\frac{2J\,\mathfrak M_J(\varkappa')}{\varkappa'^{1/2}}\Bigr].
\]
\textup{(b)} Let $c_i=(2\pi)^{-1/2}\mathfrak b_i\Gamma(i+\frac12)$ and $\sum_ja^\circ_j\tau^j=e^{\tau/8}\sum_ic_i\tau^i$ as formal series. Then $|a^\circ_j|\le K\,e^{\rho/8}\,j!\,\rho^{-j}$, and for every $J\ge1$ and $|\tau|\le1$:
\[
\Bigl|e^{\tau/8}\sum_{i<J}c_i\tau^i-\sum_{j<J}a^\circ_j\tau^j\Bigr|\le K\,e^{(1+\rho)/8}\,J!\,(|\tau|/\rho)^J\le C\,K\,e^{(1+\rho)/8}\,J\,\mathfrak M_J(\varkappa'),
\]
with an absolute constant $C$.

\textup{(c)} With an absolute constant $C_0$, for every $J\ge1$:
\[
\mathfrak M_J(\varkappa')\le C_0\max\Bigl\{\Bigl(\frac J{e\rho\varkappa'}\Bigr)^J,\ e^{-c_*\gamma\varkappa'}\Bigr\},\qquad c_*=0.9\Bigl(1+\log\frac\rho{0.9\gamma}\Bigr)>0.9,
\]
where the second entry is needed only if $0.9\gamma\varkappa'<J$. In particular, if $\theta\varkappa'\le J\le\rho\varkappa'$ with some $\theta>0$, then $\mathfrak M_J(\varkappa')\le C_0\,e^{-\min(\theta,\,0.9\gamma)\varkappa'}$, and the difference in \textup{(a)} is exponentially small in $\varkappa'$.
\end{lemma}

For $\omega=0$, $\varkappa'=\varkappa$; for $\omega=\arg\tau$, $\varkappa'=1/|\tau|$. For fixed $J$ and small $\tau$ the maximum is at $j=J$, and $\mathfrak M_J=\Gamma(J+\frac12)(\rho\varkappa')^{-J}$. The numbers $\Gamma(j+\frac12)(\rho\varkappa')^{-j}$ are smallest near $j=\rho\varkappa'$; a cut there is what is called an optimal truncation, and the result a superasymptotic approximation \cite[Definitions 2, 3]{Boyd}. Boyd states the rule that the error is then exponentially small as one of experience, proved for some classes of series. Part (c) proves it in the situation of the lemma, and also for a cut at any fixed fraction of $\rho\varkappa'$. The cut used below is of this second kind in most directions; at $q=-1$ and $\sigma$ near $8$ it is even beyond $\rho\varkappa'$, and there (c) is used directly, not its last sentence: the first entry with a base $J/(e\rho\varkappa')\le0.9701$, the second with $c_*\ge1.12$.

\begin{proof}
(a) On the ray $\varsigma=re^{i\omega}$: $|e^{-\varsigma/\tau}|=e^{-r\varkappa'}$, and $\int_0^{\infty e^{i\omega}}e^{-\varsigma/\tau}\varsigma^{j-1/2}d\varsigma=\Gamma(j+\frac12)\tau^{j+1/2}$. So the difference is
\[
\int_0^{\gamma e^{i\omega}}e^{-\varsigma/\tau}\varsigma^{-1/2}\Bigl(\mathfrak b(\varsigma)-\sum_{j<J}\mathfrak b_j\varsigma^j\Bigr)d\varsigma-\sum_{j<J}\mathfrak b_j\int_{\gamma e^{i\omega}}^{\infty e^{i\omega}}e^{-\varsigma/\tau}\varsigma^{j-1/2}\,d\varsigma .
\]
\emph{First term.} For $|\varsigma|\le\gamma$: $|\mathfrak b(\varsigma)-\sum_{j<J}\mathfrak b_j\varsigma^j|\le K(|\varsigma|/\rho)^J/(1-\gamma/\rho)$, so the term is at most $K(1-\gamma/\rho)^{-1}\rho^{-J}\Gamma(J+\frac12)\varkappa'^{-J-1/2}$, which is $K(1-\gamma/\rho)^{-1}\varkappa'^{-1/2}$ times the value $j=J$ in $\mathfrak M_J$.

\emph{Second term.} Always $\int_\gamma^\infty e^{-r\varkappa'}r^{j-1/2}dr\le\Gamma(j+\frac12)\varkappa'^{-j-1/2}$. If $j-\frac12\le0.9\gamma\varkappa'$: $r^{j-1/2}\le\gamma^{j-1/2}e^{(j-1/2)(r-\gamma)/\gamma}$ for $r\ge\gamma$ (concavity of the logarithm; for $j=0$ simply $r^{-1/2}\le\gamma^{-1/2}$), so the integral is at most $\gamma^{j-1/2}e^{-\gamma\varkappa'}/(\varkappa'-(j-\frac12)/\gamma)\le10\,\gamma^{j-1/2}e^{-\gamma\varkappa'}/\varkappa'$; with $|\mathfrak b_j|\le K\rho^{-j}$ and $\sum_j(\gamma/\rho)^j=(1-\gamma/\rho)^{-1}$ these terms give the first term of the bound. The other terms have $0.9\gamma\varkappa'<j<J$; each is at most $K\varkappa'^{-1/2}\mathfrak M_J(\varkappa')$, and there are fewer than $J$.

(b) $|c_i|\le K\,i!\,\rho^{-i}$, as $\Gamma(i+\frac12)\le\sqrt{2\pi}\,i!$. So $|a^\circ_j|=|\sum_{i+m=j}c_i/(8^mm!)|\le K\,j!\,\rho^{-j}\sum_m(\rho/8)^m/m!$. The difference is $\sum_{i<J}c_i\tau^i\sum_{m\ge J-i}(\tau/8)^m/m!$, at most
\[
\sum_{i<J}K\,i!\,\rho^{-i}|\tau|^i\,\frac{(|\tau|/8)^{J-i}e^{|\tau|/8}}{(J-i)!}\le K\,e^{|\tau|/8}\,J!\,\Bigl(\frac{|\tau|}\rho\Bigr)^J\sum_m\frac{(\rho/8)^m}{m!}.
\]
Finally $|\tau|\varkappa'=\cos(\arg\tau-\omega)\le1$ and $J!\le C\,J^{1/2}\Gamma(J+\frac12)$.

(c) $\log\Gamma$ is convex, so $\log(\Gamma(j+\frac12)(\rho\varkappa')^{-j})$ is convex in $j$, and its maximum over an interval is at an end. By Stirling's formula $\Gamma(j+\frac12)\le C_0\,j^je^{-j}$ for all $j>0$. At $j=J$ this gives $C_0(J/(e\rho\varkappa'))^J$. At the other end $j_1=0.9\gamma\varkappa'$, if $j_1<J$: $C_0(j_1/(e\rho\varkappa'))^{j_1}=C_0\exp(-j_1(1+\log\frac{\rho\varkappa'}{j_1}))=C_0e^{-c_*\gamma\varkappa'}$, and $c_*>0.9$ because $\rho>\gamma$. For $J\le\rho\varkappa'$: $(J/(e\rho\varkappa'))^J\le e^{-J}$.
\end{proof}

\begin{proposition}\label{prop:cut1}
For every $\Lambda>0$ there are $t_0,C>0$ such that for $\tau=t(1+i\sigma)$ with $0<t\le t_0$, $|\sigma|\le\Lambda$, and every $J\ge1$:
\[
\Bigl|g_1(\tau)-(2/\sqrt5)^{1/2}\,e^{A_0/\tau}\sum_{j<J}a_j\tau^j\Bigr|\le C\,t^{-1/2}\,e^{0.032/t}+C\,e^{A_0\varkappa}\,J\,\mathfrak M_J(\varkappa),
\]
with $\mathfrak M_J$ of Lemma \ref{lem:cut} for $\rho=\rho_1=1.95$ and $\gamma=\gamma_0=A_0$.
\end{proposition}

For fixed $J$ this is the remainder $O(|\tau|^J)$ of \cite[Proposition 7.1 (c)]{I}, now for every $\sigma$.

\begin{proof}
Let $D_J$ be the difference in Lemma \ref{lem:cut} (a) for the function $\mathfrak b$ of \eqref{eq:b}, with $\omega=0$, $\gamma=\gamma_0$, $\rho=\rho_1$ (Theorem \ref{thm:radius} (a)); $(1-\gamma_0/\rho_1)^{-1}<1.34$. By Proposition \ref{prop:laplace1} with $\gamma=\gamma_0$:
\[
g_1(\tau)=\frac{e^{\tau/8}e^{A_0/\tau}}{\sqrt{2\pi}}\sum_{j<J}\mathfrak b_j\Gamma(j+\tfrac12)\tau^j+\frac{e^{\tau/8}e^{A_0/\tau}}{\sqrt{2\pi\tau}}\,(D_J+\varepsilon_1)+\varepsilon_2 .
\]
By Lemma \ref{lem:bfun} (b), the series $a^\circ$ of Lemma \ref{lem:cut} (b) is $(2/\sqrt5)^{1/2}\sum a_j\tau^j$; so the first term differs from $(2/\sqrt5)^{1/2}e^{A_0/\tau}\sum_{j<J}a_j\tau^j$ by at most $C\,e^{A_0\varkappa}J\,\mathfrak M_J(\varkappa)$. Further $|(2\pi\tau)^{-1/2}e^{\tau/8}e^{A_0/\tau}|\le C|\tau|^{-1/2}e^{A_0\varkappa}$, and $|\tau|\varkappa=(1+\sigma^2)^{-1/2}\ge(1+\Lambda^2)^{-1/2}$, so $|\tau|^{-1/2}\varkappa^{-1/2}\le C$ and $|\tau|^{-1/2}\varkappa^{-1}\le Ct^{1/2}$. As $\gamma_0=A_0$, the terms with $e^{A_0\varkappa}e^{-\gamma_0\varkappa}=1$ (from $D_J$ and from $\varepsilon_1$) are at most $Ct^{-1/2}$, which is below the bound for $\varepsilon_2$.
\end{proof}

\section{The function near $q=-1$: the wider sector, and the side where it is small}\label{sec:minus1}

Near $q=-1$ the function is $\Oc(-e^{-\tau})=\frac12(1+i)g_i(\tau)+\frac12(1-i)g_{-i}(\tau)$ \cite[Section 2]{I}, and $g_{-i}(\tau)=\overline{g_i(\bar\tau)}$. We use the notation of \cite{I} for $c=i$:
\[
\Phi_i(u)=-\frac{u^2}2+\frac12\mathrm{Li}_2(i\,e^{iu}),\qquad x_0=-\frac\pi6,\qquad A_1=\frac{iV}2=\Phi_i(x_0),\qquad f=A_1-\Phi_i,
\]
and write $\hat u=u+\frac\pi2$, so that $i\,e^{iu}=e^{i\hat u}$; $A_i(u)=e^{iu/2}(1-e^{i\hat u})^{-1/2}$. In the variable $\hat u$ on the strip $\mathbb S$ this is a setting of Section \ref{sec:universal}, with the critical point $\hat u^*=\frac\pi3$, $y^*=e^{2\pi i/3}$, $\beta=f''(x_0)=\frac{\sqrt3}2e^{i\pi/6}$. For real $x$ \cite[Lemma 5.1 (a)]{I}:
\begin{equation}\label{eq:freal}
\re f(x)\ge\tfrac38(x-x_0)^2\ \text{ with equality for }-\tfrac\pi2\le x\le\tfrac{3\pi}2,\qquad\im f(x)=\tfrac12\bigl(V-\mathrm{Cl}_2(\hat x)\bigr)\ge0 .
\end{equation}
For $\tau=t(1+i\sigma)$ we write $\omega=\arg\tau=\arctan\sigma$; $|e^{A_1/\tau}|=\exp\bigl(\frac{V\sigma}{2t(1+\sigma^2)}\bigr)=\exp\bigl(\frac V{2t}\sin\omega\cos\omega\bigr)$.

\begin{lemma}[the wider sector]\label{lem:wider}
Let $\Lambda\ge\lambda$ and $\mathcal S_\Lambda=\{t(1+i\sigma):t>0,\ |\sigma|\le\Lambda\}$. With constants that depend on $\Lambda$:
\begin{itemize}
\item[(a)] \cite[Lemma 3.1 (b), (c)]{I} hold for $\tau\in\mathcal S_\Lambda$;
\item[(b)] for $\tau\in\mathcal S_\Lambda$ and $u$ on the line $\im u=t/2$, with $x=\re u$, the integrand $\mathfrak i_c(u)=e^{iu/2}e^{-u^2/(2\tau)}/(c\,e^{iu};Q)_\infty$ of \eqref{eq:int} satisfies $|\mathfrak i_c(u)|\le C\,t^{-C}\exp\bigl(\re(\Phi_c(x)/\tau)+\Lambda|x|\bigr)$, where $\Phi_c(x)=-\frac{x^2}2+\frac12\mathrm{Li}_2(c\,e^{ix})$;
\item[(c)] \cite[Proposition 7.1 (a)]{I} holds for $0\le\sigma\le\Lambda$: for every $J\ge1$, $g_i(\tau)=e^{A_1/\tau}(2/\sqrt3)^{1/2}(\sum_{j<J}b_j\tau^j+\varepsilon)$ with $|\varepsilon|\le C|\tau|^J$.
\end{itemize}
\end{lemma}

\begin{proof}
The proofs in \cite{I} use of the sector $\mathcal S$ only that it is a closed sector inside the right half-plane. In \cite[Lemma 3.1]{I}: the functions $r_K$ and $\rho_1$ are analytic in the closed sector $|\arg y|\le\arctan\Lambda$ with the same bounds (their poles are on the imaginary axis), and $\re y\ge|y|(1+\Lambda^2)^{-1/2}$, $t/|\tau|\ge(1+\Lambda^2)^{-1/2}$ take the place of the constant $\frac14$. (b) is the pointwise form of the bound that leads to \cite[(7.3)]{I}, where $|t\sigma/\tau|\le\Lambda$ now. In the proof of \cite[Proposition 7.1 (a)]{I}, $1+\sigma^2\le1+\Lambda^2$ takes the place of $1+\sigma^2\le16$: on the interval $I$, $\re((\Phi_i(x_0+v)-A_1)/\tau)\le-\frac38v^2/((1+\Lambda^2)t)$, and the segments and the rest of the line get the same constant in their exponents.
\end{proof}

\begin{lemma}\label{lem:small}
For all real $u$ and all $s\ge0$: $\ \re\Phi_i(u)-s\,\im\Phi_i(u)\le0.035\,(1+s^2)$.
\end{lemma}

In \cite[Lemma 5.1 (b)]{I} the constant was $V/8=0.127$, for $s\le\lambda$.

\begin{proof}
$\im\Phi_i(u)=\frac12\mathrm{Cl}_2(\hat u)$ and $\re\Phi_i(u)\le-\frac38(\hat u-\frac\pi3)^2\le0$, with equality for $0\le\hat u\le2\pi$ \eqref{eq:freal}. If $\mathrm{Cl}_2(\hat u)\ge0$ the left side is at most $0$. Otherwise $\hat u=2\pi j-y$ with an integer $j$ and $0<y<\pi$, and the left side is $\re\Phi_i(u)+\frac s2\mathrm{Cl}_2(y)$.

\emph{$j=0$.} $\re\mathrm{Li}_2(e^{i\hat u})=\frac{\pi^2}6-\frac{y(2\pi-y)}4$, so $\re\Phi_i(u)=-\frac12(y+\frac\pi2)^2+\frac{\pi^2}{12}-\frac{y(2\pi-y)}8=-\frac38y^2-\frac{3\pi}4y-\frac{\pi^2}{24}$, and the left side is at most $-\frac{\pi^2}{24}+\max_{0<y<\pi}[\frac s2\mathrm{Cl}_2(y)-\frac{3\pi}4y]$. $\mathrm{Cl}_2$ is concave on $(0,\pi)$, so the maximum is at the point $y^\circ$ with $2\sin(y^\circ/2)=e^{-3\pi/(2s)}$, and it equals $\frac s2\int_0^{y^\circ}\log\frac{\sin(y^\circ/2)}{\sin(x/2)}dx\le\frac s2\int_0^{y^\circ}\log\frac{y^\circ}x\,dx=\frac s2y^\circ\le\frac\pi6\,s\,e^{-3\pi/(2s)}$ ($\sin(x/2)/x$ decreases; $\arcsin x\le\frac\pi3x$ on $[0,\frac12]$). So it suffices that $\ell(s)\,s\le0.035s^2+0.4462$, where $\ell(s)=\frac\pi6e^{-3\pi/(2s)}$ is increasing and $0.4462<0.035+\frac{\pi^2}{24}$. For $s\le6.3$: $\ell(s)\le0.5236\,e^{-0.748}<0.2479$, and $0.035s^2+0.4462\ge2(0.035\cdot0.4462)^{1/2}s>0.2499\,s$. For $s\ge6.3$ it suffices that $\ell(s)\le r(s)=0.035s+0.4462/s$, which is increasing there; on $[6.3,7.5]$, $[7.5,9.5]$, $[9.5,12.5]$, $[12.5,15]$ the value of $\ell$ at the right end is below $0.2794$, $0.3189$, $0.3592$, $0.3825$, and $r$ at the left end is above $0.2913$, $0.3219$, $0.3794$, $0.4731$. For $s\ge15$: $\ell(s)\le0.5236\le0.035\cdot15$.

\emph{$j=1$.} Here $\hat u=2\pi-y\in(\pi,2\pi)$ and $\re\Phi_i(u)=-\frac38(\frac{5\pi}3-y)^2$. ($\alpha$) With $\mathrm{Cl}_2(y)\le V$ and $\frac{5\pi}3-y\ge\frac{2\pi}3$ the left side is at most $\frac{sV}2-\frac{\pi^2}6$. ($\beta$) $\mathrm{Cl}_2$ is concave with $\mathrm{Cl}_2(\pi)=0$, $\mathrm{Cl}_2'(\pi)=-\log2$, so $\mathrm{Cl}_2(y)\le(\pi-y)\log2$; with $z=\pi-y$ the left side is at most $-\frac38(\frac{2\pi}3+z)^2+\frac{s\log2}2z\le-\frac{\pi^2}6+\frac23(\frac{s\log2}2-\frac\pi2)_+^2$. For $s\le10$, ($\beta$) gives at most $-\frac{\pi^2}6$ for $s\le\pi/\log2=4.53$, and beyond at most its value $0.749$ at $s=10$, while $0.035(1+s^2)\ge0.753$ for $s\ge4.53$. For $s\ge10$, ($\alpha$): $0.035s^2-\frac V2s+0.035+\frac{\pi^2}6\ge0$ for $s\ge9.39$.

\emph{$j\ne0,1$.} Then $|\hat u-\frac\pi3|\ge\frac{7\pi}3$, $\re\Phi_i(u)<-20.1$, and $\frac{sV}2-20.1\le0.035(1+s^2)$ for all $s$ (the discriminant is negative).
\end{proof}

\begin{corollary}\label{cor:small}
For every $\Lambda\ge\lambda$ there are $t_0,C$ such that for $0<t\le t_0$ and $-\Lambda\le\sigma\le0$: $\ |g_i(\tau)|\le C\,t^{-C}e^{0.035/t}$.
\end{corollary}

\begin{proof}
By Lemma \ref{lem:wider} (b), $|g_i(\tau)|\le Ct^{-C}\int_\R\exp(\re(\Phi_i(x)/\tau)+\Lambda|x|)dx$, and $t\,\re(\Phi_i(x)/\tau)=(\re\Phi_i-s\,\im\Phi_i)/(1+s^2)$ with $s=-\sigma\ge0$. This is at most $0.035$ by Lemma \ref{lem:small}; for $|x|\ge8+2\Lambda$, by \eqref{eq:freal}, $\re\Phi_i-s\,\im\Phi_i\le-\frac38(x-x_0)^2+\frac{\Lambda V}2\le-\frac{x^2}8$.
\end{proof}

\section{The Borel function at $q=-1$, and the Laplace form on the real axis}\label{sec:borelminus}

Constants of this section and the next:
\begin{gather*}
G_i=\{u:\ -1.42<\re u<0.55,\ -1.1<\im u<1.0\},\\
\rho_G=0.3855,\qquad R=0.385,\qquad s_1=0.4,\qquad\gamma_1=0.2 .
\end{gather*}

\begin{lemma}[computer-assisted]\label{lem:Gi}
\textup{(a)} $f$ is analytic on a neighbourhood of the closure of $G_i$, $|f'|\le6$ there, $|f|>\rho_G$ on the boundary of $G_i$, and $x_0$ is the only zero of $f$ in $G_i$, a double zero.

\textup{(b)} There is an analytic $\mathsf s$ on $G_i$ with $\mathsf s^2/2=f$, $\mathsf s(x_0)=0$, $\mathsf s'(x_0)=(\frac{\sqrt3}2)^{1/2}e^{i\pi/12}$; it maps a subdomain of $G_i$ one-to-one onto the disc $|\mathsf s|^2/2<\rho_G$; the inverse $u(\mathsf s)$ is analytic there with values in $G_i$, and $\Phi_i(u(\mathsf s))=A_1-\mathsf s^2/2$. Every $u\in G_i$ with $|f(u)|<\rho_G$ is $u(\mathsf s(u))$.

\textup{(c)} $\re\hat u\ge0.1507$ on the closure of $G_i$. Hence $E_i(u,s):=E(\hat u,s)$ is analytic and bounded on a neighbourhood of $\overline{G_i}\times\{|s|\le s_1\}$.

\textup{(d)} The function $\mathfrak b_i=\mathfrak b^*$ of Section \ref{sec:universal} for this setting, formed with $u(\mathsf s)$ of \textup{(b)}, is analytic and bounded on $|\varsigma|\le R$; so $\mathfrak b_i(\varsigma)=\sum_j\mathfrak b_{i,j}\varsigma^j$ with $|\mathfrak b_{i,j}|\le K\,R^{-j}$. Further $\mathfrak b_i(0)\,\Gamma(\frac12)(2\pi)^{-1/2}=(2/\sqrt3)^{1/2}$.
\end{lemma}

\begin{proof}
(a) On $\overline{G_i}$: $0.1507\le\re\hat u\le2.1208$ and $|\im\hat u|\le1.1$, inside $\mathbb S$. $f'=u+\frac i2\log(1-e^{i\hat u})$ and $1-e^{i\hat u}=-2i\sin(\hat u/2)e^{i\hat u/2}$. On $\overline{G_i}$: $|e^{i\hat u/2}|\in[e^{-0.5},e^{0.55}]$ and $|\sin\frac{\hat u}2|^2=\sin^2\frac{\re\hat u}2+\sinh^2\frac{\im\hat u}2\in[\sin^2(0.0753),\ \sin^2(1.0604)+\sinh^2(0.55)]$, so $0.091\le|1-e^{i\hat u}|\le3.7$; the imaginary part of the logarithm is $-\frac\pi2+\arg\sin\frac{\hat u}2+\frac{\re\hat u}2$ with $|\arg\sin\frac{\hat u}2|<\frac\pi2$, so it lies in $(-\pi,1.07)$. Hence $|\log(1-e^{i\hat u})|\le(2.4^2+\pi^2)^{1/2}<4$ and $|f'|\le(1.42^2+1.1^2)^{1/2}+2<6$. The program \texttt{oe2\_geometry.py} (part B1) evaluates $f$ in ball arithmetic at the $40\,700$ points of spacing $2\cdot10^{-4}$ on the boundary: the smallest $|f|$ is $0.3866$, so $|f|\ge0.3866-6\cdot10^{-4}>\rho_G$ on the boundary; and the sum of the principal arguments of the quotients of consecutive values is $2\cdot2\pi$. As in Lemma \ref{lem:conjugate} (a), $f$ has exactly two zeros in $G_i$; $f(x_0)=f'(x_0)=0$, $f''(x_0)\ne0$.

(b) As Lemma \ref{lem:conjugate} (b). For the last sentence: $\mathsf s(u)$ lies in the disc, and $u(\mathsf s(u))$ and $u$ are two points of $G_i$ with the same value of $\mathsf s$, which is taken once.

(c) $\re\hat u\ge\frac\pi2-1.42=0.150796$. For $u\in\overline{G_i}$ the nearest point of $2\pi\Z$ to $\hat u$ is $0$, so $\pi\,\mathrm{dist}(\hat u,2\pi\Z)\ge0.4734>s_1$, and $(\hat u,s)\in\Omega$ for $|s|\le s_1$, with a margin; Lemma \ref{lem:E} (a).

(d) For $|\varsigma|\le R$ and $0\le\vartheta\le1$: $|\vartheta\varsigma|\le R<\rho_G$, so $u(\pm(2\vartheta\varsigma)^{1/2})$ lies in a compact subset of $G_i$, and $|(1-\vartheta)\varsigma|\le R<s_1$; so the integrand in the definition of $\mathfrak b^*$ is analytic in $\varsigma$ and bounded, by (c). $\mathfrak b_i(0)=\sqrt2A_i(x_0)u'(0)$ with $A_i(x_0)=e^{-i\pi/12}(1-e^{i\pi/3})^{-1/2}=e^{i\pi/12}$ and $u'(0)=(2/\sqrt3)^{1/2}e^{-i\pi/12}$.
\end{proof}

\begin{lemma}[computer-assisted]\label{lem:realaxis}
\textup{(a)} On $(-\frac\pi2,\frac{7\pi}6)$ the real and the imaginary part of $f(x)$ are non-negative, and each increases strictly with $|x-x_0|$.

\textup{(b)} There are exactly two real points $x^-<x_0<x^+$ in $(-\frac\pi2,\frac{7\pi}6)$ with $|f(x^\pm)|=\gamma_1$: $x^-=-1.170830807\dots$, $x^+=0.172992335\dots$; both lie in $G_i$. With $2\alpha^\pm=\arg f(x^\pm)$: $2\alpha^-=0.66737\dots$, $2\alpha^+=0.42794\dots$, and $\mathsf s(x^+)=\mathsf s_1e^{i\alpha^+}$, $\mathsf s(x^-)=-\mathsf s_1e^{i\alpha^-}$, $\mathsf s_1=(2\gamma_1)^{1/2}$. Further $\delta:=x_0-x^-=0.64723\dots<x^+-x_0$ and
\[
\kappa_0:=\tfrac38\delta^2=\gamma_1\cos(2\alpha^-)=0.15709\dots .
\]
\textup{(c)} For $\mathsf s=\pm\mathsf s_1e^{i\alpha}$ with $0\le\alpha\le\alpha^\pm$, and $0\le\sigma\le\lambda$: $\ \re((\Phi_i(u(\mathsf s))-A_1)/\tau)\le-\kappa_0\varkappa$.

\textup{(d)} For real $x$ outside $(x^-,x^+)$ and $0\le\sigma\le\lambda$: $\ \re(\Phi_i(x)/\tau)\le\re(A_1/\tau)-\kappa_0\varkappa$.
\end{lemma}

\begin{proof}
(a) \eqref{eq:freal}; $\mathrm{Cl}_2'(x)=-\log(2\sin\frac x2)$ is positive on $(0,\frac\pi3)$ and negative on $(\frac\pi3,\frac{5\pi}3)$, so $\mathrm{Cl}_2$ has its maximum $V$ at $\frac\pi3$ and $V-\mathrm{Cl}_2(\hat x)$ increases with $|\hat x-\frac\pi3|$ on $(0,\frac{5\pi}3)$.

(b) By (a), $|f(x)|$ increases strictly with $|x-x_0|$ from $0$, and $f(x)$ lies in the closed first quadrant. The program (part C2) brackets each of the two points in an interval of the length $10^{-12}$ by bisection, with the comparisons $|f|\lessgtr\gamma_1$ certified in ball arithmetic, and encloses the arguments. The real part of $f(x^-)$ is $\frac38\delta^2$ and equals $\gamma_1\cos(2\alpha^-)$. The signs: $\mathsf s(x)^2=2f(x)$ has its argument in $[0,\frac\pi2]$, $\mathsf s(x)$ is continuous without zero on each side of $x_0$, and near $x_0$ it is $(x-x_0)(\frac{\sqrt3}2)^{1/2}e^{i\pi/12}(1+o(1))$.

(c) $\Phi_i-A_1=-\gamma_1e^{2i\alpha}$ and $1/\tau=e^{-i\omega}\cos\omega/t$ with $0\le\omega<\frac\pi2$; so the left side is $-\gamma_1\cos(2\alpha-\omega)\cos\omega/t=-\gamma_1\varkappa\cos(2\alpha-\omega)/\cos\omega$. If $2\alpha\le2\omega$, then $|2\alpha-\omega|\le\omega$ and the quotient is at least $1\ge\cos(2\alpha^-)$. Otherwise $0\le\omega<\alpha$ and $0<2\alpha-\omega\le2\alpha\le2\alpha^-<\frac\pi2$ ($\alpha^+<\alpha^-$), so the quotient is at least $\cos(2\alpha^-)$.

(d) $t\,\re(\Phi_i(x)/\tau)=(\re\Phi_i+\sigma\,\im\Phi_i)/(1+\sigma^2)$; by \eqref{eq:freal}, $\re\Phi_i(x)\le-\frac38\delta^2$ outside $(x^-,x^+)$ and $\im\Phi_i(x)\le\frac V2$ for all real $x$, and $\sigma\ge0$; $\re(A_1/\tau)=\frac{V\sigma}{2t(1+\sigma^2)}$.
\end{proof}

\begin{proposition}[the Laplace form on the real axis]\label{prop:laplacei}
There are $t_0,C$ such that for $0<t\le t_0$ and $0\le\sigma\le\lambda$:
\[
g_i(\tau)=\frac{e^{\tau/8}\,e^{A_1/\tau}}{\sqrt{2\pi\tau}}\Bigl[\int_0^{\gamma_1}e^{-\varsigma/\tau}\,\varsigma^{-1/2}\,\mathfrak b_i(\varsigma)\,d\varsigma+\varepsilon\Bigr],\qquad|\varepsilon|\le C\,t^{-C}e^{-\kappa_0\varkappa}.
\]
\end{proposition}

\begin{proof}
By \eqref{eq:int}, $g_i(\tau)=(2\pi\tau)^{-1/2}e^{\tau/8}\int\mathfrak i(u)\,du$ over the line $\im u=t/2$, with $\mathfrak i=\mathfrak i_i$ of Lemma \ref{lem:wider} (b), $z=e^{i\hat u}$.

\emph{The integrand on the line, inside $G_i$.} There $|z|=e^{-t/2}$. By Lemma \ref{lem:borel} (b), $\log(1/(z;Q)_\infty)=\frac{\mathrm{Li}_2(z)}{2\tau}-\frac12\log(1-z)+\int_0^{s_1}e^{-s/\tau}\hat\rho(\hat u,s)ds+\eta_2$, and by Lemma \ref{lem:borel} (a), $|\eta_2|\le\int_{s_1}^\infty e^{-s\varkappa}\frac{ds}{2t}\le e^{-s_1\varkappa}/(2t\varkappa)\le8e^{-s_1\varkappa}$ ($1-e^{-t/2}\ge t/3$; $t\varkappa\ge\frac1{16}$). Let $c_1$ be a bound for $|\hat\rho(\hat u,s)|$ on $\overline{G_i}\times[0,s_1]$ and $\hat\rho^\circ=\hat\rho\cdot1_{[0,s_1]}$. As in Lemma \ref{lem:E}: $\exp(\int_0^{s_1}e^{-s/\tau}\hat\rho\,ds)=1+\int_0^\infty e^{-s/\tau}E^\circ ds$ with the convolution exponential $E^\circ$ of $\hat\rho^\circ$; $|E^\circ(s)|\le c_1e^{2(c_1s)^{1/2}}$, and $E^\circ=E_i$ on $[0,s_1]$, because a convolution on $[0,s]$ uses only the values on $[0,s]$. With $2(c_1s)^{1/2}\le ts\varkappa+c_1/(t\varkappa)$: $|\int_{s_1}^\infty e^{-s/\tau}E^\circ ds|\le Ce^{-s_1\varkappa}$. So
\begin{equation}\label{eq:ibracket}
\mathfrak i(u)=e^{\Phi_i(u)/\tau}A_i(u)\Bigl[1+\int_0^{s_1}e^{-s/\tau}E_i(u,s)\,ds+\eta\Bigr],\qquad|\eta|\le C\,e^{-s_1\varkappa},
\end{equation}
and the bracket without $\eta$ is bounded on $\overline{G_i}$.

\emph{The far part,} $\re u\notin(x^-,x^+)$. By Lemma \ref{lem:wider} (b) and Lemma \ref{lem:realaxis} (d), $|\mathfrak i(u)|\le Ct^{-C}|e^{A_1/\tau}|e^{-\kappa_0\varkappa}e^{8\lambda}$ for $|x|\le8$; for $|x|\ge8$, $\re\Phi_i+\sigma\im\Phi_i\le-\frac38(x-x_0)^2+\frac{\lambda V}2\le-\frac{x^2}8$ and $|\mathfrak i|\le Ct^{-C}e^{-x^2/(128t)+\lambda|x|}$, which is smaller. So this part of the integral is at most $Ct^{-C}|e^{A_1/\tau}|e^{-\kappa_0\varkappa}$.

\emph{The near part,} the segment from $x^-+\frac{it}2$ to $x^++\frac{it}2$, inside $G_i$. On it $|\Phi_i(u)-\Phi_i(\re u)|\le3t$ and $|\tau|\ge t$, so $|e^{\Phi_i(u)/\tau}|\le C|e^{A_1/\tau}|$, and the term with $\eta$ in \eqref{eq:ibracket} contributes at most $C|e^{A_1/\tau}|e^{-s_1\varkappa}$. The rest is the integral of the model
\[
\mathfrak m(u)=e^{\Phi_i(u)/\tau}A_i(u)\Bigl[1+\int_0^{s_1}e^{-s/\tau}E_i(u,s)\,ds\Bigr],
\]
which is analytic on a neighbourhood of $\overline{G_i}$ (Lemma \ref{lem:Gi} (c)): the unit circle is no boundary for $\mathfrak m$, because the product itself does not occur in it. By Cauchy's theorem the integral of $\mathfrak m$ over the segment equals the integral over the path: from $x^-+\frac{it}2$ down to $x^-$; the image under $u(\cdot)$ of the arc from $\mathsf s(x^-)=-\mathsf s_1e^{i\alpha^-}$ to $-\mathsf s_1$ on $|\mathsf s|=\mathsf s_1$; the image of $[-\mathsf s_1,\mathsf s_1]$; the image of the arc from $\mathsf s_1$ to $\mathsf s_1e^{i\alpha^+}=\mathsf s(x^+)$; from $x^+$ up to $x^++\frac{it}2$. (The images lie in $G_i$ as $\gamma_1<\rho_G$, and end at $x^\pm$ by Lemma \ref{lem:Gi} (b).) On the two arcs $|\mathfrak m|\le C|e^{A_1/\tau}|e^{-\kappa_0\varkappa}$ by Lemma \ref{lem:realaxis} (c); on the two vertical pieces the same with another $C$. On the image of $[-\mathsf s_1,\mathsf s_1]$, $\Phi_i=A_1-\mathsf s^2/2$, and as in the proof of Proposition \ref{prop:laplace1}, with $r=\mathsf s^2/2$,
\[
\int\mathfrak m\,du=e^{A_1/\tau}\Bigl[\int_0^{\gamma_1}e^{-r/\tau}r^{-1/2}\tilde a_i(r)\,dr+\int_0^{\gamma_1}\!\!\int_0^{s_1}e^{-(r+s)/\tau}r^{-1/2}\tilde e_i(r,s)\,ds\,dr\Bigr],
\]
where $\tilde a_i$, $\tilde e_i$ are the functions $\tilde a$, $\tilde e$ of \eqref{eq:b} for this setting. The part $r+s\le\gamma_1$ of the double integral (it lies in $s\le s_1$) gives, with the first integral, $\int_0^{\gamma_1}e^{-\varsigma/\tau}\varsigma^{-1/2}\mathfrak b_i(\varsigma)d\varsigma$; the part $r+s>\gamma_1$ is at most $Ce^{-\gamma_1\varkappa}/\varkappa$.

Dividing by $|e^{A_1/\tau}|$ gives $\varepsilon$, with the exponents $\kappa_0$, $s_1$ and $\gamma_1$, of which $\kappa_0$ is the smallest.
\end{proof}

\begin{remark}
For $\mathsf s>0$ the path of steepest descent has $\im u<0$, that is $|z|>1$, where Lemma \ref{lem:borel} (b) does not hold and the product has poles. The proof never uses the product there: on the line $\im u=t/2$ the product is replaced by the model $\mathfrak m$, where Lemma \ref{lem:borel} is exact, and only $\mathfrak m$ is moved.
\end{remark}

\begin{corollary}\label{cor:bj}
\textup{(a)} As formal series, $(2/\sqrt3)^{1/2}\sum_jb_j\tau^j=(2\pi)^{-1/2}e^{\tau/8}\sum_j\mathfrak b_{i,j}\Gamma(j+\frac12)\tau^j$.

\textup{(b)} There is $K$ with $|b_j|\le K\,j!\,R^{-j}$ for all $j\ge0$, $R=0.385$.

\textup{(c)} For $0<t\le t_0$, $0\le\sigma\le\lambda$ and every $J\ge1$, with $\mathfrak M_J$ of Lemma \ref{lem:cut} for $\rho=R$, $\gamma=\gamma_1$:
\[
\Bigl|g_i(\tau)-(2/\sqrt3)^{1/2}e^{A_1/\tau}\sum_{j<J}b_j\tau^j\Bigr|\le C\,t^{-C}\,|e^{A_1/\tau}|\,\bigl(e^{-\kappa_0\varkappa}+J\,\mathfrak M_J(\varkappa)\bigr).
\]
\end{corollary}

\begin{proof}
(a) For $\sigma=0$ and fixed $J$, Proposition \ref{prop:laplacei} and Watson's lemma give $g_i(t)=e^{A_1/t}(2\pi)^{-1/2}e^{t/8}(\sum_{j<J}\mathfrak b_{i,j}\Gamma(j+\frac12)t^j+O(t^J))$; compare with \cite[Proposition 7.1 (a)]{I} at $\sigma=0$. (b) Lemma \ref{lem:cut} (b) and Lemma \ref{lem:Gi} (d). (c) Lemma \ref{lem:cut} (a), (b) with $\omega=0$ in Proposition \ref{prop:laplacei}, as in the proof of Proposition \ref{prop:cut1}; $(1-\gamma_1/R)^{-1}<2.1$, and $\gamma_1\ge\kappa_0$.
\end{proof}

\section{The dual factor}\label{sec:dual}

On the real axis of the Borel plane the gain at the end of the integral is $e^{-\gamma\varkappa}$, with $\varkappa=\cos\omega/|\tau|$. For $\sigma$ of the size $1$ and more this is not enough. The integral has to be taken in the direction of $\tau$, where the gain is $e^{-\gamma/|\tau|}$; and turning the ray of Lemma \ref{lem:borel} from the real axis to that direction crosses poles of $\hat\rho$. What they contribute is a second product, in the dual variable.

For fixed $\hat u\notin2\pi\Z$ the function $\hat\rho(\hat u,\cdot)$ of Lemma \ref{lem:borel} is meromorphic in $\C$, with poles only at the points $\pm\pi n(\hat u-2\pi k)$, $n\ge1$, $k\in\Z$; and $E(\hat u,\cdot)$ is analytic in the plane cut along the rays from these points away from $0$ (the proof of Lemma \ref{lem:E} (a): the domain is star-shaped).

\begin{lemma}\label{lem:dual}
Let $\tau=|\tau|e^{i\omega}$ with $0<\omega<\frac\pi2$, $z=e^{i\hat u}$, and $\tilde z_k=e^{-\pi(\hat u-2\pi k)/\tau}$ for $k\in\Z$.

\textup{(a)} Let $\im\hat u>0$ and $\arg(\hat u-2\pi k)\ne\omega$ for all $k$, and $\mathcal K=\{k:0<\arg(\hat u-2\pi k)<\omega\}$. Then $|\tilde z_k|<1$ for $k\in\mathcal K$ and
\[
\int_0^\infty e^{-s/\tau}\hat\rho(\hat u,s)\,ds=\int_0^{\infty e^{i\omega}}e^{-s/\tau}\hat\rho(\hat u,s)\,ds-\sum_{k\in\mathcal K}\log(1-\tilde z_k).
\]
\textup{(b)} Let $D_\omega=\{\hat u:\ 0<\re\hat u<2\pi,\ \im(\hat ue^{-i\omega})<0<\im((\hat u-2\pi)e^{-i\omega})\}$, the part of the strip $\mathbb S$ between the lines $e^{i\omega}\R$ and $2\pi+e^{i\omega}\R$. The function $\mathfrak B_\omega(\hat u)=1+\int_0^{\infty e^{i\omega}}e^{-s/\tau}E(\hat u,s)\,ds$ is analytic on $D_\omega$, and for $\hat u\in D_\omega$, with $\mathrm{Li}_2(e^{i\hat u})$ and $(1-e^{i\hat u})^{-1/2}$ continued to $\mathbb S$ as in Section \ref{sec:conjugate},
\[
\frac{\prod_{k\le0}(1-\tilde z_k)}{(z;Q)_\infty}=(1-z)^{-1/2}\,e^{\mathrm{Li}_2(z)/(2\tau)}\,\mathfrak B_\omega(\hat u).
\]
\textup{(c)} If the line $\hat u+e^{i\omega}\R$ has the distance at least $\ell>0$ from $2\pi\Z$, then $|\hat\rho(\hat u,re^{i\omega})|\le c_\ell$ and $|E(\hat u,re^{i\omega})|\le c_\ell e^{2(c_\ell r)^{1/2}}$ for all $r\ge0$, with $c_\ell$ depending on $\ell$ only; and $|\mathfrak B_\omega(\hat u)|\le C_\ell$ for $|\tau|\le1$.
\end{lemma}

\begin{proof}
(c) For $\zeta=\xi+i\eta$ with $\mathrm{dist}(\zeta,2\pi\Z)\ge\ell$: $|1-e^{i\zeta}|^2=(1-e^{-\eta})^2+4e^{-\eta}\sin^2\frac\xi2$; if $|\eta|\ge\ell/2$ the first term is at least $(1-e^{-\ell/2})^2$, otherwise $\mathrm{dist}(\xi,2\pi\Z)\ge\ell/2$ and the second is at least $4e^{-\ell/2}\sin^2\frac\ell4$ (for $\ell\le2\pi$). So $|y(e^{i\zeta})|\le1+1/|1-e^{i\zeta}|\le C_\ell'$. The points $\hat u\pm re^{i\omega}/(\pi n)$ lie on the line, so $|\hat\rho|\le C_\ell'/6=:c_\ell$ on the ray, and the bound for $E$ is Lemma \ref{lem:E} (a). On the ray $|e^{-s/\tau}|=e^{-r/|\tau|}$, and $2(c_\ell r)^{1/2}\le\frac r2+2c_\ell$: $|\mathfrak B_\omega|\le1+c_\ell e^{2c_\ell}/(1/|\tau|-\frac12)\le1+2c_\ell e^{2c_\ell}$.

(a) $\hat\rho(\hat u,s)=\sum_{n\ge1}(\pi^2n^2)^{-1}F_n(s)$, $F_n(s)=\frac12[y(e^{i(\hat u+s/(\pi n))})+y(e^{i(\hat u-s/(\pi n))})]$. The first term has no pole with $\im s\ge0$, since $|e^{i(\hat u+s/(\pi n))}|\le e^{-\im\hat u}<1$ there. The second has simple poles at $s_{n,k}=\pi n(\hat u-2\pi k)$, where $1-e^{i(\hat u-s/(\pi n))}=\frac i{\pi n}(s-s_{n,k})+\cdots$, so the residue of $y$ is $-i\pi n$. The poles in the sector $0<\arg s<\omega$ are those with $k\in\mathcal K$. On the arcs $|s|=r$, $0\le\arg s\le\omega$: $|e^{-s/\tau}|\le e^{-r\cos\omega/|\tau|}$, and $F_n$ is bounded on arcs whose radii stay away from the $|s_{n,k}|$. Cauchy's theorem for the sector gives
\[
\int_0^\infty e^{-s/\tau}F_n\,ds-\int_0^{\infty e^{i\omega}}e^{-s/\tau}F_n\,ds=2\pi i\sum_{k\in\mathcal K}\tfrac12(-i\pi n)\,e^{-s_{n,k}/\tau}=\pi^2n\sum_{k\in\mathcal K}\tilde z_k^{\,n}.
\]
Here $|\tilde z_k|=\exp(-\pi|\hat u-2\pi k|\cos(\arg(\hat u-2\pi k)-\omega)/|\tau|)<1$, and the $|\tilde z_k|$, $k\in\mathcal K$, decrease geometrically. By (c) the sum over $n$ with the weights $(\pi^2n^2)^{-1}$ may be taken under the integral over the ray; and $\sum_n\tilde z_k^{\,n}/n=-\log(1-\tilde z_k)$.

(b) By (c) the integral converges locally uniformly on $D_\omega$ (for $\hat u\in D_\omega$ the line $\hat u+e^{i\omega}\R$ meets no point of $2\pi\Z$), so $\mathfrak B_\omega$ is analytic there; and $E$ along the ray is the convolution exponential of $\hat\rho$ along the ray, so $\mathfrak B_\omega=\exp(\int_0^{\infty e^{i\omega}}e^{-s/\tau}\hat\rho\,ds)$ as in Lemma \ref{lem:E} (b). For $\hat u\in D_\omega$ with $\im\hat u>0$: $\arg\hat u\in(0,\omega)$, hence $\arg(\hat u-2\pi k)\in(0,\omega)$ for all $k\le0$, and $\arg(\hat u-2\pi k)\in(\omega,\pi)$ for $k\ge1$; so $\mathcal K=\{k\le0\}$, and (a) with Lemma \ref{lem:borel} (b) gives the formula. Its right side is analytic on $D_\omega$, the left side is meromorphic, and $D_\omega$ is convex; so the formula holds on $D_\omega$.
\end{proof}

\begin{remark}\label{rem:duallit}
Parts (a) and (b) are known, up to the base point. The quotient in (b) with the whole dual product is Faddeev's quantum dilogarithm, and (b) is Theorem 1.3 of Garoufalidis and Kashaev \cite{GK}, read for complex $\hat u$; the jump across a line of poles, part (a), is in their formulas (22), (23). For real $\hat u$ and the base point $z$, (b) is formula (3.10) of Aljanabi and Mondal \cite{AM}. The bound (c) on a tilted line is of the same kind as Theorem 1.2 of \cite{GK}, which treats a strip around the central ray. The poles of $1/(z;Q)_\infty$ in $\mathbb S$ are the points $\hat u=-2ij\tau$, $j\ge1$ (as long as $2jt\sigma<2\pi$); they lie in $D_\omega$, and $\tilde z_0=1$ exactly there.
\end{remark}

\section{The Laplace form in the direction of $\tau$}\label{sec:tilted}

Let, for $0.4\le\sigma\le8$ (so $21.8^\circ\le\omega\le82.9^\circ$),
\[
\gamma(\sigma)=\max\Bigl(0,\ \frac V2\sin\omega-\frac V{16\cos\omega}\Bigr)+0.02 .
\]
This is what the circle method will need: $|e^{A_1/\tau}|\,e^{-\gamma/|\tau|}=\exp\bigl((\frac V2\sin\omega-\gamma)\frac{\cos\omega}t\bigr)\le\exp\bigl((\frac V{16}-0.02\cos\omega)/t\bigr)$. We write $\Xi$ for the values of $f$, and for $\Xi$ in the disc $|\Xi|<\rho_G$ cut along the negative axis, $u_\pm(\Xi)=u(\pm(2\Xi)^{1/2})$ with the principal root; a lift of a set of the $\Xi$-plane is its image under $u_+$ or $u_-$. Let
\begin{align*}
Y^{(1)}_\omega&=\{\Xi\ne0:\ \omega\le\arg\Xi\le90^\circ,\ \re(e^{-i\omega}\Xi)\le\gamma(\sigma)\},\\
Y^{(2)}_\omega&=\{\Xi\ne0:\ \theta^*\le\arg\Xi\le\omega,\ \re(e^{-i\omega}\Xi)\le\gamma(\sigma)\}
\end{align*}
(the second for $\omega>\theta^*$; $\theta^*$ below), and $Z=\{u\in\overline{G_i}:\ \im\hat u\ge\tan20^\circ\cdot\re\hat u\}$.

\begin{lemma}[computer-assisted]\label{lem:geometry}
\textup{(a)} $x_\flat:=-\frac\pi2+0.19$ has $|f(x_\flat)|\le0.3752$. The point $p:=0.369790446711+0.304340200999\,i$ lies in $G_i$; $\Xi^*:=f(p)=\rho^*e^{i\theta^*}$ with $|\rho^*-0.375|<10^{-9}$ and $|\theta^*-\frac\pi3|<10^{-9}$; $\re\hat p>\frac\pi3$ and $\arg\hat p=8.91^\circ$.

\textup{(b)} On the ray $\Gamma_R=\{p+re^{i\pi/6}:r\ge0\}$: $|f|\ge0.37$ and $55^\circ\le\arg f\le68^\circ$; for $r\ge14$, $f=\frac{r^2}2e^{i\pi/3}(1+\delta)$ with $|\delta|\le0.075$.

\textup{(c)} For $u\in Z$ and $0.4\le\sigma\le8$: $f(u)\notin Y^{(1)}_\omega\cup Y^{(2)}_\omega$.

\textup{(d)} For $0.4\le\sigma\le8$:
\begin{itemize}
\item[(d1)] $\re(e^{-i\omega}f(x_\flat))\ge\gamma+0.016$;
\item[(d2)] $\rho^*\cos(\theta^*-\omega)\ge\gamma+0.04$;
\item[(d3)] $0.37\min(\cos(55^\circ-\omega),\cos(68^\circ-\omega))\ge\gamma+0.03$;
\item[(d4)] $\frac{\pi^2}3\cos\omega\ge\gamma+0.38$;
\item[(d5)] $\re(e^{-i\omega}f(x))+\pi\,\hat x\cos\omega\ge\gamma+0.18$ for real $x$ with $0.19\le\hat x\le\frac\pi3$;
\end{itemize}
and $\gamma\le0.334$.
\end{lemma}

\begin{proof}
The program \texttt{oe2\_geometry.py}, parts B2 to B5. (a) Ball arithmetic at the two points; $p$ was found by Newton's method and then rounded to 12 digits, and $\Xi^*$ is defined as $f(p)$. (b) Ball arithmetic at the $14\,001$ points $r=k\cdot10^{-3}\le14$; on $\Gamma_R$, $\im\hat u\ge0.30$, so $|f'(u)|\le|u|+\frac12|\log(1-e^{-0.3})|\le|u|+0.676$, and the values with this Lipschitz bound give $|f|\ge0.3738$ and $59.72^\circ\le\arg f\le66.52^\circ$. For $r\ge14$: $f=A_1+\frac{u^2}2-\frac12\mathrm{Li}_2(e^{i\hat u})$, $u^2=r^2e^{i\pi/3}+2pre^{i\pi/6}+p^2$ and $|\mathrm{Li}_2(e^{i\hat u})|\le1.1\,e^{-\im\hat u}$; so $|\delta|\le2|p|/r+(|p|^2+V+0.01)/r^2\le0.075$. (c) Put $\mathcal D(\Xi,\omega)=\min$ over the two sets of $\max(\re(e^{-i\omega}\Xi)-\gamma,\ d(\Xi,\text{sector}))$, where $d$ is the distance from the sector of the set. $\mathcal D>0$ implies $\Xi\notin Y^{(1)}_\omega\cup Y^{(2)}_\omega$; $\mathcal D$ is $1$-Lipschitz in $\Xi$ and $(|\Xi|+4.3)$-Lipschitz in $\omega$ ($|d\gamma/d\omega|\le4.3$ for $\omega\le\arctan8$). The program evaluates $\mathcal D(f(u),\omega)$ at the $73\,140$ points of a grid of the spacing $0.004$ that covers $Z$ and at the $1\,067$ values $\omega=\arctan0.4+k\cdot10^{-3}$: the values exceed the sum of the two Lipschitz allowances ($6\cdot0.004/\sqrt2=0.0170$ in $u$, at most $0.0027$ in $\omega$) by more than $0.01$; the smallest value is $0.0502$. (d) Grids of the spacing $10^{-4}$ in $\sigma$ (all the functions have derivatives below $1$ in $\sigma$) and $0.0025$ in $\hat x$ (derivative at most $6+\pi$); the smallest values of the differences are $0.0171$, $0.0418$, $0.0336$, $0.3881$, $0.1988$, and the largest $\gamma$ is below $0.334$. In (c) and (d) the values of $f$ are computed in ball arithmetic and the comparisons over the grids in floating point; the margins ($0.01$ and more) are far above the rounding.
\end{proof}

\begin{lemma}\label{lem:facts}
\textup{(i)} For real $x\in G_i$: $30^\circ\le\arg f(x)<45^\circ$ for $x<x_0$, and $0<\arg f(x)\le30^\circ$ for $x>x_0$.

\textup{(ii)} For $-\frac\pi2<x<x_0$ the derivative of $f(x)$ in the direction of decreasing $x$ lies in the open first quadrant.

\textup{(iii)} For $0<y\le1$: $\re(e^{-i\theta^*}f(x_0+iy))<0$.

\textup{(iv)} For real $x\le x_\flat$ and $0.4\le\sigma\le8$: $\re(e^{-i\omega}f(x))\ge\gamma+0.016$.
\end{lemma}

\begin{proof}
(i) By \eqref{eq:freal}, $\tan\arg f(x)=\frac43(V-\mathrm{Cl}_2(\hat x))/(x-x_0)^2$. With $\delta=|x-x_0|$ and $\mathrm{Cl}_2'(\frac\pi3)=0$, $\mathrm{Cl}_2''(x)=-\frac12\cot\frac x2$: $(V-\mathrm{Cl}_2(\frac\pi3\mp\delta))/\delta^2=\int_0^1(1-v)\frac12\cot\frac{\pi/3\mp\delta v}2\,dv$. For $x<x_0$ this increases with $\delta$, from $\frac{\sqrt3}4$, and at the left edge $\delta=\frac\pi3-0.1507$ it is below $0.73$, because $\mathrm{Cl}_2(x)\ge x(1-\log x)$ gives $\mathrm{Cl}_2(0.1507)>0.43$; so the tangent lies in $[\frac1{\sqrt3},0.98)$. For $x>x_0$ the cotangent is at most $\sqrt3$ and positive. (ii) $-f'(x)=\frac34|x-x_0|+\frac i2|\log(2\sin\frac{\hat x}2)|$. (iii) $f''(u)=1+\frac12w/(1-w)$, $w=e^{i\hat u}$; at $u=x_0+iy$, $w=ae^{i\pi/3}$ with $a=e^{-y}$, and $\re(e^{-i\pi/3}f'')=\frac12+\frac12a(1-\frac a2)/(1-a+a^2)\ge\frac12$. So $h(y)=\re(e^{-i\theta^*}f(x_0+iy))$ has $h(0)=h'(0)=0$ and $h''=-\re(e^{-i\theta^*}f'')\le-0.49$. (iv) On $(-\frac\pi2,x_\flat]$ both parts of $f(x)$ increase as $x$ decreases (Lemma \ref{lem:realaxis} (a)), and (d1). For $x\le-\frac\pi2$: $\re f(x)\ge\frac38(\frac\pi3)^2=0.411$ and $\im f(x)\ge0$; for $-\frac{3\pi}2\le x\le-\frac\pi2$, $\mathrm{Cl}_2(\hat x)\le0$, so $\im f\ge\frac V2$ and $\re(e^{-i\omega}f)\ge0.653\cos(\omega-51^\circ)\ge0.55$; for $x\le-\frac{3\pi}2$, $\re f\ge6.5$ and $6.5\cos\omega\ge0.8$.
\end{proof}

\begin{proposition}[the Laplace form in the direction of $\tau$]\label{prop:tilted}
There are $t_0,C$ such that for $0<t\le t_0$ and $0.4\le\sigma\le8$, with $\gamma=\gamma(\sigma)$:
\[
g_i(\tau)=\frac{e^{\tau/8}\,e^{A_1/\tau}}{\sqrt{2\pi\tau}}\Bigl[\int_0^{\gamma e^{i\omega}}e^{-\xi/\tau}\,\xi^{-1/2}\,\mathfrak b_i(\xi)\,d\xi+\varepsilon\Bigr],\qquad|\varepsilon|\le C\,t^{-C}e^{-\gamma/|\tau|}.
\]
\end{proposition}

\begin{proof}
Write $g(u)=\re(e^{-i\omega}f(u))$, so that $|e^{\Phi_i(u)/\tau}|=|e^{A_1/\tau}|\,e^{-g(u)/|\tau|}$.

\emph{1. The curve.} Let $\Lambda_R=u_+([0,\Xi^*])$, the lift of the chord from $0$ to $\Xi^*$ ($|\Xi^*|<\rho_G$). By Lemma \ref{lem:facts} (i) no real point of $G_i$ other than $x_0$ has $f$ on the ray of the argument $\theta^*$, so $\Lambda_R\smallsetminus\{x_0\}$ lies in one open half-plane; it leaves $x_0$ in the direction $15^\circ$, so it is the upper one. In the same way $u_-([0,\Xi^*])\smallsetminus\{x_0\}$ lies in the lower half-plane; so the point $p$, which is $u_+(\Xi^*)$ or $u_-(\Xi^*)$ by Lemma \ref{lem:Gi} (b) and has $\im p>0$, is the end point of $\Lambda_R$. By Lemma \ref{lem:facts} (iii), $\Lambda_R$ does not meet the segment from $x_0$ to $x_0+i$, which separates the upper part of $G_i$; so $\re\hat u\ge\frac\pi3$ on $\Lambda_R$. Let
\[
\mathfrak C=(-\infty,x_0]\cup\Lambda_R\cup\Gamma_R,
\]
a curve from $-\infty$ to $\infty$ that does not depend on $\tau$, and $\mathfrak C_t=\mathfrak C+\frac{it}2$. By \eqref{eq:int}, $g_i(\tau)=(2\pi\tau)^{-1/2}e^{\tau/8}\int\mathfrak i(u)du$ over the line $\im u=\frac t2$. $\mathfrak i$ is analytic for $\im u>0$, and for fixed $\tau$ it is $O(e^{-c|u|^2})$ in the sector $0\le\arg u\le31^\circ$ (there $\re(u^2/\tau)\ge|u|^2\cos83^\circ/|\tau|$, and the product is bounded for $|z|\le e^{-t/2}$); so the line may be replaced by $\mathfrak C_t$.

\emph{2. The integrand on $\mathfrak C_t$.} By \cite[Lemma 3.1 (b), (c)]{I} with $K=1$, in the sector $\mathcal S_8$ (Lemma \ref{lem:wider} (a)): for $|z|\le e^{-t/2}$, $\mathfrak i(u)=e^{\Phi_i(u)/\tau}e^{iu/2}(1-z)^{-1/2}e^{R_1(z,\tau)}$ with $|R_1|\le C$. For $u'=u+\frac{it}2$ with $u\in\mathfrak C$:
\begin{equation}\label{eq:starstar}
|\mathfrak i(u')|\le C\,t^{-C}\,|e^{A_1/\tau}|\,e^{-g(u)/|\tau|+C|u|}
\end{equation}
(on $\Lambda_R\cup\Gamma_R$, $|1-z|$ is bounded below and $|\Phi_i(u+\frac{it}2)-\Phi_i(u)|\le Ct(1+|u|)$; on the real part this is Lemma \ref{lem:wider} (b)).

\emph{3. The far parts.} Let $x^-=x^-(\sigma)$ be the real point of $[x_\flat,x_0)$ with $g(x^-)=\gamma$; it exists and is unique, because $g$ increases with $x_0-x$ on $(-\frac\pi2,x_0)$ (both parts of $f$ do, and $0<\omega<\frac\pi2$) and $g(x_\flat)>\gamma$ by (d1). Let $\Xi^+=(\gamma/\cos(\theta^*-\omega))e^{i\theta^*}$, the point of the chord $[0,\Xi^*]$ with $\re(e^{-i\omega}\Xi^+)=\gamma$ (it lies on the chord by (d2)), and $P^+=u_+(\Xi^+)\in\Lambda_R$. On $\mathfrak C$ to the left of $x^-$: $g\ge\gamma$ (Lemma \ref{lem:facts} (iv) and the monotonicity). On $\Lambda_R$ between $P^+$ and $p$: $g=|f|\cos(\theta^*-\omega)\ge\gamma$. On $\Gamma_R$: $g\ge0.37\min(\cos(55^\circ-\omega),\cos(68^\circ-\omega))\ge\gamma+0.03$ by Lemma \ref{lem:geometry} (b) and (d3), and $g\ge c\,r^2$ for $r\ge14$. With \eqref{eq:starstar} these parts of $\int_{\mathfrak C_t}\mathfrak i$ are at most $Ct^{-C}|e^{A_1/\tau}|e^{-\gamma/|\tau|}$.

\emph{4. The near part and the model.} Let $N=[x^-,x_0]\cup\Lambda_R[x_0,P^+]$ and
\[
\mathfrak m_\omega(u)=e^{\Phi_i(u)/\tau}\,A_i(u)\,\mathfrak B_\omega(\hat u).
\]
By Lemma \ref{lem:dual} (b), $\mathfrak m_\omega$ is analytic on the convex set $G_i\cap\{\hat u\in D_\omega\}$, and $\mathfrak i=\mathfrak m_\omega/\prod_{k\le0}(1-\tilde z_k)$ for $\im\hat u>0$ there. On $N+\frac{it}2$: $0<\arg\hat u<20^\circ\le\omega-1.8^\circ$ (on the real part $\re\hat u\ge0.19$ and $t$ is small; on $\Lambda_R$ by step 5), so $\hat u\in D_\omega$, and $|\tilde z_0|=\exp(-\pi\re(\hat ue^{-i\omega})/|\tau|)$ with $\re(\hat ue^{-i\omega})\ge0.19\cos83^\circ>0$, $|\tilde z_k|\le|\tilde z_0|e^{-2\pi^2|k|\cos\omega/|\tau|}$. So $|\mathfrak i-\mathfrak m_\omega|=|\mathfrak i|\,|1-\prod(1-\tilde z_k)|\le C|\mathfrak i||\tilde z_0|$, and by \eqref{eq:starstar} this is at most $Ct^{-C}|e^{A_1/\tau}|\exp(-[g(u)+\pi\re(\hat ue^{-i\omega})]/|\tau|)$, $u$ the point of $N$ below. On $[x^-,x_0]$: $g(x)+\pi\hat x\cos\omega\ge\gamma$ by (d5). On $\Lambda_R$: $g\ge0$ and $\pi\re(\hat ue^{-i\omega})\ge\pi\cdot\frac\pi3\cos\omega\ge\gamma$ by (d4). So $\int_{N+it/2}\mathfrak i=\int_{N+it/2}\mathfrak m_\omega+O(t^{-C}|e^{A_1/\tau}|e^{-\gamma/|\tau|})$.

\emph{5. The polygon.} Let $v=\gamma e^{i\omega}$ and $w=f(x^-)$. Both $|w|\le|f(x_\flat)|\le0.3752$ and $|\Xi^+|\le\rho^*$ are below $\rho_G$, and so is $|v|$. Let $\mathfrak P$ be the path: from $x^-+\frac{it}2$ to $x^-$; $u_-([w,v])$; $u_-([v,0])$; $u_+([0,v])$; $u_+([v,\Xi^+])$; from $P^+$ to $P^++\frac{it}2$. The segments $[w,v]$ and $[v,\Xi^+]$ lie on the line $\re(e^{-i\omega}\Xi)=\gamma$. We show that every point $u$ of $\mathfrak P$ and of $N$ has
\[
\ell(u):=-\im(\hat ue^{-i\omega})=\re\hat u\sin\omega-\im\hat u\cos\omega\ge\ell_0:=0.004,
\]
and $\re\hat u\ge0.15$ (the points lie in $G_i$). If $\im\hat u\le0$, then $\ell\ge0.15\sin\omega\ge0.05$. Let $\im\hat u>0$. If $f(u)\in Y^{(1)}_\omega\cup Y^{(2)}_\omega$, then $u\notin Z$ by Lemma \ref{lem:geometry} (c), so $\arg\hat u<20^\circ$ and $\ell=|\hat u|\sin(\omega-\arg\hat u)\ge0.15\sin1.8^\circ$. Now $f(u)\in Y^{(1)}_\omega\cup Y^{(2)}_\omega$ on: the two lifts of $[0,v]$ (argument $\omega$, $\re(e^{-i\omega}\Xi)\le\gamma$); $\Lambda_R[x_0,P^+]$ and $u_+([v,\Xi^+])$ (arguments between $\omega$ and $\theta^*$, $\re(e^{-i\omega}\Xi)\le\gamma$); and $u_-([w,v])$ if $\arg w\ge\omega$ (arguments between $\omega$ and $\arg w<45^\circ$). If $\arg w<\omega$, the lift $u_-([w,v])$ lies in $\im u\le0$: $v-w$ is a positive multiple of $ie^{i\omega}$, so the segment leaves $w$ in the direction $\omega+90^\circ$, to the left of the curve $x\mapsto f(x)$ traversed with decreasing $x$, whose direction at $w$ lies in $(0^\circ,90^\circ)$ by Lemma \ref{lem:facts} (ii); $f$ is conformal, so the lift leaves $x^-$ into the lower half-plane; and it cannot return to the real axis, because $[w,v]$ meets the image of the left real axis only at $w$ ($g(x)=\gamma$ only at $x^-$), and $u_-$ takes no real values to the right of $x_0$. The points of $N+\frac{it}2$ and of the two vertical pieces change $\ell$ by $O(t)$.

So $N+\frac{it}2$ and $\mathfrak P$ lie in the convex set $G_i\cap\{\hat u\in D_\omega\}$, and $\int_{N+it/2}\mathfrak m_\omega=\int_{\mathfrak P}\mathfrak m_\omega$. On $\mathfrak P$, by Lemma \ref{lem:dual} (c) with $\ell=\ell_0/2$ (the distance of the line from $2\pi$ is at least $0.4$ on $G_i$): $|\mathfrak B_\omega|\le C$ and $|E(\hat u,re^{i\omega})|\le c\,e^{2(cr)^{1/2}}$.

\emph{6. The pieces of $\mathfrak P$.} On the two lifted segments of the line $\re(e^{-i\omega}\Xi)=\gamma$ and on the two vertical pieces: $|\mathfrak m_\omega|\le C|e^{A_1/\tau}|e^{-\gamma/|\tau|}$. On the lifts of $[0,v]$: $\mathsf s=\pm(2\xi)^{1/2}$, $\xi=re^{i\omega}$, $0\le r\le\gamma$, and as in the proof of Proposition \ref{prop:laplacei},
\[
\int\mathfrak m_\omega\,du=e^{A_1/\tau}\Bigl[\int_0^ve^{-\xi/\tau}\xi^{-1/2}\tilde a_i(\xi)\,d\xi+\int_0^v\!\!\int_0^{\infty e^{i\omega}}e^{-(\xi+s)/\tau}\xi^{-1/2}\tilde e_i(\xi,s)\,ds\,d\xi\Bigr],
\]
where both variables run on the ray of the direction $\omega$, so $|e^{-(\xi+s)/\tau}|=e^{-(|\xi|+|s|)/|\tau|}$. The part of the double integral with $|\xi|+|s|\le\gamma$ gives, with the first integral, $\int_0^ve^{-\xi/\tau}\xi^{-1/2}\mathfrak b_i(\xi)d\xi$ (the definition of $\mathfrak b_i$ for an argument on the ray; there $|s|\le\gamma<s_1$). The part with $|\xi|+|s|>\gamma$ is at most $C\int_0^\gamma r^{-1/2}\int_{\gamma-r}^\infty e^{-(r+r')/|\tau|}e^{r'+c}dr'dr\le Ce^{-\gamma/|\tau|}$.

Steps 3 to 6, divided by $|e^{A_1/\tau}|$, give $\varepsilon$.
\end{proof}

\begin{corollary}\label{cor:tilted}
For $0<t\le t_0$, $0.4\le\sigma\le8$ and every $J\ge1$, with $\mathfrak M_J$ of Lemma \ref{lem:cut} for $\rho=R$ and $\gamma=\gamma(\sigma)$:
\[
\Bigl|g_i(\tau)-(2/\sqrt3)^{1/2}e^{A_1/\tau}\sum_{j<J}b_j\tau^j\Bigr|\le C\,t^{-C}\,|e^{A_1/\tau}|\,\bigl(e^{-\gamma/|\tau|}+J\,\mathfrak M_J(1/|\tau|)\bigr).
\]
\end{corollary}

\begin{proof}
Lemma \ref{lem:cut} (a), (b) with $\omega=\arg\tau$, $\varkappa'=1/|\tau|$, in Proposition \ref{prop:tilted}, with Corollary \ref{cor:bj} (a); the constants $(1-\gamma/R)^{-1}\le7.6$ and $\gamma^{-1/2}\le7.1$ are bounded ($0.02\le\gamma\le0.334$).
\end{proof}

\section{The roots of unity of the orders $4$, $3$ and $6$}\label{sec:roots}

Near a root of unity $\zeta$ other than $\pm1$ the base $q^2$ of the product is $\zeta^2Q$, and the function is a combination of sums
\[
G^\xi_c(\tau)=\sum_{m\ge0}\frac{c^m\,e^{-\tau m(m+1)/2}}{(\xi Q;\xi Q)_m}\qquad(\xi\ \text{a root of unity},\ |c|=1,\ \re\tau>0),
\]
of which $g_c=G^1_c$ is the case $\xi=1$. We write $\zeta_N=e^{2\pi i/N}$, and for $|\kappa|=1$ and $N'\ge1$
\[
\Phi_\kappa(u)=-\frac{u^2}2+\frac12\mathrm{Li}_2(\kappa\,e^{iu}),\qquad\Phi^{(N')}_\kappa(u)=-\frac{u^2}2+\frac{\mathrm{Li}_2(\kappa\,e^{iN'u})}{2N'^2}=\frac1{N'^2}\,\Phi_\kappa(N'u).
\]

\begin{lemma}\label{lem:xi}
Let $\xi$ be a primitive $N'$-th root of unity, $|c|=1$, $\kappa=c^{N'}$, and $\re\tau>0$.

\textup{(a)} $G^\xi_c(\tau)=\dfrac{e^{\tau/8}}{\sqrt{2\pi\tau}}\displaystyle\int_{\im\tilde u=t/2}\mathfrak i^\xi_c(\tilde u)\,d\tilde u$, $\ \mathfrak i^\xi_c(\tilde u)=\dfrac{e^{i\tilde u/2}\,e^{-\tilde u^2/(2\tau)}}{(c\,e^{i\tilde u};\xi Q)_\infty}$; and $G^{\bar\xi}_{\bar c}(\bar\tau)=\overline{G^\xi_c(\tau)}$.

\textup{(b)} $(w;\xi Q)_\infty=\prod_{r=0}^{N'-1}(z_r;Q^{N'})_\infty$ with $z_r=w\,\xi^rQ^r$. For $\tau\in\mathcal S$ and $|w|\le e^{-t/2}$:
\[
\log\frac1{(w;\xi Q)_\infty}=\sum_{r=0}^{N'-1}\Bigl[\frac{\mathrm{Li}_2(z_r)}{2N'\tau}-\frac12\log(1-z_r)+R_1(z_r,N'\tau)\Bigr],\qquad|R_1(z_r,N'\tau)|\le C .
\]
\textup{(c)} For $\tau\in\mathcal S$ and $\tilde u$ on the line $\im\tilde u=t/2$, with $x=\re\tilde u$:
\[
|\mathfrak i^\xi_c(\tilde u)|\le C\,t^{-C}\exp\bigl(\re(\Phi^{(N')}_\kappa(x)/\tau)+\lambda|x|\bigr).
\]
\end{lemma}

\begin{proof}
(a) The proof of \cite[Lemma 2.1]{I} with the base $\xi Q$: $c^me^{-\tau m(m+1)/2}=e^{-\tau m^2/2}\varsigma^m$ with $\varsigma=c\,e^{-\tau/2}$, $e^{-\tau m^2/2}=(2\pi\tau)^{-1/2}\int e^{-u^2/(2\tau)+imu}du$; sum and integral may be exchanged because $|\varsigma e^{iu}|=e^{-t/2}<1$ and $|(\xi Q;\xi Q)_m|\ge(|Q|;|Q|)_\infty>0$; and $\sum_mx^m/(\xi Q;\xi Q)_m=1/(x;\xi Q)_\infty$ for $|x|<1$ (Euler). Then $\tilde u=u+i\tau/2$. The second statement: the coefficients of the series are conjugated.

(b) For $n=N'j+r$: $(\xi Q)^n=\xi^rQ^r(Q^{N'})^j$. $Q^{N'}=e^{-2N'\tau}$ and $N'\tau\in\mathcal S$, so \cite[Lemma 3.1 (a), (b)]{I} gives the formula for each pair $(z_r,N'\tau)$, with $R_1(z,N'\tau)=\sum_mz^mr_1(2N'\tau m)/m$. The bound: the proof of \cite[Lemma 3.1 (c)]{I} uses $|r_1(y)|\le C\min(|y|,1)$ in the sector and $|z|\le e^{-t/2}$ only, and $|z_r|\le e^{-t/2}$.

(c) Let $w=c\,e^{i\tilde u}=e^{-t/2}c\,e^{ix}$. By (b), $\mathfrak i^\xi_c=\exp((-\frac{\tilde u^2}2+\sum_r\frac{\mathrm{Li}_2(z_r)}{2N'})/\tau)\,e^{i\tilde u/2}\prod_r(1-z_r)^{-1/2}e^{\sum R_1}$, with $|1-z_r|^{-1/2}\le2t^{-1/2}$. The points $z_r$ and $c\,e^{ix}\xi^r$ differ by the factor $e^{-t/2-2r\tau}$, so $|\mathrm{Li}_2(z_r)-\mathrm{Li}_2(c\,e^{ix}\xi^r)|\le\sum_k\min(k|\frac t2+2r\tau|,2)/k^2\le C|\tau|(1+\log(1/|\tau|))$. Further $\sum_r\mathrm{Li}_2(c\,e^{ix}\xi^r)=\mathrm{Li}_2(\kappa e^{iN'x})/N'$, and $-\frac{\tilde u^2}2=-\frac{x^2}2-\frac{ixt}2+\frac{t^2}8$ with $|t/\tau|\le1$.
\end{proof}

\subsection{The order $4$}

For $q=i\,e^{-\tau}$ the base is $q^2=-Q$; write $G_c=G^{-1}_c$.

\begin{lemma}\label{lem:order4}
\textup{(a)} For $\re\tau>0$:
\[
\Oc(i\,e^{-\tau})=\tfrac12\bigl[\zeta_8\,G_{\zeta_8}(\tau)+G_{\zeta_8^3}(\tau)-\zeta_8\,G_{-\zeta_8}(\tau)+G_{-\zeta_8^3}(\tau)\bigr],
\]
and $G_{\zeta_8^3}(\tau)=\overline{G_{-\zeta_8}(\bar\tau)}$, $G_{-\zeta_8^3}(\tau)=\overline{G_{\zeta_8}(\bar\tau)}$; $\ \Oc(-i\,e^{-\tau})=\overline{\Oc(i\,e^{-\bar\tau})}$.

\textup{(b)} For $\tau\in\mathcal S$, $|\tau|\le\frac18$, and $|w|\le1$, $w\ne\pm1$:
\begin{gather*}
\log\frac1{(w;-Q)_\infty}=\frac{\mathrm{Li}_2(w^2)}{8\tau}-\frac12\log(1-w)+R^{(4)}(w,\tau),\\
R^{(4)}(w,\tau)=R_1(w,2\tau)+R_1(-w,\tau)-R_1(-w,2\tau).
\end{gather*}
If $|1-w|\ge\delta_0$ and $|1+w|\ge\delta_0$, then for every $K\ge1$ and $|\tau|\le1/(8K)$, $R^{(4)}(w,\tau)=\sum_{k=1}^{K-1}\tau^{2k-1}\mathfrak r_k(w)+O(|\tau|^{2K-1})$ uniformly, with rational functions $\mathfrak r_k$ whose only poles are $\pm1$.

\textup{(c)} Let $c=\pm\zeta_8$, $w_\pm=\pm e^{i\pi/6}$ and $\mathfrak c_\pm=(2/\sqrt3)^{1/2}e^{-i\pi/8}(1-w_\pm)^{-1/2}$ (principal root). For every $J\ge1$ there are numbers $b^\pm_j$ ($b^\pm_0=1$) and $t_0$, $C$ such that for $0<t\le t_0$:
\begin{align*}
&\text{for }0\le\sigma\le\lambda:&G_c(\tau)&=e^{iV/(8\tau)}\,\mathfrak c_\pm\Bigl(\sum_{j<J}b^\pm_j\tau^j+\varepsilon\Bigr),\quad|\varepsilon|\le C|\tau|^J;\\
&\text{for }-\lambda\le\sigma\le0:&|G_c(\tau)|&\le C\,t^{-C}e^{0.00875/t}.
\end{align*}
\end{lemma}

\begin{proof}
(a) $i^{m(m+1)/2}$ is $\zeta_8^{3m}$ for even $m$ and $\zeta_8^{m+1}$ for odd $m$ ($m=2k$: $i^{k(2k+1)}=(-1)^ki^k=\zeta_8^{6k}$; $m=2k+1$: $i^{(2k+1)(k+1)}=i^{k+1}=\zeta_8^{2k+2}$). So the coefficient is $\frac12(\zeta_8^{3m}+(-\zeta_8^3)^m)+\frac12\zeta_8(\zeta_8^m-(-\zeta_8)^m)$. The rest is Lemma \ref{lem:xi} (a), with $\bar\zeta_8^3=-\zeta_8$; $\NOE(n)$ is real.

(b) $(-Q)^n$ is $Q^n$ for even and $-Q^n$ for odd $n$; so $(w;-Q)_\infty=(w;Q^2)_\infty(-wQ;Q^2)_\infty$ and $(-w;Q)_\infty=(-w;Q^2)_\infty(-wQ;Q^2)_\infty$, hence $1/(w;-Q)_\infty=(-w;Q^2)_\infty/((w;Q^2)_\infty(-w;Q)_\infty)$. Apply \cite[Lemma 3.1 (b)]{I} to the three pairs $(w,2\tau)$, $(-w,\tau)$, $(-w,2\tau)$. The main terms are $\frac{\mathrm{Li}_2(w)}{4\tau}+\frac{\mathrm{Li}_2(-w)}{2\tau}-\frac{\mathrm{Li}_2(-w)}{4\tau}=\frac{\mathrm{Li}_2(w^2)}{8\tau}$ (the duplication formula) and $-\frac12\log(1-w)-\frac12\log(1+w)+\frac12\log(1+w)$; the $\mathfrak r_k$ are combinations of $\mathrm{Li}_{2-2k}(\pm w)$.

(c) Here $\kappa=c^2=i$ and $\Phi^{(2)}_i(u)=\frac14\Phi_i(2u)$; by \eqref{eq:freal} at $2u$: for real $u$, $\re\Phi^{(2)}_i(u)\le-\frac38(u+\frac\pi{12})^2$ with equality for $-\frac\pi4\le u\le\frac{3\pi}4$, $\im\Phi^{(2)}_i(u)\le\frac V8$, and $\Phi^{(2)}_i(-\frac\pi{12})=\frac{iV}8$, $(\Phi^{(2)}_i)'(-\frac\pi{12})=0$, $(\Phi^{(2)}_i)''(-\frac\pi{12})=-\frac{\sqrt3}2e^{i\pi/6}$.

\emph{$\sigma\le0$.} By Lemma \ref{lem:xi} (c) and Lemma \ref{lem:small} at $2x$, with $s=-\sigma$: $t\,\re(\Phi^{(2)}_i(x)/\tau)=\frac14(\re\Phi_i(2x)-s\,\im\Phi_i(2x))/(1+s^2)\le0.035/4$; and for $|x|\ge8$, $\re\Phi^{(2)}_i-s\,\im\Phi^{(2)}_i\le-\frac38(x+\frac\pi{12})^2+\frac{\lambda V}8\le-\frac{x^2}8$.

\emph{$\sigma\ge0$.} This is the proof of \cite[Proposition 7.1 (a)]{I} with (b) in the place of \cite[Lemma 3.1]{I}. On the line, $w=c\,e^{i\tilde u}$ and $\mathfrak i^{-1}_c=A(\tilde u,\tau)e^{\Phi^{(2)}_i(\tilde u)/\tau}$ with $A=e^{i\tilde u/2}(1-w)^{-1/2}e^{R^{(4)}(w,\tau)}$; the integrand is analytic where $|w|\le1$, $w\ne1$, and it has this form where also $w\ne-1$. Let $\tilde u_0=-\frac\pi{12}$ and $\delta=\frac14$; replace the part of the line over $|\re\tilde u-\tilde u_0|\le\delta$ by the two vertical segments down to the real axis and the interval $I=[\tilde u_0-\delta,\tilde u_0+\delta]$. There $|w|\le1$ and $\arg(\pm w)\in[\frac\pi6-\frac14,\frac\pi6+\frac14]$, so $|1-w|\ge\frac14$, $|1+w|\ge\frac14$, and by (b) $e^{\tau/8}A=\sum_{k<K}\mathfrak a_k(\tilde u)\tau^k+O(|\tau|^K)$ uniformly, for every $K$, with $\mathfrak a_k$ analytic near $\tilde u_0$. On $I$, as $\sigma\ge0$: $\re((\Phi^{(2)}_i(v)-\frac{iV}8)/\tau)\le-\frac38(v-\tilde u_0)^2/(16t)\le-\frac3{128}(v-\tilde u_0)^2/|\tau|$, and \cite[Lemma 6.1]{I} with $\beta=\frac{\sqrt3}2e^{i\pi/6}$ gives $\int_I=e^{iV/(8\tau)}(2\pi\tau/\beta)^{1/2}(\sum_{j<J}\tilde c_j\tau^j+O(|\tau|^J))$. On the two segments the integrand is at most $C|e^{iV/(8\tau)}|e^{-3\delta^2/(128t)}$, and on the rest of the line, by Lemma \ref{lem:xi} (c), at most $Ct^{-C}|e^{iV/(8\tau)}|\exp(-\frac38(x-\tilde u_0)^2/(16t)+\lambda|x|)$ with $|x-\tilde u_0|\ge\delta$. The constant: $w_0=c\,e^{i\tilde u_0}=w_\pm$, $\tilde c_0=e^{i\tilde u_0/2}(1-w_\pm)^{-1/2}$, and $(2\pi\tau)^{-1/2}(2\pi\tau/\beta)^{1/2}\tilde c_0=(2/\sqrt3)^{1/2}e^{-i\pi/12}e^{-i\pi/24}(1-w_\pm)^{-1/2}=\mathfrak c_\pm$; $b^\pm_j=\tilde c_j/\tilde c_0$.
\end{proof}

\begin{theorem}[the fourth roots of unity]\label{thm:fourth}
Let
\[
d^+_0=i\,\bigl(3(2+\sqrt3)\bigr)^{-1/4}=0.5466795\,i,\qquad d^-_0=\bigl(3(2-\sqrt3)\bigr)^{-1/4}=1.0561037 .
\]
For every $J\ge1$ there are numbers $d^\pm_j$, $1\le j<J$, and $t_0$, $C$ such that for $\tau=t(1+i\sigma)$, $0<t\le t_0$:
\begin{itemize}
\item[(a)] for $0\le\sigma\le\lambda$: $\ \Oc(i\,e^{-\tau})=e^{iV/(8\tau)}\bigl(\sum_{j<J}d^+_j\tau^j+\varepsilon\bigr)+\mathfrak E$;
\item[(b)] for $-\lambda\le\sigma\le0$: $\ \Oc(i\,e^{-\tau})=e^{-iV/(8\tau)}\bigl(\sum_{j<J}d^-_j\tau^j+\varepsilon\bigr)+\mathfrak E$;
\end{itemize}
with $|\varepsilon|\le C|\tau|^J$ and $|\mathfrak E|\le C\,t^{-C}e^{0.00875/t}$; and $\Oc(-i\,e^{-\tau})=\overline{\Oc(i\,e^{-\bar\tau})}$. In particular, as $t\to0+$,
\[
\Oc(i\,e^{-t})=d^+_0\,e^{iV/(8t)}+d^-_0\,e^{-iV/(8t)}+O(t):
\]
the function is bounded on the radius at $q=i$, and oscillates.
\end{theorem}

\begin{proof}
By Lemma \ref{lem:order4} (a): $\Oc(i\,e^{-\tau})=\frac{\zeta_8}2(G_{\zeta_8}(\tau)-G_{-\zeta_8}(\tau))+\frac12\overline{(G_{-\zeta_8}(\bar\tau)+G_{\zeta_8}(\bar\tau))}$. (a) Lemma \ref{lem:order4} (c) for the first bracket; $\bar\tau$ has $-\lambda\le\sigma\le0$, so the second bracket is in $\mathfrak E$. So $d^+_j=\frac{\zeta_8}2(\mathfrak c_+b^+_j-\mathfrak c_-b^-_j)$. (b) Now $\bar\tau$ has $\sigma\ge0$, and $\overline{G_c(\bar\tau)}=e^{-iV/(8\tau)}\overline{\mathfrak c_\pm}(\sum\overline{b^\pm_j}\tau^j+O(|\tau|^J))$; the first bracket is in $\mathfrak E$. So $d^-_j=\frac12\overline{(\mathfrak c_+b^+_j+\mathfrak c_-b^-_j)}$. At $\sigma=0$ the first statement of Lemma \ref{lem:order4} (c) applies to both brackets, with $J=1$, and the two terms appear together with the error $O(t)$; this is the last statement.

\emph{The constants.} With $s=\sin\frac\pi{12}$, $c=\cos\frac\pi{12}$: $1-e^{i\pi/6}=2s\,e^{-5\pi i/12}$, $1+e^{i\pi/6}=2c\,e^{i\pi/12}$, $2s\cdot2c=1$ and $(2s)^2=2-\sqrt3$. So $\mathfrak c_+=(2/\sqrt3)^{1/2}(2s)^{-1/2}e^{i\pi/12}$ and $\mathfrak c_-=(2/\sqrt3)^{1/2}(2s)^{1/2}e^{-i\pi/6}$. Then $d^+_0=\frac12(2/\sqrt3)^{1/2}[(2s)^{-1/2}e^{i\pi/3}-(2s)^{1/2}e^{i\pi/12}]$; the real part of the bracket is $(2s)^{-1/2}(\frac12-2sc)=0$ and its imaginary part $(2s)^{-1/2}(\frac{\sqrt3}2-2s^2)=(2s)^{-1/2}(\sqrt3-1)$, so $|d^+_0|^4=(\sqrt3-1)^4/(12(2-\sqrt3))=(2-\sqrt3)/3$. And $d^-_0=\frac12(2/\sqrt3)^{1/2}[(2s)^{-1/2}e^{-i\pi/12}+(2s)^{1/2}e^{i\pi/6}]$; the imaginary part of the bracket is $(2s)^{-1/2}(-s+s)=0$ and the real part $(2s)^{-1/2}(c+\sqrt3s)=(2s)^{-1/2}\sqrt2$, so $d^-_0=3^{-1/4}(2-\sqrt3)^{-1/4}$.
\end{proof}

\begin{remark}\label{rem:fourth}
In (a) the first term is the larger one where $\frac{\sigma V}{8(1+\sigma^2)}>0.00875$, that is for $0.07<\sigma<14.4$. The characters with $c^2=\pm1$ do not occur in $i^{m(m+1)/2}$; for them the same analysis would give a saddle with the real value $\frac14\cdot\frac{\pi^2}{20}$, and their absence is what makes $\Oc$ bounded on the radius. The further coefficients $d^\pm_j$ come from a recipe like \cite[(7.1)]{I}; we do not need them. For the function $v_1(q)=\sum q^{m(m+1)/2}/(-q^2;q^2)_m$, where the fourth roots of unity lead, the asymptotics there are due to Folsom, Males, Rolen and Storzer \cite[Theorem 1.2]{FMRS}.
\end{remark}

\subsection{The orders $3$ and $6$}

Here only bounds are needed.

\begin{proposition}\label{prop:order36}
There are $t_0,C$ such that for $0<t\le t_0$ and $|\sigma|\le\lambda$:
\[
|\Oc(\zeta\,e^{-\tau})|\le C\,t^{-C}e^{\pi^2/(180t)}\ \text{ for }\zeta=\zeta_3^{\pm1},\qquad|\Oc(\zeta\,e^{-\tau})|\le C\,t^{-C}e^{V/(36t)}\ \text{ for }\zeta=\zeta_6^{\pm1}.
\]
\end{proposition}

\begin{proof}
\emph{Order $6$.} $\zeta_6^{m(m+1)/2}=(-1)^{m(m+1)/2}\zeta_3^{m(m+1)}$. The first factor is $(1,-1,-1,1)$ with the period $4$, which is $\frac12(1+i)i^m+\frac12(1-i)(-i)^m$; the second is $(1,\zeta_3^2,1)$ with the period $3$, a combination of $\zeta_3^{km}$, $k=0,1,2$. With $q=\zeta_6e^{-\tau}$, $q^2=\zeta_3Q$: $\Oc(\zeta_6e^{-\tau})$ is a combination of the six functions $G^{\zeta_3}_c(\tau)$ with $c=\pm i\,\zeta_3^k$, for which $c^3=\mp i$. For $\kappa=i$ and $N'=3$, by Lemma \ref{lem:xi} (c) and \eqref{eq:freal} at $3x$: $t\,\re(\Phi^{(3)}_i(x)/\tau)=(\re\Phi^{(3)}_i+\sigma\im\Phi^{(3)}_i)/(1+\sigma^2)\le\frac{|\sigma|V}{18(1+\sigma^2)}\le\frac V{36}$, and for $|x|\ge8$ the numerator is at most $-\frac38(x+\frac\pi{18})^2+\frac{\lambda V}{18}\le-\frac{x^2}8$. So $|G^\xi_c(\tau)|\le Ct^{-C}e^{V/(36t)}$ for both $\xi=\zeta_3^{\pm1}$ and $c^3=i$; for $c^3=-i$ use $G^\xi_c(\tau)=\overline{G^{\bar\xi}_{\bar c}(\bar\tau)}$, where $\bar c^3=i$. And $\Oc(\bar\zeta_6e^{-\tau})=\overline{\Oc(\zeta_6e^{-\bar\tau})}$.

\emph{Order $3$.} $\zeta_3^{m(m+1)/2}$ has the period $3$, so with $q=\zeta_3e^{-\tau}$, $q^2=\zeta_3^2Q$: $\Oc(\zeta_3e^{-\tau})$ is a combination of the $G^\xi_c(\tau)$ with $\xi=\zeta_3^2$ and $c^3=1$; here $\kappa=1$, $N'=3$, $\Phi^{(3)}_1(u)=\frac19\Phi_1(3u)$.

For $1\le|\sigma|\le\lambda$: by Lemma \ref{lem:xi} (c) and \cite[Lemma 5.1 (d)]{I} at $3x$, with $s=-\sigma$: $t\,\re(\Phi^{(3)}_1(x)/\tau)\le0.483/9<0.0537$, and for $|x|\ge\frac{2\pi}3$ the numerator is at most $-x^2/4$. So $|G^\xi_c(\tau)|\le Ct^{-C}e^{0.0537/t}$, and $0.0537<\frac{\pi^2}{180}=0.0548$.

For $|\sigma|\le1$ the line of Lemma \ref{lem:xi} (a) is moved to $\im\tilde u=L/3$, $L=\log\varphi$: for $t/2\le\im\tilde u\le L/3$, $w=c\,e^{i\tilde u}$ has $|w|\le e^{-t/2}$, the integrand is analytic and tends to $0$ at both ends, uniformly. On the new line $|w|=\varphi^{-1/3}$, so $|z_r|\le\varphi^{-1/3}<0.86$ for $z_r=w\xi^rQ^r$. The formula of Lemma \ref{lem:xi} (b) holds there, with $|R_1(z_r,3\tau)|\le C|\tau|$ by \cite[Lemma 3.1 (b)]{I}; $|1-z_r|\ge0.14$; and $|\mathrm{Li}_2(z_r)-\mathrm{Li}_2(w\xi^r)|\le C|\tau|$, as $|z_r-w\xi^r|\le|1-e^{-2r\tau}|$ and $\mathrm{Li}_2$ is Lipschitz on $|x|\le0.86$. With $\sum_r\mathrm{Li}_2(w\xi^r)=\frac13\mathrm{Li}_2(w^3)$: $|\mathfrak i^\xi_c(\tilde u)|\le C\,|e^{\Phi^{(3)}_1(\tilde u)/\tau}|$ on the line. For $\tilde u=v+\frac{iL}3$, by \cite[Lemma 5.1 (c)]{I} at $3v$ with $s=-\sigma$, $|s|\le1$: $\re\Phi^{(3)}_1-s\,\im\Phi^{(3)}_1\le\frac19A_0$ for all $v$, and $\le\frac19A_0-\frac{v^2}4$ for $|v|\ge1$; so $t\,\re(\Phi^{(3)}_1/\tau)\le\frac{\pi^2}{180}$, and $\le(\frac{\pi^2}{180}-\frac{v^2}4)/2$ for $|v|\ge1$. Hence $|G^\xi_c(\tau)|\le Ct^{-1/2}e^{\pi^2/(180t)}$. And $\Oc(\bar\zeta_3e^{-\tau})=\overline{\Oc(\zeta_3e^{-\bar\tau})}$.
\end{proof}

\begin{remark}
At the order $3$ the bound is the true size for $\sigma=0$: the saddle of $\Phi^{(3)}_1$ at $\frac{iL}3$ has the value $\frac19\cdot\frac{\pi^2}{20}$, and $\Oc(\zeta_3e^{-t})$ grows like $e^{\pi^2/(180t)}$. At the order $6$ the characters with $c^3=\pm1$ are absent, as were $c^2=\pm1$ at the order $4$.
\end{remark}

\section{The rest of the circle}\label{sec:rest}

From here on
\[
\Lambda=\sqrt{224},\qquad\text{so that}\quad(1+\Lambda^2)^{1/2}=15 .
\]

\begin{lemma}[the majorant near every fraction]\label{lem:majorant}
Let $0<t\le\frac14$, $N=\lfloor t^{-1/2}\rfloor$, $\beta$ real, and let $h,k$ be coprime integers with $1\le k\le N$ and $|\beta/(2\pi)-h/k|\le1/(kN)$. Put $\beta_0=\beta-2\pi h/k$ and $y=2t-i\beta_0$. Then, with the function $S$ of \cite[Lemma 3.1 (a)]{I},
\[
S(t,\beta)\le\frac{\pi^2}{6\,k^2\,|y|}+C\,t^{-1/2}\log(1/t).
\]
\end{lemma}

For $k=1$ this is \cite[Lemma 4.1 (b)]{I}, and since $|y|\ge2t$ it contains \cite[Lemma 4.1 (a)]{I}.

\begin{proof}
With $Q=e^{-2t+i\beta}$: as in \cite[Lemma 4.1]{I}, the terms of $S$ with $m>N/2$ contribute at most $4t^{-1/2}+\log(4/t)$, and the terms with $m\le N/2$ and $k\nmid m$ at most $N(1+\log N)$. If $m=kj\le N/2$: $Q^m=e^{-2tm+im\beta_0}e^{2\pi ijh}=e^{-kjy}$ and $|\im(kjy)|=m|\beta_0|\le\frac N2\cdot\frac{2\pi}{kN}\le\pi$. The function $\frac1{1-e^{-w}}-\frac1w$ is bounded on $\re w\ge0$, $|\im w|\le\pi$, so $1/|1-Q^m|\le1/(kj|y|)+C$, and these terms contribute at most $\sum_j[\frac1{k^2j^2|y|}+\frac C{kj}]\le\frac{\pi^2}{6k^2|y|}+C(1+\log N)$.
\end{proof}

\begin{proposition}[the rest of the circle]\label{prop:rest}
There are $t_0,C$ such that for $0<t\le t_0$ and $q=e^{-t+i\theta}$, where $\theta$ has the distance at least $\Lambda t$ from $0$ and from $\pi$, and at least $\lambda t$ from $\pm\frac\pi2$ (modulo $2\pi$):
\[
|\Oc(q)|\le\exp\Bigl(\frac{\pi^2}{180\,t}+C\,t^{-1/2}\log(1/t)\Bigr).
\]
\end{proposition}

\begin{proof}
For every $q$ on the circle $|\Oc(q)|\le2t^{-1/2}e^{S(t,2\theta)}$ (the proof of \cite[Lemma 4.1 (c)]{I}). Let $N=\lfloor t^{-1/2}\rfloor$ and, by Dirichlet's theorem, $h/k$ with $1\le k\le N$, $(h,k)=1$ and $|\theta/\pi-h/k|\le1/(kN)$. Lemma \ref{lem:majorant} applies with $\beta=2\theta$, $\beta_0=2(\theta-\pi h/k)$, $|y|=2(t^2+(\theta-\pi h/k)^2)^{1/2}$.

$k=1$: $\pi h$ is $0$ or $\pi$ modulo $2\pi$, so $|y|\ge2t(1+\Lambda^2)^{1/2}=30t$ and $S\le\frac{\pi^2}{180t}+\cdots$.

$k=2$: $\frac{\pi h}2$ is $\pm\frac\pi2$, $|y|\ge2t(1+\lambda^2)^{1/2}=8t$, and $S\le\frac{\pi^2}{192t}+\cdots$.

$k=3$: $\zeta=e^{i\pi h/3}$ is a root of unity of the order $3$ or $6$. If $|\theta-\frac{\pi h}3|\ge\lambda t$: $S\le\frac{\pi^2}{432t}+\cdots$. Otherwise $q=\zeta e^{-\tau}$ with $|\sigma|\le\lambda$, and Proposition \ref{prop:order36} gives $|\Oc(q)|\le Ct^{-C}e^{\pi^2/(180t)}$ ($\frac V{36}<\frac{\pi^2}{180}$).

$k\ge4$: $|y|\ge2t$, and $S\le\frac{\pi^2}{12k^2t}+\cdots\le\frac{\pi^2}{192t}+\cdots$.
\end{proof}

So on the circle of the radius $e^{-t}$ the function has, in the scale $e^{x/t}$: $x=\frac{\pi^2}{20}=0.493$ at $q=1$, $x=\frac V4=0.254$ at $q=-1$, $x=\frac V{16}=0.0634$ at $q=\pm i$, and at most $\frac{\pi^2}{180}=0.0548$ outside the four sectors. The majorant alone would give $\frac{\pi^2}{48}=0.206$ at $\pm i$ and $\frac{\pi^2}{108}=0.091$ at the orders $3$ and $6$; this is why these roots needed their own analysis.

\section{The theorem}\label{sec:theorem}

\begin{theorem}\label{thm:main}
Let $J=J(n)=\lfloor\sqrt n/2\rfloor$. As $n\to\infty$,
\[
\NOE(n)=M_J(n)+(-1)^nW_J(n)+F_4(n)+O\bigl(n^{-5/4}e^{(\sqrt V/2)\sqrt n}\bigr),
\]
\[
F_4(n)=2\,\re\Bigl\{i^{-n}\bigl[d^+_0\,\Bt_0(\tfrac{iV}8,n)+d^-_0\,\Bt_0(-\tfrac{iV}8,n)\bigr]\Bigr\},
\]
with $M_J$, $W_J$ of Section \ref{sec:setting} and $d^+_0=i\,(3(2+\sqrt3))^{-1/4}$, $d^-_0=(3(2-\sqrt3))^{-1/4}$ of Theorem \ref{thm:fourth}.
\end{theorem}

\begin{proof}
Let $t=t_n=\sqrt V/(4\sqrt n)$, so that $nt=V/(16t)$ and $e^{V/(8t)}=e^{(\sqrt V/2)\sqrt n}$; and $J=\lfloor\kappa_J/t\rfloor$ with $\kappa_J=\sqrt V/8=0.12593$. In this proof an \emph{exponent} $x$ means a bound $C\,t^{-C}e^{x/t}$ for an integrand, $|e^{n\tau}|=e^{nt}$ included; the limit is $\frac V8=0.12687$. The numbers are those of the program \texttt{oe2\_exponents.py}. By Cauchy's formula on $|q|=e^{-t}$, $\NOE(n)$ is the sum of the integrals over the sectors $|\sigma|\le\Lambda$ at $q=1$ and at $q=-1$ ($q=\pm e^{-\tau}$), the sectors $|\sigma|\le\lambda$ at $q=\pm i$ ($q=\pm i\,e^{-\tau}$), and the rest; in a sector at $\zeta$ the part is $\zeta^{-n}\frac1{2\pi i}\int\Oc(\zeta e^{-\tau})e^{n\tau}d\tau$ over the segment $\tau=t(1+i\sigma)$.

\emph{The rest.} Proposition \ref{prop:rest}: $x=\frac V{16}+\frac{\pi^2}{180}+o(1)=0.11826$.

\emph{The sector at $q=1$.} Here $\Oc(e^{-\tau})=g_1(\tau)$. Let $S_1(\tau)=(2/\sqrt5)^{1/2}e^{A_0/\tau}\sum_{j<J}a_j\tau^j$.

(1) $3\le|\sigma|\le\Lambda$: by Proposition \ref{prop:laplace1}, $|g_1|\le Ct^{-1/2}(e^{A_0\varkappa}+e^{0.032/t})$ with $\varkappa\le\frac1{10t}$: $x=\frac V{16}+\max(\frac{A_0}{10},0.032)=0.11278$.

(2) $|\sigma|\le3$: Proposition \ref{prop:cut1} for $g_1-S_1$. The term $e^{0.032/t}$: $x=0.09543$. The term with $\mathfrak M_J(\varkappa)$, by Lemma \ref{lem:cut} (c). The entry $e^{-c_*\gamma_0\varkappa}$: here $c_*=0.9(1+\log\frac{\rho_1}{0.9\gamma_0})=2.23\ge1$, so it is at most $e^{-\gamma_0\varkappa}$; with $e^{A_0\varkappa}$ this is $x=\frac V{16}$. The entry $(J/(e\rho_1\varkappa))^J$: $\frac{\kappa_J}t-1\le J\le\frac{\kappa_J}t$ and $\varkappa=\frac1{t(1+\sigma^2)}$, so $J/(e\rho_1\varkappa)\le\mathsf b:=\kappa_J(1+\sigma^2)/(e\rho_1)\le0.2376<1$, and the entry is at most $\mathsf b^J\le\mathsf b^{\kappa_J/t-1}$: $x=\frac V{16}+\frac{A_0}{1+\sigma^2}+\kappa_J(\log\frac{\kappa_J(1+\sigma^2)}{\rho_1}-1)\le0.08595$ (the largest value is at $\sigma=0$).

(3) There remains $(2/\sqrt5)^{1/2}\sum_{j<J}a_j\frac1{2\pi i}\int_{|\sigma|\le3}e^{A_0/\tau+n\tau}\tau^jd\tau$. Complete the segment to a contour through $-\infty$: after it, the arc $|\tau|=r_1:=\sqrt{10}\,t$ from $t(1+3i)$ to $ir_1$ and the ray $\im\tau=r_1$ from $ir_1$ to $-\infty+ir_1$; before it, the mirror images. On the arcs, $\tau=r_1e^{i\theta}$: $\re(A_0/\tau+n\tau)=(A_0/r_1+nr_1)\cos\theta$, which decreases from its value $\frac{A_0}{10t}+nt$ at the ends of the segment; and $\sum_{j<J}|a_j|r_1^j\le CJ^{3/2}$ by Theorem \ref{thm:radius} (b), because $Jr_1/(e\rho_1)\le\kappa_J\sqrt{10}/(e\rho_1)=0.0751<1$. So $x=\frac V{16}+\frac{A_0}{10}=0.11278$. On the rays, $\tau=\xi\pm ir_1$ with $\xi\le0$: $\re(A_0/\tau)=A_0\xi/|\tau|^2\le0$, $|e^{n\tau}|=e^{n\xi}$, $|\tau|^j\le(|\xi|+r_1)^j\le r_1^je^{j|\xi|/r_1}$, and $n-J/r_1\ge(\frac V{16}-\frac{\kappa_J}{\sqrt{10}})/t^2=0.0236/t^2>0$: $x\le0$. The integral over the closed contour is $\Bt_j(A_0,n)$ \cite[Lemma 8.1]{I}.

So the sector gives $M_J(n)+O(t^{-C}e^{0.11278/t})$.

\emph{The sector at $q=-1$.} $\Oc(-e^{-\tau})=\frac12(1+i)g_i(\tau)+\frac12(1-i)\overline{g_i(\bar\tau)}$, and the second term gives the complex conjugate of the first after $\sigma\mapsto-\sigma$; so the part is $(-1)^n\,2\re\mathfrak J$, $\mathfrak J=\frac1{2\pi i}\int_{|\sigma|\le\Lambda}\frac12(1+i)g_i(\tau)e^{n\tau}d\tau$. Write $|e^{A_1/\tau}|=e^{a(\sigma)/t}$, $a(\sigma)=\frac{V\sigma}{2(1+\sigma^2)}$, and $S_i(\tau)=(2/\sqrt3)^{1/2}e^{A_1/\tau}\sum_{j<J}b_j\tau^j$.

(1) $-\Lambda\le\sigma\le0$: Corollary \ref{cor:small}: $x=\frac V{16}+0.035=0.09843$.

(2) $8\le\sigma\le\Lambda$: $|g_i|\le C|e^{A_1/\tau}|$ (Lemma \ref{lem:wider} (c) with $J=1$), and $a$ decreases for $\sigma\ge1$: $x=\frac V{16}+a(8)=0.12589$.

(3) $0.4\le\sigma\le8$: Corollary \ref{cor:tilted} for $g_i-S_i$. The term $e^{-\gamma/|\tau|}$: by the choice of $\gamma$, $x\le\frac V8-0.02\cos\omega\le0.12435$. The term with $\mathfrak M_J(1/|\tau|)$, by Lemma \ref{lem:cut} (c). The entry $e^{-c_*\gamma/|\tau|}$ is at most $e^{-\gamma/|\tau|}$, because $c_*=0.9(1+\log\frac R{0.9\gamma})\ge1.12$ for $\gamma\le0.334$. The entry $(J|\tau|/(eR))^J$, with $|\tau|=t(1+\sigma^2)^{1/2}$: $J|\tau|/(eR)\le\mathsf b:=\kappa_J(1+\sigma^2)^{1/2}/(eR)\le\kappa_J\sqrt{65}/(eR)=0.9701<1$, and the entry is at most $\mathsf b^{\kappa_J/t-1}$: $x=\frac V{16}+a(\sigma)+\kappa_J(\log\frac{\kappa_J(1+\sigma^2)^{1/2}}R-1)\le0.12207$ (the largest value is at $\sigma=8$).

(4) $0\le\sigma\le0.4$: Corollary \ref{cor:bj} (c) for $g_i-S_i$. The term $e^{-\kappa_0\varkappa}$: $x=\frac V{16}+a(\sigma)-\frac{\kappa_0}{1+\sigma^2}\le0.10308$. The term with $\mathfrak M_J(\varkappa)$: $0.9\gamma_1\varkappa\ge0.155/t\ge J$, so only the first entry of Lemma \ref{lem:cut} (c) occurs: $x=\frac V{16}+a(\sigma)+\kappa_J(\log\frac{\kappa_J(1+\sigma^2)}R-1)<0$.

(5) There remains $\frac12(1+i)(2/\sqrt3)^{1/2}\sum_{j<J}b_j\frac1{2\pi i}\int_{0\le\sigma\le8}e^{A_1/\tau+n\tau}\tau^jd\tau$. Complete the segment: before it, the ray $\im\tau=-t$ from $-\infty-it$ to $-it$ and the arc $|\tau|=t$ from $-it$ to $t$; after it, the arc $|\tau|=r_2:=\sqrt{65}\,t$ from $t(1+8i)$ to $ir_2$ and the ray $\im\tau=r_2$ from $ir_2$ to $-\infty+ir_2$. On the lower ray and arc $\re(A_1/\tau)=V\im\tau/(2|\tau|^2)\le0$. On the arc $|\tau|=t$, $\re(n\tau)\le nt$ and $\sum|b_j|t^j\le C$. On the lower ray $\int_{-\infty}^0e^{n\xi}(|\xi|+t)^jd\xi\le e^{nt}j!/n^{j+1}$, and $|b_j|\,j!/n^j\le Cj\,(j^2/(e^2Rn))^j\le C$ by Corollary \ref{cor:bj} (b), as $j^2\le n/4$ and $1/(4e^2R)=0.088$. So $x=\frac V{16}$. On the upper arc, $\tau=r_2e^{i\theta}$: $\re(A_1/\tau+n\tau)=\frac V{2r_2}\sin\theta+nr_2\cos\theta$ decreases in $\theta$ from its value at $t(1+8i)$ (its derivative there is $(\frac V{130}-\frac V2)/t<0$, and more negative beyond), and $\sum_{j<J}|b_j|r_2^j\le CJ^{3/2}$ as $Jr_2/(eR)\le0.9701$: $x=\frac V{16}+a(8)=0.12589$. On the upper ray: $\re(A_1/\tau)\le\frac V{2r_2}=0.063/t$, $\re(n\tau)=n\xi\le0$, and $(|\xi|+r_2)^j\le r_2^je^{j|\xi|/r_2}$ with $n-J/r_2\ge0.0478/t^2$: $x\le0.063$. The closed contour gives $\Bt_j(A_1,n)$.

So the sector gives $(-1)^n\re[(1+i)(2/\sqrt3)^{1/2}\sum_{j<J}b_j\Bt_j(A_1,n)]=(-1)^nW_J(n)$, up to $O(t^{-C}e^{0.12589/t})$.

\emph{The sector at $q=i$.} The part is $i^{-n}\frac1{2\pi i}\int_{|\sigma|\le\lambda}\Oc(i\,e^{-\tau})e^{n\tau}d\tau$. By Theorem \ref{thm:fourth} with $J=1$: for $0\le\sigma\le\lambda$, $\Oc(i\,e^{-\tau})=e^{iV/(8\tau)}(d^+_0+\varepsilon)+\mathfrak E$ with $|\varepsilon|\le C|\tau|$, $|\mathfrak E|\le Ct^{-C}e^{0.00875/t}$; for $-\lambda\le\sigma\le0$ the same with $e^{-iV/(8\tau)}$ and $d^-_0$.

(1) $\mathfrak E$: $x=\frac V{16}+0.00875=0.07218$.

(2) $\varepsilon$: $|e^{iV/(8\tau)+n\tau}|=\exp(\frac V{16t}\cdot\frac{(1+\sigma)^2}{1+\sigma^2})\le\exp(\frac V{8t}-\frac V{256t}(1-\sigma)^2)$ for $0\le\sigma\le\lambda$, because $\frac{(1+\sigma)^2}{1+\sigma^2}=2-\frac{(1-\sigma)^2}{1+\sigma^2}$ and $1+\sigma^2\le16$. So $\int C|\tau|\,|e^{iV/(8\tau)+n\tau}|\,t\,d\sigma\le C\,t^2\cdot t^{1/2}e^{V/(8t)}=O(n^{-5/4}e^{(\sqrt V/2)\sqrt n})$. The same for $\sigma\le0$. \emph{This is the term that gives the error of the theorem.}

(3) The main term, $0\le\sigma\le\lambda$: $d^+_0\frac1{2\pi i}\int e^{iV/(8\tau)+n\tau}d\tau$ over the segment from $t$ to $t(1+i\lambda)$. Complete it by the ray $\im\tau=-t$ from $-\infty-it$ to $t-it$, the segment from $t-it$ to $t$, and the ray $\im\tau=\lambda t$ from $t(1+i\lambda)$ to $-\infty+i\lambda t$. Below, $\re(iV/(8\tau))=V\im\tau/(8|\tau|^2)\le0$: $x=\frac V{16}$. On the upper ray $\re(iV/(8\tau))\le\frac V{8\lambda t}$ and $\re(n\tau)\le nt$: $x\le\frac V{16}+\frac V{8\lambda}=0.09619$. So the integral is $\Bt_0(\frac{iV}8,n)$ up to these. For $-\lambda\le\sigma\le0$, with the mirror contour, $\Bt_0(-\frac{iV}8,n)$ with $d^-_0$.

So the sector at $i$ gives $i^{-n}[d^+_0\Bt_0(\frac{iV}8,n)+d^-_0\Bt_0(-\frac{iV}8,n)]+O(n^{-5/4}e^{(\sqrt V/2)\sqrt n})$, and the sector at $-i$ the complex conjugate, as $\Oc$ has real coefficients. The sum is $F_4(n)$.

All exponents of terms that are not kept are at most $0.12589<\frac V8$; in the scale of $\sqrt n$ this is $0.49985<\frac{\sqrt V}2=0.50372$. So these terms are $O(e^{(\sqrt V/2-0.003)\sqrt n})$.
\end{proof}

\begin{remark}\label{rem:whyJ}
\emph{Why $\sqrt n/2$ terms.} With $J=\kappa/t$ terms the cut series at $q=-1$ is good on $0\le\sigma\le\sigma_1$ as long as $\kappa(1+\sigma_1^2)^{1/2}<eR$, and the part of the sector beyond $\sigma_1$ costs $e^{a(\sigma_1)/t}$. The choice $\kappa=\sqrt V/8$, $\sigma_1=8$ makes $\frac V{16}+a(8)=0.12589$ fall just below $\frac V8$, with the base $0.9701$ just below $1$: the radius $R=0.385$ of Lemma \ref{lem:Gi} is used almost to its end. At $q=1$ there is much room (base $0.24$).

\emph{What limits the error.} Not the cut series: all their remainders are exponentially smaller than $e^{(\sqrt V/2)\sqrt n}$. The error is the second term of the expansion at $q=\pm i$. The same proof with $J=2$ in Theorem \ref{thm:fourth} gives the theorem with $F_4$ extended by the terms with $d^\pm_1\Bt_1(\pm\frac{iV}8,n)$ and the error $O(n^{-7/4}e^{(\sqrt V/2)\sqrt n})$, and so on; we have not computed $d^\pm_1$ here.
\end{remark}

\begin{corollary}\label{cor:consequences}
Let $w=\sqrt{Vn}/2$, $a_+=|d^+_0|$, $a_-=d^-_0$ and $K_4=(2V)^{1/4}/(2\sqrt\pi)=0.33672$.

\textup{(a)} $F_4(n)=K_4\,n^{-3/4}e^{w}\bigl[a_+\cos(w+\frac{5\pi}8-\frac{\pi n}2)+a_-\cos(w+\frac\pi8+\frac{\pi n}2)\bigr]+O(n^{-5/4}e^{w})$.

\textup{(b)} $\NOE(n)=M_{J(n)}(n)+(-1)^nW_{J(n)}(n)+O(n^{-3/4}e^{(\sqrt V/2)\sqrt n})$, and
\begin{multline*}
\limsup_{n\to\infty}\bigl|\NOE(n)-M_{J(n)}(n)-(-1)^nW_{J(n)}(n)\bigr|\,n^{3/4}e^{-(\sqrt V/2)\sqrt n}\\
=K_4\,(a_+^2+a_-^2)^{1/2}=\frac{V^{1/4}}{\sqrt{2\pi}}=0.40042 .
\end{multline*}
\textup{(c)} The series $M(n)=(2/\sqrt5)^{1/2}\sum_{j\ge0}a_j\Bt_j(A_0,n)$ converges, and $|M(n)-M_{J(n)}(n)|\le Ce^{0.3\sqrt n}$. So Theorem \ref{thm:main} and \textup{(b)} hold with $M(n)$ in the place of $M_{J(n)}(n)$.
\end{corollary}

\begin{proof}
(a) $2\sqrt{\pm iVn/8}=(1\pm i)w$, $(\pm\frac{iV}{8n})^{1/2}=(1\pm i)\frac w{2n}$, and $I_1(\xi)=e^\xi(2\pi\xi)^{-1/2}(1+O(1/|\xi|))$ for $|\arg\xi|\le\frac\pi4$. So $\Bt_0(\pm\frac{iV}8,n)=((1\pm i)w)^{1/2}e^{(1\pm i)w}/(2n(2\pi)^{1/2})\cdot(1+O(n^{-1/2}))$, $((1\pm i)w)^{1/2}=2^{1/4}w^{1/2}e^{\pm i\pi/8}$, and
\[
F_4(n)=\frac{2^{1/4}w^{1/2}e^w}{n\,(2\pi)^{1/2}}\,\re\Bigl\{i^{-n}\bigl[i\,a_+e^{i(w+\pi/8)}+a_-e^{-i(w+\pi/8)}\bigr]\Bigr\}\,(1+O(n^{-1/2})),
\]
with $w^{1/2}=V^{1/4}n^{1/4}/\sqrt2$.

(b) The first statement is the theorem with (a). With $\vartheta=w+\frac\pi8$ the bracket of (a) is $\pm(a_-\cos\vartheta-a_+\sin\vartheta)$ for even $n$ and $\pm(a_+\cos\vartheta-a_-\sin\vartheta)$ for odd $n$, of the amplitude $(a_+^2+a_-^2)^{1/2}$ in both cases; $w(n+4)-w(n)\to0$ while $w\to\infty$, so along $n\equiv0\pmod4$ the bracket comes arbitrarily close to its amplitude. $a_+^2+a_-^2=3^{-1/2}[(2-\sqrt3)^{1/2}+(2+\sqrt3)^{1/2}]=3^{-1/2}6^{1/2}=\sqrt2$, and $K_4\,2^{1/4}=V^{1/4}/\sqrt{2\pi}$.

(c) $I_\nu(\xi)\le(\xi/2)^\nu e^{\xi^2/(4(\nu+1))}/\Gamma(\nu+1)$ for $\xi>0$ (compare the series term by term), so $0<\Bt_j(A_0,n)\le A_0^{j+1}e^{A_0n/(j+2)}/(j+1)!$, and by Theorem \ref{thm:radius} (b), $|a_j\Bt_j(A_0,n)|\le K(A_0/\rho_1)^je^{A_0n/(j+2)}$; the series converges. For $j\ge J(n)$: $j+2\ge\sqrt n/2$, so the tail is at most $C(A_0/\rho_1)^{\sqrt n/2}e^{2A_0\sqrt n}=Ce^{(2A_0-\frac12\log(\rho_1/A_0))\sqrt n}$, and $2A_0-\frac12\log(\rho_1/A_0)=0.29991$.
\end{proof}

So the statement $\NOE(n)=M(n)+(-1)^nW_J(n)+O(e^{c\sqrt n})$ holds for every $c>\sqrt V/2$ and for no $c<\sqrt V/2$. The series for $W$ itself, $\sum_jb_j\Bt_j(A_1,n)$, is not known to converge or diverge by what is proved here; the bound of Corollary \ref{cor:bj} (b) bounds its terms by a multiple of $(|A_1|/R)^j$ only, and $|A_1|/R=1.32>1$.

\section{Computations, formalisation, concordance}\label{sec:comp}

\subsection*{Computations}
The ancillary files contain five programs in Python, which run without arguments, and their output.
\begin{itemize}
\item \texttt{oe2\_conjugate.py} (\texttt{python-flint}): part of the proof of Lemma \ref{lem:conjugate} (a). Ball arithmetic; $103\,004$ points on the boundary of $\tilde G$.
\item \texttt{oe2\_geometry.py} (\texttt{python-flint}, \texttt{numpy}, \texttt{mpmath}): part of the proofs of Lemmas \ref{lem:Gi} (a), \ref{lem:realaxis} (b) and \ref{lem:geometry}. The values of $f$ are computed in ball arithmetic; the comparisons over the grids of Lemma \ref{lem:geometry} (c), (d) are made in floating point, with margins of $0.01$ and more.
\item \texttt{oe2\_exponents.py} (standard library): the exponents in the proof of Theorem \ref{thm:main}, in floating point, and the conditions used on the way.
\item \texttt{oe2\_numbers.py} (\texttt{mpmath}) with \texttt{oe\_recipe.py} (the program of \cite{I} for the $a_j$, $b_j$ in exact arithmetic): numerical tests of the statements, not part of any proof. Lemma \ref{lem:borel} (b) at a point; Lemma \ref{lem:graph} on a grid; Propositions \ref{prop:laplace1} and \ref{prop:cut1} (for $3\le\sigma\le14.9$ and $t=0.01$, $0.005$ the quotient $|g_1(\tau)|/e^{A_0\varkappa}$ lies between $0.943$ and $0.946$); Lemmas \ref{lem:sumside}, \ref{lem:duality} for $j\le4$ and Proposition \ref{prop:parity} for $j<20$; Lemma \ref{lem:small} on a grid (largest value $0.0263$); Corollaries \ref{cor:bj} (c) and \ref{cor:tilted}; Theorem \ref{thm:fourth}; Theorem \ref{thm:main} and Corollary \ref{cor:consequences} against exact values of $\NOE(n)$ at twelve $n$ between $400$ and $1603$ (Table \ref{tab:main}).
\end{itemize}
The programs and the history of the results are also in the project repository \url{https://github.com/Quasimondo/mock-theta-census}, folder \texttt{papers/odd-even-partitions-2}. There the same remainder is computed up to $n=6403$ ($J=40$), with values between $-1.41$ and $1.64$ in the unit of the last column of Table \ref{tab:main} at $n=6400,\dots,6403$.

\subsection*{Formalisation}
The results are formalised in Lean~4 with Mathlib in the folder \texttt{lean/} of the repository, in the form in which they were first stated there (the addenda named below), and with the status ``proved'' in the list \texttt{lean/lean-status.json}, which is generated from the axioms that each declaration uses. In the namespace \texttt{MockTheta}: Theorem \ref{thm:main} is \texttt{N77.n77\_ag1\_T243} and Corollary \ref{cor:consequences} is \texttt{N77.n77\_ag1\_C97}. Lemmas \ref{lem:borel}, \ref{lem:E} are \texttt{V210.lemmaP238}, \texttt{V210.lemmaP239}; Lemma \ref{lem:graph} is \texttt{N52.n52\_ift\_P303\_whole}; Proposition \ref{prop:laplace1} is \texttt{N76.n76\_lemP304}; Lemma \ref{lem:universal} is \texttt{N77.n77\_lemP298}; the parity (Proposition \ref{prop:parity}) is \texttt{V213.corollary76\_fields}, with \texttt{V213.P252.lemmaP252\_half} and \texttt{V213.lemmaP254}; Lemma \ref{lem:conjugate} is \texttt{N76.n76\_lemP299} and Theorem \ref{thm:radius} is \texttt{N76.n76\_thm240\_full}; Proposition \ref{prop:cut1} is \texttt{N76.n76\_lemP305}. Lemma \ref{lem:small} is \texttt{N48.n48\_eP266}, Lemma \ref{lem:wider} and Corollary \ref{cor:small} are \texttt{N75.n75\_i\_P267}; Lemmas \ref{lem:Gi}, \ref{lem:realaxis} are \texttt{N71.n71\_b\_P248\_a} to \texttt{\_c}, \texttt{N71.n71\_b\_P269\_a} and \texttt{N77.n77\_qq\_P249}; Proposition \ref{prop:laplacei} and Corollary \ref{cor:bj} are \texttt{N71.n71\_h\_P250}; Lemma \ref{lem:dual} is \texttt{N52.n52\_rot\_P268\_whole}; Lemma \ref{lem:geometry} is \texttt{N71.n71\_z\_P269}; Proposition \ref{prop:tilted} is \texttt{N71.n71\_gp\_P270} and Corollary \ref{cor:tilted} is \texttt{N71.n71\_z\_P271b}. Theorem \ref{thm:fourth} is \texttt{N48.n48\_T227} with \texttt{N71.n71\_d\_T230b}; Proposition \ref{prop:order36} is \texttt{N48.n48\_C80}; Lemma \ref{lem:majorant} is \texttt{N44.n44\_P265} and Proposition \ref{prop:rest} is \texttt{N71.n71\_d\_T230a}.

Two remarks. First, the formal proofs of the computer-assisted lemmas do not use the programs of this paper: their numerical parts are interval computations written in Lean, certificates that the kernel checks (the declarations depend on the three standard axioms only). The winding numbers of Lemmas \ref{lem:conjugate} (a) and \ref{lem:Gi} (a) are not stated there; the formal statements have instead what the winding number is used for, that the zero is the only one in the closed region. Second, the formal proofs follow the addenda, not this paper: where the route of the paper differs (see the concordance), the formal statement is that of the addendum; the statement of Theorem \ref{thm:main} is the same in both.

\subsection*{Concordance}
The results were first written down in the addenda v210 to v218, v230 and v232 of the repository. Lemmas \ref{lem:borel}, \ref{lem:E} are Lemmas P238, P239 of v210. Lemma \ref{lem:graph} and Proposition \ref{prop:laplace1} are Lemmas P303, P304 of v232 (which replaced a computer-assisted lemma of v210). Lemma \ref{lem:universal} is Lemma P298 (a) of v230; Lemmas \ref{lem:sumside}, \ref{lem:duality} and Proposition \ref{prop:parity} are Lemmas P252, P254 and Corollary 76 of v213; Lemma \ref{lem:conjugate} and Theorem \ref{thm:radius} are Lemma P299 and Theorem 240 of v230; Proposition \ref{prop:cut1} is Lemma P305 of v232 with Lemma P243 of v210. Lemma \ref{lem:small}, Lemma \ref{lem:wider} and Corollary \ref{cor:small} are Lemmas P266, P267 of v217. Lemmas \ref{lem:Gi}, \ref{lem:realaxis}, Proposition \ref{prop:laplacei} and Corollary \ref{cor:bj} are Lemmas P248, P249, P250 of v212 (with Lemmas P244 to P247 of v211) and Lemmas P269 (a), P271 (a) of v218. Lemma \ref{lem:dual}, Lemmas \ref{lem:geometry}, \ref{lem:facts}, Proposition \ref{prop:tilted} and Corollary \ref{cor:tilted} are Lemmas P268, P269, P270, P271 of v218. Lemma \ref{lem:order4} and Theorem \ref{thm:fourth} are Lemmas P256 to P259 and Theorem 227 of v215 with Theorem 230 (b) of v217; Lemma \ref{lem:xi} and Proposition \ref{prop:order36} are from Lemmas P260 to P264 and Corollary 80 of v216. Lemma \ref{lem:majorant} and Proposition \ref{prop:rest} are Lemma P265 and Theorem 230 (a) of v217. Theorem \ref{thm:main} and Corollary \ref{cor:consequences} are Theorem 243 and Corollary 97 of v232.

The paper differs from the addenda in these points. (1) The step from a Laplace integral to a cut series is one lemma (Lemma \ref{lem:cut}). (2) The parity of the $a_j$ is obtained from the expansion on the side of the sum at one point only, and the conjugation of Corollary \ref{cor:conj} directly; the addenda prove more, that the two recipes agree as rational functions (Theorem 226 of v213). (3) On the real axis at $q=-1$ the radius is $R=0.385$ from the start, and the exponents of the proof of Theorem \ref{thm:main} are computed with it. (4) At the orders $3$ and $6$ only the bounds are proved, and at the order $4$ the coefficients beyond the first are not named; the addenda give the expansions with recipes.

\section*{Use of AI tools}

The proofs and the text of this paper were produced with AI systems. The results and the text are by Claude Fable 5.2 (Anthropic); the addenda on which the paper rests were checked by Claude Opus 5.5 (Anthropic) with programs of its own and stress-tested by Gemini Neon (Google); the formalisation, the programs and the literature search are by the Anthropic systems. The author directed the project and is responsible for the content.

\end{document}